\documentclass[11pt,a4paper,oneside]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage[a4paper,textwidth=158mm,top=27mm,bottom=27mm,headheight=15pt,headsep=7mm]{geometry}
\usepackage{enumitem,booktabs,xcolor}
\definecolor{ink}{RGB}{13,71,89}
\usepackage[unicode,colorlinks,allcolors=ink,bookmarksnumbered,breaklinks]{hyperref}
\hypersetup{bookmarksdepth=2,pdftitle={Spectral height inequalities equivalent to Artin holomorphy and the generalized Riemann hypothesis},
 pdfauthor={Wenxuan Chen},
 pdfsubject={Number theory},
 pdfkeywords={Artin L-functions, generalized Riemann hypothesis, spectral heights, Weil criterion, Frobenius classes}}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\OO}{\mathcal O}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\GL}{GL}

\DeclareMathOperator{\Tr}{Tr}

\DeclareMathOperator{\diag}{diag}
\newcommand{\E}{\mathbb E}

\makeatletter
\renewcommand{\@settitle}{\begin{center}\Large\bfseries \@title\par\end{center}}
\renewcommand{\@setauthors}{\vskip9pt\begin{center}\large
  \href{https://orcid.org/0009-0007-1108-7147}{\authors}\par\end{center}\vskip10pt}
\renewcommand{\l@section}{\@tocline{1}{1.5pt}{1pc}{}{}}
\makeatother
\title[Spectral heights, Artin holomorphy and GRH]{%
Spectral height inequalities equivalent to\\
Artin holomorphy and the generalized Riemann hypothesis}
\author{Wenxuan Chen}
\thanks{ORCID \href{https://orcid.org/0009-0007-1108-7147}{0009-0007-1108-7147}.}
\date{17 December 2026}
\begin{document}
\begin{abstract}
\normalsize
Fix a finite Galois extension \(E/\Q\). We characterize the Riemann
hypothesis for \(\zeta(s)\) together with holomorphy and the generalized
Riemann hypothesis for every nontrivial irreducible Artin \(L\)-function
of \(E/\Q\). For totally imaginary \(E\) and any fixed rank \(r\ge2\),
this assertion is equivalent to a spectral height bound for strictly
stable tests using two fixed rational orthonormal bases. It is also
equivalent to a bound on the quadratic term of the sum of normalized
local gains for all semistable filtrations of rank \(r\). We compute
this term by interpolation on trees. Under the joint assertion the
comparison holds without a height term at all sufficiently large
integral dilations of each fixed semistable system. A third criterion
uses the scalar volume comparison of OpenAI with three packets per
cell. For either signature we give criteria using a prescribed prime
sum at each size and rational matrices built from unramified primes.
The positive part of the largest eigenvalue has a finite limit
under the joint assertion. It grows linearly if all zeros and poles
in the open strip lie on the critical line and a pole occurs there,
and exponentially if any of them lies off the line.
\end{abstract}
\maketitle
{\small\tableofcontents}
\clearpage
\section{Introduction}\label{sec:intro}

Four lines in a plane suffice for our first criterion. Fix
\[
 \Q(1,0),\quad \Q(0,1),\quad
 \Q(3,4),\quad \Q(-4,3)
\]
and extend scalars to a totally imaginary Galois number field \(E\).
Along the first two lines prescribe orders according to the sign and
size of an integer step function at the different embeddings. Reserve
four short intervals, one for each line, where the order is one.
The intervals make the configuration strictly stable. The spectral
height bound for this family determines the location of the
nontrivial zeros of \(\zeta(s)\) and detects both zeros and poles of
the individual Artin functions of \(E/\Q\). The same four lines work
over every such field. Conversely, the assertions about the Artin
functions and \(\zeta(s)\) imply the bound. They also control the
leading term when one allows arbitrary directions and multiplies
all orders by a common integer.

More precisely, for a finite Galois extension \(E/\Q\) write
\(G=\Gal(E/\Q)\), \(e=|G|\), and let \(\mathsf A_E\) be the conjunction
of the following assertions.
\begin{itemize}[leftmargin=1.6em]
\item The Riemann hypothesis holds for \(\zeta(s)\).
\item For every nontrivial irreducible complex representation \(\rho\)
of \(G\), the completed Artin function \(\Lambda(s,\rho)\) is entire
and all its zeros have real part \(1/2\).
\end{itemize}
We include the trivial representation explicitly because it can be
lost when one tests only functions of mean zero on \(G\).
There is a second issue. The identity
\[
             \zeta_E(s)=\prod_{\rho\in\widehat G}
                           L(s,\rho)^{\dim\rho}
\]
adds the orders of the factors with positive weights. Even after one
locates all the zeros of \(\zeta_E\), a positive total order leaves
open the possibility of cancellation between different factors.
Our criteria retain the signs of the individual orders.

\subsection{Two geometric criteria}

The independent orders comparison on the projective line
\cite[Theorem~10.2]{ASH} allows the prescribed line and order to
depend on an embedding label \(g\) and a frequency \(u>0\).
The comparison in arbitrary rank \cite[Theorem~2.1]{Rank}
uses a decreasing filtration of a row space in each such slot.
The first criterion below restricts the directions in that comparison.
The second restricts the packet rows in the volume comparison of
\cite[Theorem~8.4]{ASH}. We prove the implications in both directions
without assuming any of the three comparisons.

\begin{theorem}\label{thm:main}
Let \(E/\Q\) be totally imaginary and Galois. Fix any \(r\ge2\).
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item \(\mathsf A_E\) holds.
\item The spectral height bound \eqref{geo:full} holds for the
strictly stable tests of Theorem~\ref{thm:geometry} in rank \(r\).
The standard metrics, zero finite weights and two fixed rational
orthonormal bases suffice.
\item The scalar volume comparison \eqref{sc:D} holds for all
permitted packet rows, filtrations, metrics and frame weights.
\item The same comparison holds for the family of
Theorem~\ref{thm:packets}. Each cell of the prescribed subdivision
uses three packets with equal leaf shares. The row matrix is
unimodular with entries in \(\{0,1\}\) and at most three ones per row.
\end{enumerate}
\end{theorem}

We spell out what varies in (ii). The two bases are the coordinate
basis and the rows of a rational orthogonal matrix with no zero
entries. The first two coordinate rows have orders
\(|f|+f,|f|-f\), and each remaining row has order \(|f|\), where
\[
            \sum_{g\in G}\int_0^\infty f_g(u)\,\frac{du}{u^2}=0 .
\]
These are the main orders. The \(2r\) auxiliary intervals have equal
positive mass and are separated from the other requests along every
orbit under powers of any one prime. Their relative mass can tend to
zero. The full specification, including the envelopes in the
archimedean bound, precedes Theorem~\ref{thm:geometry}.

For the proof of (i) \(\Rightarrow\) (ii) we obtain a stronger
inequality. For semistable filtrations that admit simultaneous integral
coordinates on each local component we can delete the entire height
term, even with weighted flags at finite places. To explain the
restriction, write \(\mathfrak d_v\) for the local volume and
\(\mathcal I_v\) for the value obtained by counting pairwise
intersections of layers and their intersections with the flag. We
show that
\[
       Z_v=\mathfrak d_v-\mathcal I_v\ge0,
 \qquad Z_v=0\ \Longleftrightarrow\
       \text{the local coordinate condition holds at }v .
\]
Proposition~\ref{geo:equality} gives a finite test, and
Example~\ref{geo:three} exhibits three lines for which any two
generators form an integral basis but \(Z_v>0\). The excess enters
with a negative sign in \eqref{geo:identity}. We will bound its
quadratic term for arbitrary filtrations.

To prove (ii) \(\Rightarrow\) (i) we increase the main orders while
keeping the auxiliary orders fixed. This recovers the comparison for
two coordinate lines. The resulting quadratic form differs from a
sum of explicit formulas by a cost from grouping the intervals.
We show that after projection onto a character this cost is bounded
by a continuous spectral density. Such a density cannot compensate
for a negative point mass. Section~\ref{sec:axes} proves both the
location assertion and this sign assertion, including the contribution
of the trivial character.

For (i) \(\Rightarrow\) (iii), Theorem~\ref{thm:scalar} decomposes the
difference between the two sides into four nonnegative terms. Two come
from the explicit formula and two from linear algebra. The implication
(iii) \(\Rightarrow\) (iv) is immediate. In the reverse direction the
three packets produce one prescribed sum and two other outputs in each
cell. An ordinary carry function controls the extra outputs. The bound
that survives is \(O(\log(2+T))\) on a logarithmic interval of length
\(T\), whereas a pole on the critical line gives a positive term of
order \(\log^2(2+T)\) in \eqref{hw:sign}. This proves
(iv) \(\Rightarrow\) (i) over the original field.

If \(E\) contains a primitive cube root of unity, we can also fix
the matrix in the volume comparison once and for all. With \(k\)
the number of conjugacy classes of \(G\), its size is \(3k\).
This version allows the number of leaves and their dyadic shares
to vary. See Theorem~\ref{thm:fixedmatrix}.

\subsection{The leading term for all semistable filtrations}

For a system \(D\) of filtrations and weighted flags as in
Section~\ref{sec:geometry}, let \(ND\) repeat each layer \(N\)
times and multiply the finite flag weights by \(N\). Write
\[
     \mathcal L_N(D)=e\sum_{v\ \mathrm{finite}} n_v G_v(ND)
\]
for the sum of the normalized local gains in \eqref{geo:gain}.
The spectral height bound \eqref{geo:full} at scale \(N\) has
right side \(Ne\Phi+N^2\mathcal A_{*,b}(a)\), where the height
\(\Phi\), the centered orders \(a\) and the envelope \(b\) refer
to \(D\). We ask how much of this comparison follows from
\(\mathsf A_E\) alone.

\begin{theorem}\label{thm:mainquadratic}
Let \(E/\Q\) be totally imaginary and Galois. Fix \(r\ge2\).
For every system \(D\) of rank \(r\) there is a real number
\(\mathcal L_\infty(D)\) such that
\[
        \mathcal L_N(D)=N^2\mathcal L_\infty(D)+O_D(N\log(2N)).
\]
The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item \(\mathsf A_E\) holds.
\item For every semistable \(D\) of rank \(r\) and all permitted
classes and envelopes, \(\mathcal L_\infty(D)\le\mathcal A_{*,b}(a)\).
\item For every semistable \(D\) of rank \(r\) there exists an integer
\(N_0(D)\) such that
\[
             \mathcal L_N(D)\le N^2\mathcal A_{*,b}(a)
                  \qquad(N\ge N_0(D))
\]
for all permitted classes and envelopes.
\end{enumerate}
\end{theorem}

Here the directions can vary freely subject to semistability.
The threshold can depend on the whole system. In particular, this
argument leaves open the deduction of \eqref{geo:full} from
\(\mathsf A_E\) at \(N=1\) in general.

To find the leading term, we convert the local conditions at a
finite place to interpolation at points over a discrete valuation
ring. The valuations of their pairwise differences determine a tree.
An optimization over flags at the vertices gives the leading
coefficient. Orthogonal projections then bound the contribution
of \(Z_v\) at this scale. The remaining global estimate reduces
to positivity of the explicit formula on a fixed finite space
of step functions. Strict positivity on this space absorbs the
error in the asymptotic formula. In the converse direction the
tests from the two bases have \(Z_v=0\) at every scale, so their
leading terms already give the original inequalities.
See Theorems~\ref{local:limit} and~\ref{thm:quadratic}.

\subsection{Tests from unramified primes}

The next criteria apply to fields of either signature, including
\(E=\Q\). The sums and matrices use the group table and the
Frobenius conjugacy classes at unramified primes. We omit ramified
primes. The uniform threshold in (iii) also uses an upper bound
for the absolute discriminant. No values of \(L\)-functions are needed.

\begin{theorem}\label{thm:arithmetic}
For any finite Galois extension \(E/\Q\), each of the following
conditions is equivalent to \(\mathsf A_E\).
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item The single prescribed sum \(Q_N\) of Theorem~\ref{thm:single}
is bounded above as \(N\) varies. It suffices that
\(\limsup_{N\to\infty}Q_N/\log^2(2+N)\le0\).
\item For the rational matrices \(A_N\) of \eqref{mx:A},
\(\lambda_{\max}(A_N)<\lceil\sqrt N\rceil\) for infinitely many
positive integers \(N\).
\item For every \(N\ge1\) the symmetric matrix \(W(B_E I-A_N)\)
of Theorem~\ref{thm:threshold} is positive definite. The integer
\(B_E\) is given explicitly in terms of \(e\) and
\(\lceil\log_2|\operatorname{disc}E|\rceil\).
\end{enumerate}
\end{theorem}

The sum in (i) uses only primes and their squares. In each of \(N\)
dyadic intervals we retain a final subinterval, possibly empty,
at one group element and with a prescribed height. Starting with
all cuts on a rational grid, we reduce to \(N+O_E(\sqrt N)\)
choices and then to one prescribed choice per integer \(N\).
Only the subsequence detecting a given order depends on the
representation and the ordinate.

The matrix in (ii) has \(k(N+1)\) rows. Under \(\mathsf A_E\)
the positive part of its largest eigenvalue has a finite limit.
If all zeros and poles in the open strip lie on the line and a
pole occurs there, it grows linearly with an explicit leading
coefficient. A zero or pole off the line in the open strip gives
exponential growth at a rate equal to the supremal displacement
to the right of the line
(Theorem~\ref{thm:matrix}). Under the line condition,
Proposition~\ref{mx:recovery} recovers Fourier sums of signed
orders from rational translates.

Clearing denominators reduces each matrix test to integer arithmetic.
The matrices may require exponentially many primes to construct.
A single failure of (iii) disproves \(\mathsf A_E\), but success
through any given finite size does not certify it by these criteria.

\subsection{Relation to earlier and concurrent work}

Weil \cite[\S16]{Weil} related positivity of the explicit formula on
the relative Weil group to the joint Riemann and Artin conjectures
for the associated functions. We work with a fixed finite Galois
group and the real logarithmic frequency. Proposition~\ref{prop:projection}
identifies the exact scalar energy of the height comparison with
the corresponding character components of the explicit formula,
including ramification and parity at infinity.
The argument in \cite{Chen} used the two coordinate lines to obtain
a bound for triangular prime sums for nontrivial representations.
Here the restriction to one total moment permits recovery of the
trivial component as well. We prove the reverse inequalities for the
specific geometric families, and give the arithmetic criteria above
by working directly with signed orders. All criteria use classical
meromorphic continuation and functional equations. For the geometric
arguments we use the local definitions
and algebraic rules of \cite{ASH}. The refinement with a fixed matrix
also uses the estimate for truncated carries in \cite[Lemma~9.6]{ASH}.

Liu \cite[Theorem~12.2]{Liu} studies the optimal constant in an
interval inequality. Its growth detects the supremal displacement
of the nontrivial zeros of \(\zeta_E\) and, under the line condition,
the presence of Artin poles.
His trace norm criteria \cite[Theorems~30.3 and~30.4]{Liu} use
weighted prime power sums on the augmentation representation.
Our largest eigenvalue test retains the trivial character and uses
only the first powers of unramified primes.

\clearpage
\section{The explicit formula and scalar energy}\label{sec:explicit}

Let \(E/\Q\) be finite Galois of degree \(e\) with group \(G\).
Until the comparison with heights we allow either signature. We use
natural logarithms and write \(\exp(x)\) for the exponential when there
could be confusion with the degree.
Choose unitary representatives \(\rho\) of the irreducible complex
representations of \(G\), of degree \(r_\rho\), character \(\chi_\rho\)
and Artin conductor \(q_\rho\). For \(v\mid p\) let \(I_v\) denote
inertia and \(\phi_v\) a lift of arithmetic Frobenius. Put
\begin{equation}\label{eq:logder}
 \begin{aligned}
 c_\rho(p^k)&=\Tr\big(\rho(\phi_v^k)\mid V_\rho^{I_v}\big),\\
 d_\rho(s)&=-\frac{L'}{L}(s,\rho)
   =\sum_p\sum_{k\ge1}\frac{c_\rho(p^k)\log p}{p^{ks}}
                      \qquad(\Re s>1).
 \end{aligned}
\end{equation}
Write \(b_{p^k,\rho}=c_\rho(p^k)\log p\), with \(b_{n,\rho}=0\)
away from prime powers.
The trace is independent of \(v\) and the choice of lift. Write
\(\Gamma_{\R}(s)=\pi^{-s/2}\Gamma(s/2)\). With \(c\) a complex
conjugation, possibly the identity, and \(r_\pm\) the dimensions of
its two eigenspaces, our completion is
\[
 \Lambda(s,\rho)=q_\rho^{s/2}
    \Gamma_{\R}(s)^{r_+}\Gamma_{\R}(s+1)^{r_-}L(s,\rho).
\]
Brauer induction expresses this as a quotient of products of completed
\(L\)-functions of primitive Hecke characters of finite order.
It gives meromorphic continuation and
\(\Lambda(s,\rho)=\epsilon_\rho\overline{\Lambda(1-\bar s,\rho)}\),
where \(|\epsilon_\rho|=1\). The only orders outside the open strip
\(0<\Re s<1\) are the two simple poles at \(0,1\) for the trivial
representation. Indeed, nonvanishing on the edge for Hecke functions
and Frobenius reciprocity give order
\(-\langle\chi_\rho,1\rangle\) at \(1\), and reflection treats \(0\).
See \cite{Brauer,Horawa}. We count a zero positively and a pole
negatively.

\subsection{The prime sum and the polar term}

Use the inner product \(\langle a,b\rangle=\E_g a_g\overline{b_g}\)
on \(\C^G\), linear in the first variable, with the uniform probability
measure. Write \(\Pi_\rho\) for projection onto the span of the matrix
coefficients \(g\mapsto\rho(g)_{ij}\). For a compactly supported
function \(F\colon\R\to\C^G\) of bounded variation set
\[
 F_\rho=\Pi_\rho F,\qquad
 F_1(y)=\E_g F_g(y),\qquad
 \widehat F(t)=\int_{\R} F(y)\exp(ity)\,dy .
\]
We identify the trivial component with its constant value.
Choose \(v\mid p\) with probability \(n_v=[E_v:\Q_p]/e\) and then
\(\tau\) uniformly in \(\phi_v^k I_v\), independently of \(g\).
Define the real quadratic forms
\begin{equation}\label{eq:pj}
\begin{aligned}
 \mathcal P(F)
 &=\Re\sum_{p,k\ge1}\frac{\log p}{p^{k/2}}
   \int_{\R}\E_{g,\tau}
       F_g(y)\overline{F_{\tau^{-1}g}(y-k\log p)}\,dy ,\\
 \mathcal J(F)
 &=\Re\big(\widehat F_1(i/2)\overline{\widehat F_1(-i/2)}\big).
\end{aligned}
\end{equation}
The index \(p\) always runs over primes. Only shifts shorter than the
diameter of the support contribute. A common translation of \(F\)
leaves both forms unchanged.

The law of \(\tau\) is invariant under conjugation. On a matrix
coefficient space, averaging \(b(\tau^{-1}g)\) therefore has multiplier
\(\overline{c_\rho(p^k)}/r_\rho\). Indeed, averaging over \(I_v\)
first projects onto inertia invariants, and averaging the conjugates
of the resulting operator preserves the trace. Hence
\begin{equation}\label{eq:schur}
 \mathcal P(F)=\sum_{\rho\in\widehat G}\frac1{r_\rho}
 \Re\sum_{p,k\ge1}\frac{c_\rho(p^k)\log p}{p^{k/2}}
 \int_\R\langle F_\rho(y),F_\rho(y-k\log p)\rangle\,dy .
\end{equation}
The conjugate on the multiplier disappears because it acts on the
second argument. In particular the sign of the Fourier transform and
the choice of Frobenius in \eqref{eq:logder} agree for complex characters.

\subsection{The signed formula}

For real \(t\), let \(\psi=\Gamma'/\Gamma\) and define
\begin{align}
 J(t)&=\int_0^\infty\frac{1-\cos(tx)}{2\sinh(x/2)}\,dx,\notag\\
 M_\rho(t)&=\log q_\rho+\sum_{j=0,1}r_{(-1)^j}
     \left(\Re\psi\left(\frac{1/2+j+it}2\right)-\log\pi\right)\notag\\
 &=\log q_\rho+r_\rho\big(-\gamma_{\rm E}-\log(8\pi)+J(t)\big)
            -\frac{\pi\chi_\rho(c)}{2\cosh(\pi t)} .\label{eq:gamma}
\end{align}
Here \(\gamma_{\rm E}\) is Euler's constant. To see the last line,
take the mean and the difference of the two digammas. Duplication
gives the real part of \(\psi(1/2+it)-\log 2\) for the mean. The
series for \(\psi\) gives
\(\Re\psi(1/2+it)-\psi(1/2)=J(t)\).
Reflection gives \(\pi/\cosh(\pi t)\) for the real part of the
second digamma minus the first.

For a scalar or vector function \(V\) set
\begin{equation}\label{eq:wrho}
 \begin{split}
 W_\rho(V)={}&\int_\R M_\rho(t)\|\widehat V(t)\|^2\frac{dt}{2\pi}\\
  &-2\Re\sum_{p,k\ge1}\frac{c_\rho(p^k)\log p}{p^{k/2}}
    \int_\R\langle V(y),V(y-k\log p)\rangle\,dy .
 \end{split}
\end{equation}
Denote the sum of the first terms for \(V=F_\rho\), with weights
\(1/r_\rho\), by \(\mathcal A(F)\). We call the requirement that
all zeros and poles of the completions in the open strip have real
part \(1/2\) the \emph{line condition}. Under this condition write
\(m_{\rho,\gamma}=\operatorname{ord}_{1/2+i\gamma}\Lambda(s,\rho)\).

\begin{theorem}[Signed explicit formula]\label{thm:weil}
Under the line condition, for compactly supported functions of bounded
variation,
\begin{align}
 W_\rho(V)&=\sum_{\gamma}m_{\rho,\gamma}\|\widehat V(\gamma)\|^2
  -2\mathbf1_{\rho=1}\Re\langle\widehat V(i/2),\widehat V(-i/2)\rangle ,
  \label{eq:signed-explicit}\\
 2(\mathcal P-\mathcal J)(F)
   &=\mathcal A(F)-
    \sum_{\rho\in\widehat G}\frac1{r_\rho}\sum_{\gamma}
           m_{\rho,\gamma}\|\widehat F_\rho(\gamma)\|^2 .
 \label{eq:weil}
\end{align}
The sums are absolutely convergent.
\end{theorem}

\begin{proof}
For smooth \(V\) put
\[
 K(x)=\int_\R\langle V(y),V(y-x)\rangle\,dy,\qquad
 H(s)=\int_\R K(x)\exp((s-1/2)x)\,dx .
\]
By Fubini,
\[
 H(1/2+z)=\langle\widehat V(-iz),\widehat V(i\bar z)\rangle .
\]
Thus \(H(1-\bar s)=\overline{H(s)}\),
\(H(1/2+it)=\|\widehat V(t)\|^2\), and the sum \(H(0)+H(1)\)
equals \(2\Re\langle\widehat V(i/2),\widehat V(-i/2)\rangle\).
Integrate \(H\Lambda'/\Lambda\) on the vertical lines \(2\) and
\(-1\), upwards, subtracting the second integral from the first,
with measure \(ds/(2\pi i)\). By the functional equation the result
is twice the real part of the first integral. The residues give the
right side of \eqref{eq:signed-explicit}. Move just the conductor and
gamma terms in the first integral to the critical line. They give the
first term of \eqref{eq:wrho}. For the other term use
\eqref{eq:logder} and Fourier inversion, which gives
\(n^{-1/2}K(\log n)\) for the integral of \(H(s)n^{-s}\).

For clarity, the contour argument only needs the classical analytic
theory of the finitely many Hecke factors in a Brauer expression.
After removal of the possible poles at zero and one, each completed
Hecke factor is entire of order one \cite[\S2]{TZ}.
Hence its zeros \(w\), with multiplicity, have
\(\sum_w(1+|w|^2)^{-1}<\infty\). At heights in \([n,n+1]\) and in
\([-n-1,-n]\) one can avoid all their ordinates by \(n^{-4}\) for
large \(n\), since there are \(O_E(n^2)\) relevant zeros up to height
\(2n+4\). On these horizontal segments the logarithmic derivatives
grow at most polynomially by the Hadamard products. Indeed the tails
past radius \(2n+4\) are bounded by a constant times
\(n\sum_{|w|>2n+4}|w|^{-2}\). The rapid decay of \(H\) in the strip
then suffices.

Finally convolve \(V\) with a smooth approximate identity of bounded
support. The supports stay in one compact interval, the variations
are uniformly bounded, and the real Fourier transforms are
\(O_V((1+|t|)^{-1})\). Since \(M_\rho(t)=O_E(\log(2+|t|))\), dominated
convergence applies on both spectral sides. The finite correlations
converge by \(L^2\) convergence. This proves the first identity and
\eqref{eq:schur} gives the second.
\end{proof}

\begin{lemma}\label{lem:bv}
Partition the real axis into intervals \(I\) of length \(\log 2\).
For \(N_I(F)=\max_g(\|F_g\|_{\infty,I}+\operatorname{Var}_I F_g)\),
\[
             |\mathcal A(F)|\ll_E \sum_I N_I(F)^2 .
\]
\end{lemma}

\begin{proof}
In \eqref{eq:gamma} all terms except \(J(t)\) are bounded.
By Plancherel, the contribution of \(J\) is
\[
 \frac12\int_0^\infty
  \frac{\int_\R\|F(y)-F(y-x)\|^2\,dy}{2\sinh(x/2)}\,dx .
\]
For \(0<x<\log 2\), integrate the variation measure on \([y-x,y]\)
when both points belong to the same interval. The integral of the
absolute difference on those \(y\) is bounded by \(x\) times the
variation in that interval. A second factor costs at most twice
the supremum there. The \(y\) crossing a boundary occupy length
\(x\) per boundary and use the two neighboring suprema. The numerator
is therefore \(O(x\sum_I N_I(F)^2)\). For larger \(x\) use
\(4\|F\|_2^2\) and the integrable tail of the kernel.
\end{proof}

\subsection{The height normalization}

We now assume that \(E\) is totally imaginary. For characters of a
cyclotomic quotient, \cite[Lemma~9.9]{ASH} computes the scalar
energy of \cite[\S8.1]{ASH} by the explicit formula. We give the
projection onto every irreducible matrix coefficient space, keeping
the orders of poles with their signs. At a slot
\((g,u)\in G\times(0,\infty)\) let \(f_g(u)\)
be a compactly supported real step function with finitely many pieces.
We ignore endpoints. Put
\[
 R(f)=\sum_g\int_0^\infty f_g(u)\frac{du}{u^2},\qquad
 B(f)=\sum_g\int_0^\infty f_g(u)\frac{du}{u},\qquad
 F_g(y)=\exp(-y/2) f_g(\exp y).
\]
The measures \(dR,dB\) include the sum over labels when integrated
on slots. Thus \(R(f^2)=e\|F\|_2^2\) and
\(\mathcal J(F)=B(f)R(f)/e^2\).
Let \(\nu_v\) be the additive valuation with \(\nu_v(p)=\log p\),
let \(\delta_v\) be the valuation of the different and put
\(D_E=\sum_v n_v\delta_v=e^{-1}\log|\operatorname{disc}E|\).
Here and below an unqualified \(v\) in a sum of local terms is finite.

For \(v\mid p\), take a uniformizer \(\pi_v\) and put
\(b_v(t)=\nu_v(t\pi_v-\pi_v)\) for \(1\ne t\in I_v\).
The scalar contact form of \cite[(6.3), (6.17)]{ASH} is
\begin{align*}
 C_{v,0}(f)&=\frac12\sum_g\sum_{1\ne t\in I_v} b_v(t)
       \int_0^\infty f_g(u) f_{tg}(u)\frac{du}{u^2},\\
 C_v(f)&=C_{v,0}(f)+\frac{\log p}{|I_v|}
   \sum_g\sum_{k\ge1}\sum_{\tau\in\phi_v^k I_v}
       \int_0^\infty f_g(u)f_{\tau^{-1}g}(u/p^k)\frac{du}{u^2}.
\end{align*}
At equal frequencies the factor \(1/2\) accounts for both orientations.
At unequal frequencies the larger frequency \(u\) occurs first.
Indeed, the slots \((g,u)\) and \((h,u/p^k)\) are in the same
local component precisely when \(gh^{-1}\) fixes \(v\) and acts on
residues by the \(p^k\)-power map \cite[proof of Lemma~9.9]{ASH}.
Thus \(gh^{-1}=\tau\in\phi_v^k I_v\) and \(h=\tau^{-1}g\).
In the base interval \(1\le u_0<p\), the contact for \(u=p^j u_0\)
contains \(p^{-j}\), absorbed here by \(du/u^2\).
Write \(C=\sum_v n_v C_v\) and \(C_0=\sum_v n_v C_{v,0}\).
Only finitely many places contribute. If \(P_v\) is the minimal
polynomial of \(\pi_v\) over the maximal unramified subfield,
\(P_v'(\pi_v)\) generates the different. Hence
\(\sum_{1\ne t\in I_v} b_v(t)=\delta_v\).
A change of variables and Cauchy--Schwarz give
\begin{equation}\label{eq:finite}
 C(f)=e\mathcal P(F)+C_0(f),\qquad
 |C_0(f)|\le\tfrac12 D_E R(f^2).
\end{equation}
In fact the part at equal frequencies gives exactly the conductors,
\begin{equation}\label{eq:conductor}
 \frac{D_E R(f^2)-2C_0(f)}{e}
    =\sum_\rho\frac{\log q_\rho}{r_\rho}\|F_\rho\|_2^2 .
\end{equation}
To verify this, the left side equals the integral over \(y\) of
\[
 \frac12\sum_v n_v\sum_{1\ne t\in I_v} b_v(t)
         \E_g |F_g(y)-F_{tg}(y)|^2 .
\]
Let \(I_{v,j}\) be the ramification groups in lower numbering.
Then \(b_v(t)=(\log p)|I_v|^{-1}
\#\{j\ge0:t\in I_{v,j}\}\).
The \(v\)-average over a given \(p\) makes the operator central.
Averaging over \(I_{v,j}\) projects onto its invariants, so on the
\(\rho\)-component the multiplier from \(p\) is
\[
 \frac{\log p}{r_\rho}
 \sum_{j\ge0}\frac{|I_{v,j}|}{|I_v|}
                 (r_\rho-\dim V_\rho^{I_{v,j}}).
\]
The exponent in the Artin conductor is precisely the sum here
\cite[\S5.6]{Horawa}.

For a piece \(s=(g,I)\) let \(D_s=[l_s,h_s]\) be the interval in
the reciprocal variable \(z=1/u\) and \(m_s=h_s-l_s\).
With \(L(x)=x\log x\) and \(c_\iota\) complex conjugation at an
embedding \(\iota\), put
\begin{align*}
 2\alpha_s&=L(h_s)-L(l_s)-L(m_s)
                      -(\gamma_{\rm E}+\log(2\pi))m_s ,\\
 \kappa_{st}&=\frac1{2e}\sum_\iota\iint_{D_s\times D_t}
    \left(\frac{\mathbf1_{g_s=g_t}}{|z-z'|}
      +\frac{\mathbf1_{g_s=c_\iota g_t}}{z+z'}\right)dz\,dz' .
\end{align*}
The second formula is for distinct pieces only. The two terms
correspond to disjoint cases, and a kernel with zero indicator is
omitted. For each label the pieces have disjoint interiors. Define
\begin{align}
 A_\Gamma(f)&=\sum_s\alpha_s f_s^2
                    -\sum_{\{s,t\}}\kappa_{st} f_s f_t,\notag\\
 \mathcal W(f)&=A_\Gamma(f)+\tfrac12 D_E R(f^2)
                    +B(f)R(f)/e-C(f).\label{eq:energy}
\end{align}
Each unordered pair of distinct pieces occurs once. These are the
normalizations of \cite[(5.2) and p.~145]{ASH}.

\begin{proposition}[Projection identity]\label{prop:projection}
For every real step profile, without a hypothesis on zeros or poles,
\begin{equation}\label{eq:projection}
 \frac2e\left(A_\Gamma(f)+\frac{D_E}{2}R(f^2)-C(f)\right)
       =\sum_{\rho\in\widehat G}\frac1{r_\rho} W_\rho(F_\rho).
\end{equation}
The identity also holds for the Hermitian extensions. In particular,
under the line condition
\begin{equation}\label{eq:weilsum}
 \frac2e\,\mathcal W(f)=
 \sum_{\rho\in\widehat G}\frac1{r_\rho}
       \sum_\gamma m_{\rho,\gamma}\|\widehat F_\rho(\gamma)\|^2 .
\end{equation}
Under \(\mathsf A_E\) the form \(\mathcal W\) is positive semidefinite.
\end{proposition}

\begin{proof}
Equations \eqref{eq:schur}, \eqref{eq:finite} and \eqref{eq:conductor}
give the finite terms. To check \(2A_\Gamma/e\), write
\(K(x)=\int_\R\langle F(y),F(y-x)\rangle\,dy\) for real \(F\).
The diagonal and the pairs with the same label contribute
\begin{equation}\label{eq:archkernel}
 -(\gamma_{\rm E}+\log(2\pi))K(0)+
 \int_0^\infty
       \frac{\exp(-x)K(0)-\exp(-x/2)K(x)}{1-\exp(-x)}\,dx .
\end{equation}
Indeed, \(\exp(-x/2)K(x)\) is the average integral of
\(f_g(1/z) f_g(1/(\exp(x)z))\) against \(dz\).
For one interval \([l,h]\) of width \(m\) the integral term in
\eqref{eq:archkernel}, before averaging and for value one, becomes
\[
 \int_0^\infty
  \frac{m\exp(-x)-(h\exp(-x)-l)_+}{1-\exp(-x)}\,dx
   =L(h)-L(l)-L(m),
\]
by splitting at \(\log(h/l)\). For distinct intervals use
\(z'=\exp(x)z\), so \(dx/(1-\exp(-x))=dz'/(z'-z)\) for \(z'>z\).
This also proves invariance under subdivision.
Since \(\int_0^\infty(\exp(-x)-\exp(-x/2))/(1-\exp(-x))\,dx
=-2\log 2\), \eqref{eq:archkernel} gives the multiplier
\(-\gamma_{\rm E}-\log(8\pi)+J(t)\) by Plancherel.

The conjugate pairs give
\[
 -\frac12\int_{\R^2}\frac{\E_{\iota,g}
        F_g(y) F_{c_\iota g}(y')}{2\cosh((y-y')/2)}\,dy\,dy' .
\]
The factor \(1/2\) counts each unordered pair once. The transform
of the kernel is \(\pi/\cosh(\pi t)\), by the beta integral after
exponentiation. Averaging over \(\iota\) acts on the matrix
coefficients of \(\rho\) by \(\chi_\rho(c)/r_\rho\).
This gives the last term of \eqref{eq:gamma} divided by \(r_\rho\)
and proves \eqref{eq:projection}. For a complex profile take real
parts of products with conjugation on the second factor. The same
calculation applies, with \(\Re K(x)\) in \eqref{eq:archkernel}.
Finally Theorem~\ref{thm:weil} and
\(\mathcal J(F)=B(f)R(f)/e^2\) for real \(f\) give
\eqref{eq:weilsum}. For complex \(f\) the polar term in
\eqref{eq:energy} is \(\Re(B(f)\overline{R(f)})/e\).
\end{proof}

\section{The two coordinate lines}\label{sec:axes}

In this section $E/\Q$ is totally imaginary and Galois.
We specialize the independent orders comparison of
\cite[Theorem~10.2]{ASH} to the two coordinate lines, the standard
Hermitian metrics and zero finite weights. The signs of one real
profile encode the two lines, as in \cite{Chen}. We retain the full
stability condition on this profile. It allows us to test the trivial
representation as well.

\subsection{Orders, classes and the remainder}

Let $f=(f_g)_{g\in G}$ be a real step profile with compact support in
$(0,\infty)$, and put $a=|f|$. Initially take $f$ integer valued.
On a piece $s=(g,I)$ of a common partition, impose order $a_s$ on
the first axis if $f_s>0$ and on the second if $f_s<0$. A zero piece
has no request. Writing $f^\pm=\max(\pm f,0)$, the two masses are
$R(f^+)/e$ and $R(f^-)/e$. Stability requires each to be at most
half the total, so the two masses must agree. With
$F_g(y)=\exp(-y/2)f_g(\exp y)$ and $F_1$ denoting the average over
$g$, the condition is
\begin{equation}\label{eq:axes-moment}
 \widehat F_1(i/2)=\frac1e R(f)=0 .
\end{equation}

We recall the class and envelope conventions of
\cite[Definition~9.13 and \S10.1]{ASH} for arbitrary line marks.
Join $g$ to $cg$ for every complex conjugation $c$ of $E$. The
two sides of a component consist of the labels reached from a fixed
vertex by walks of even and odd lengths, respectively. The sides may
coincide. A nonnegative step envelope $b$ of compact support satisfies
$b_g\ge a_g$ and is common to all labels on each side. Include the
cuts of $b$ in the partition, retaining pieces with $a_s=0<b_s$.
Each zero piece is a class by itself. In each other class the labels
lie in one component and the marked line before evaluation is fixed.
If a class $\mathcal N$ uses several labels, require
$a_g(u)\mathbf 1_{\{(g,u)\in\mathcal N\}}$ to be independent of $g$
on each side separately. Write $s\sim t$ for membership in the same
class. For the coordinate lines, marked pieces in one class have the
same sign.

Keep the diagonal terms of $A_\Gamma(a)$ and those for pairs in
one class. On an unordered pair of distinct pieces in different
classes replace $-\kappa_{st}a_sa_t$ by
\begin{equation}\label{eq:axes-envelope}
 \frac{\kappa_{st}}2 b_s b_t
      \left(\left(\frac{a_s}{b_s}\right)^2+
            \left(\frac{a_t}{b_t}\right)^2\right).
\end{equation}
The resulting form is $A_{*,b}(a)$, with the classes understood.
All ratios with zero denominator are taken to be zero. Since the
same class has the same sign, completing the square gives
\begin{equation}\label{eq:axes-square}
 \begin{aligned}
 \mathcal B_b(f)
   &:=\frac2e\big(A_{*,b}(|f|)-A_\Gamma(f)\big)\\
   &=\frac1e\sum_{\{s,t\}:\,s\not\sim t}
         \kappa_{st}b_sb_t
          \left(\frac{f_s}{b_s}+\frac{f_t}{b_t}\right)^2 .
 \end{aligned}
\end{equation}

Both coordinate lines are fixed by $G$ and have height zero.
The local map is the direct sum of two scalar maps. Hence its
volume is $V_v=C_v(f^+)+C_v(f^-)$ by
\cite[Lemma~6.18(a)]{ASH}, as in \cite{Chen}. The parallelogram
identity gives $2V_v-C_v(|f|)=C_v(f)$. In the normalization of
\cite[(10.2), (10.5)]{ASH}, four times the difference between
the right and left sides of the comparison is therefore
\begin{equation}\label{eq:axes-bound}
 \mathcal R_b(f):=\frac2e
      \left(A_{*,b}(|f|)+\frac{D_E}2 R(f^2)-C(f)\right).
\end{equation}
The coordinate line comparison asserts $\mathcal R_b(f)\ge0$ for
stable data. We use the formula also for real $f$ of arbitrary mass.
The projection identity \eqref{eq:projection} gives
\begin{equation}\label{eq:axes-projection}
 \mathcal R_b(f)=\mathcal B_b(f)
        +\sum_{\rho\in\widehat G}\frac1{r_\rho}W_\rho(F_\rho).
\end{equation}
In fact the pole correction $2B(f)R(f)/e^2$ in the normalized
scalar energy is absent from both sides of \eqref{eq:axes-projection}.

\begin{theorem}[Coordinate line criterion]\label{thm:axes}
For the fixed field $E$ the following assertions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every stable integer profile, the coordinate line comparison
holds with every common envelope $b_g=b_0$ and the following grouping.
At each label separately, group the positive pieces into one class
and the negative pieces into another, with zero pieces left separate.
\item $\mathsf A_E$ holds.
\item For every stable real profile, every allowed grouping and every
allowed envelope, the remainder satisfies the identity
\begin{equation}\label{eq:axes-exact}
 \mathcal R_b(f)=\mathcal B_b(f)+
   \sum_{\rho\in\widehat G}\frac1{r_\rho}
       \sum_\gamma m_{\rho,\gamma}
                        \|\widehat F_\rho(\gamma)\|^2 .
\end{equation}
Here the inner sum is over the real ordinates of zeros and poles of
$\Lambda(s,\rho)$ on $\Re s=1/2$, with signed orders
$m_{\rho,\gamma}=\operatorname{ord}_{1/2+i\gamma}\Lambda(s,\rho)$.
All terms on the right are nonnegative.
\end{enumerate}
\end{theorem}

Under $\mathsf A_E$, Theorem~\ref{thm:weil} applied to
\eqref{eq:axes-projection} gives \eqref{eq:axes-exact}. The two
poles of the trivial completion contribute
$-2\Re(\widehat F_1(i/2)\overline{\widehat F_1(-i/2)})$,
which vanishes by \eqref{eq:axes-moment}. For unrestricted $f$ one
adds this term to the right of \eqref{eq:axes-exact}. Every signed
order on the line is nonnegative under $\mathsf A_E$. This proves
that the second assertion implies the third. The third implies the
first by \eqref{eq:axes-square}. We prove the remaining implication
below.

\subsection{Removing a continuous error}

The next lemma explains why it suffices to majorize the class
correction by a continuous spectral density. We use a compactly
supported convolution to bound the Laplace transform in the open
half plane and a second family of tests to read individual orders
on its boundary.

\begin{lemma}\label{lem:axes-positive}
Suppose that for each irreducible $\rho$ there is a real continuous
function $D_\rho$ of at most polynomial growth such that
\begin{equation}\label{eq:axes-positive}
 W_\rho(H)+\int_\R D_\rho(t)|\widehat H(t)|^2\,\frac{dt}{2\pi}
       \ge0
\end{equation}
for all $H\in C_c^\infty(\R,\C)$, with the sole restriction
$\widehat H(i/2)=0$ when $\rho=1$. Then $\mathsf A_E$ holds.
\end{lemma}

\begin{proof}
Fix $\rho$. Use the coefficients of \eqref{eq:logder} and put
\[
 \mu_+=\sum_{n\ge2}\frac{b_{n,\rho}}{\sqrt n}\,\delta_{\log n},
 \qquad \mu=\mu_++\overline{\check\mu_+},
\]
where the check reflects a measure in the origin. These are locally
finite measures. For $\widetilde H(y)=\overline{H(-y)}$ the value of
$\mu$ on $H*\widetilde H$ is precisely the prime sum subtracted in
\eqref{eq:wrho}. In particular, the coefficient at positive $\log n$
is $b_{n,\rho}/\sqrt n$ even for a nonreal character.

Use the polynomials
\[
 P(z)=
 \begin{cases}
  1&\rho\ne1,\\
  1/4-z^2&\rho=1,
 \end{cases}
 \qquad p(t)=P(it),
 \qquad \partial=\frac{d}{dy}.
\]
For any $U\in C_c^\infty(\R,\C)$ take $H=U$ for $\rho\ne1$ and
$H=U'-U/2$ for $\rho=1$. In the second case integration by parts
gives $\int H(y)\exp(-y/2)\,dy=0$. In either case
\[
 H*\widetilde H=P(\partial)(U*\widetilde U),\qquad
             |\widehat H(t)|^2=p(t)|\widehat U(t)|^2
                        \quad(t\in\R).
\]
Thus the distribution on compactly supported smooth functions
\[
 T(\phi)=\int_\R p(t)(M_\rho(t)+D_\rho(t))
                    \widehat\phi(t)\,\frac{dt}{2\pi}
               -(P(\partial)\mu)(\phi)
\]
satisfies $T(U*\widetilde U)\ge0$. Here $P$ is even, so its
distributional transpose is the same operator.

Choose a real nonnegative smooth function $u$ of integral one,
supported in $[-a,a]$ with $0<2a<\log2$. Put $K=u*\widetilde u$,
which is real and even. The positive semidefinite sesquilinear form
$(U,V)\mapsto T(U*\widetilde V)$ satisfies Cauchy--Schwarz by
polarization. With $\tau_xu(y)=u(y-x)$ we have
$(\tau_xu)*\widetilde{\tau_xu}=K$ and
$(\tau_xu)*\widetilde u=K(\cdot-x)$. Hence
\[
             |T(K(x-\cdot))|\le T(K)\qquad(x\in\R).
\]
The integral part of $T$ on these translates is uniformly bounded,
since translation contributes a factor of modulus one and $\widehat K$
is rapidly decreasing. Consequently $K*P(\partial)\mu$ is bounded.
The terms supported originally at negative $\log n$ do not contribute
for $x\ge0$, and
\[
 U_+(x):=(K*P(\partial)\mu_+)(x)
\]
vanishes for $x<\log2-2a$. This proves boundedness of $U_+$ on the
whole real line without any growth assumption on $\mu$ at infinity.

It follows that $\int_0^\infty U_+(x)\exp(-zx)\,dx$ is holomorphic
on $\Re z>0$. For $\Re z>1/2$ the series of absolute values in
\eqref{eq:logder} converges. Moving the derivatives onto $K$ and
integrating each translate over its full support gives
\begin{equation}\label{eq:axes-laplace}
 \int_0^\infty U_+(x)\exp(-zx)\,dx
     =\widehat K(iz)P(z)d_\rho(1/2+z).
\end{equation}
The right side continues meromorphically by Brauer induction and
the functional equations of Hecke functions
\cite{Brauer,Horawa}. At any prescribed $z_0$ with $\Re z_0>0$,
choose the support of $u$ sufficiently small to have
$\widehat K(iz_0)\ne0$. Indeed $K$ has mass one, is nonnegative and
is supported in $[-2a,2a]$, so this transform tends to one as
$a\downarrow0$. Equation~\eqref{eq:axes-laplace} now excludes every
pole of $d_\rho(1/2+z)$ in this half plane, with the sole possible
exception of $z=1/2$ for the trivial representation. This exception
is the known simple pole of $\zeta(s)$ at $s=1$.

Every zero or pole of $L(s,\rho)$ gives a pole of $d_\rho(s)$.
The completing factors are holomorphic and nonvanishing on
$\Re s\ge1/2$. Applying this argument also to the dual and using the
functional equation shows that all zeros and poles of the completion
lie on $\Re s=1/2$, apart from the two poles at $0,1$ for $\rho=1$.
This proves RH for the trivial component, whose completion has no
other poles. It has no zero at the real point on the line either.
Indeed, for real $0<s<1$ the alternating series
$\sum_{n\ge1}(-1)^{n-1}n^{-s}=(1-2^{1-s})\zeta(s)$ is strictly
positive by pairing consecutive terms, so $\zeta(s)<0$.

For $\rho\ne1$ it remains to exclude poles on the line. Fix a real
ordinate $\gamma_0$, take $\varphi\in C_c^\infty(\R)$ of integral
one, and for $L\ge1$ use
\[
 H_L(y)=L^{-1}\exp(-i\gamma_0 y)\varphi(y/L),\qquad
 \widehat H_L(t)=\widehat\varphi(L(t-\gamma_0)).
\]
The error integral in \eqref{eq:axes-positive} is $O_{\rho,\gamma_0,\varphi}(1/L)$
by a change of variables and rapid decay. By the signed formula
of Theorem~\ref{thm:weil},
\[
 W_\rho(H_L)=
    \sum_\gamma m_{\rho,\gamma}
        |\widehat\varphi(L(\gamma-\gamma_0))|^2
        \longrightarrow m_{\rho,\gamma_0},
\]
where the order at a regular nonzero value is zero. The absolute
summability with weight $(1+\gamma^2)^{-1}$ proved in
Theorem~\ref{thm:weil} and rapid decay give a summable majorant
independent of $L\ge1$.
Thus $m_{\rho,\gamma_0}\ge0$, including at $\gamma_0=0$. The use of a
complex test isolates the specified ordinate even when the character
is nonreal. This proves $\mathsf A_E$.
\end{proof}

\subsection{Testing a single character}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:axes}]
Assume the first assertion. Fix an irreducible unitary representation
$\rho$ with character $\chi$ and dimension $r=r_\rho$. Take a complex
test $H$ as in Lemma~\ref{lem:axes-positive} and set
\[
       f_g(u)=\sqrt u\,\chi(g)H(\log u),\qquad
       F_g(y)=\chi(g)H(y).
\]
The real and imaginary parts both have zero $R$-mass. For $\rho\ne1$
this follows from $\sum_g\chi(g)=0$. For $\rho=1$ it follows from
the stipulated moment of $H$. The latter condition does not require
pointwise cancellation over the labels.

We pass to these tests from integral orders. Choose rational
$0<l<h$ so the support is interior to $[l,h]$ in the $u$ variable.
Divide $[l,h]$ into equal intervals of mesh $\tau\downarrow0$, with
left endpoints $u_j$. On each interval approximate the real and
imaginary parts of $f_g(u_j)$ within $\tau^2$ by rational numbers.
For $\rho\ne1$ enforce zero sum at each interval by adjusting the
last label, at cost $O_E(\tau^2)$. For $\rho=1$ use the same
approximations at every label and subtract their mean for the measure
$du/u^2$ on $[l,h]$. This is a rational correction in each real
component, since every interval has rational mass. It tends to zero
by the moment condition. Denote the resulting complex step profile
by $f^{(\tau)}$, constant on each $[u_j,u_j+\tau)$ and zero
outside $[l,h)$. On the common partition take
$b_j=B_0\sqrt{u_j}$ with $B_0>r\|H\|_\infty$, and zero outside.
For small enough mesh this dominates both real components. Clearing
the denominators of the values and scaling the envelope by the same
positive integer, then dividing by its square, proves the comparison
for each component with this envelope.

Write
\[
 F^{(\tau)}_g(y)=\exp(-y/2)f^{(\tau)}_g(\exp y),\qquad
 P^{(\tau)}_g(y)=u_j^{-1/2}f^{(\tau)}_g(u_j)
       \quad (u_j\le\exp y<u_j+\tau).
\]
Both are extended by zero and converge uniformly to $F$.
Their total variations are bounded independently of the mesh.
Indeed the left samples of a smooth function have uniformly bounded
variation, the rounding errors contribute $O_E(\tau)$ in variation,
and the constant mean correction contributes only at the endpoints.
The factors $u_j^{-1/2}$ and $\exp(-y/2)$ on the compact interval
have bounded variation as well.

Add \eqref{eq:axes-projection} for the real and imaginary parts.
The sum of the two projection terms is the Hermitian extension
evaluated on $F^{(\tau)}$. Indeed the form on profiles comes from a
real symmetric form, or equivalently one may pair the terms for
$\xi$ and $\bar\xi$ using
$W_{\bar\xi}(\overline V)=W_\xi(V)$. Passing to the limit gives
$W_\rho(H)/r$, since $\chi$ belongs to the matrix coefficient space
of $\rho$ and has norm one in normalized counting measure. For this
limit only finitely many prime powers can occur by the fixed support.
For the integral in \eqref{eq:wrho}, bounded variation gives the
uniform Fourier bound $O((1+|t|)^{-1})$ and $M_\xi(t)$ has at most
logarithmic growth.

We bound the sum of the two class corrections by the kernel argument
of \cite{Chen}, keeping a continuous error. Write $P=P^{(\tau)}$ and
$\lambda(y)=\sqrt{u_j}\exp(-y/2)\le1$ on the $j$th interval in
logarithmic coordinates. Then
$f^{(\tau)}_g(\exp y)/b_j=P_g(y)/B_0$.
At a fixed label the terms in \eqref{eq:axes-square} for either
component occur only for opposite signs or when at least one value
is zero. The square of the sum of the two signed ratios is then
bounded by the square of their difference. Add the bounds for the
two components to obtain a squared modulus. With $z=\exp(-y)$ and
$z'=\exp(-y')$, for $y>y'$ the kernel transforms as
\[
 \frac{\exp((y+y')/2)|dz\,dz'|}{|z-z'|}
                  =\frac{dy\,dy'}{2\sinh((y-y')/2)} .
\]
Since $\kappa_{st}$ is half the kernel integral for identical labels,
dropping $\lambda(y)\lambda(y')$ and extending the integration by
nonnegative terms bounds this part of the correction by
\[
 \frac12\int_0^\infty
      \frac{\int_\R\|P(y)-P(y-x)\|^2\,dy}{2\sinh(x/2)}\,dx .
\]
The norm here uses the uniform probability on $G$. For each component
$V$ of $P$, the integral of $|V(y)-V(y-x)|^2$ is at most
$2\|V\|_\infty |x|\operatorname{Var}(V)$ by integrating its variation
measure. The integral is also bounded by $4\|V\|_2^2$. Dominated
convergence and Plancherel therefore give the limiting upper bound
\[
                   \int_\R J(t)|\widehat H(t)|^2\,\frac{dt}{2\pi}.
\]

For a fixed embedding the unordered pairs $\{g,cg\}$ partition $G$.
The reflected kernel transforms into $k(y-y')$, where
$k(x)=1/(2\cosh(x/2))$, with the same exponential factor as above.
The two component squares combine after cancellation of $B_0^2$.
Dropping $\lambda(y)\lambda(y')\le1$ before expanding the square
and extending the integral to the whole plane gives the upper bound
\[
 \frac{1}{2e}\sum_{\{g,cg\}}\iint_{\R^2}
    k(y-y')|P_g(y)+P_{cg}(y')|^2\,dy\,dy' .
\]
As $k$ is integrable this converges to the same expression with
$P_g(y)$ replaced by $\chi(g)H(y)$. The two squared moduli contribute
$(\pi/2)\|H\|_2^2$ since $\int k=\pi$. In the mixed term, passing
from unordered pairs to all $g$ introduces a factor $1/2$. Schur
orthogonality gives
$e^{-1}\sum_g\chi(g)\overline{\chi(cg)}=\chi(c)/r$,
which is real and independent of the embedding.
Substitution of $v=\exp x$ in the Fourier integral gives
$\widehat k(t)=\int_0^\infty v^{-1/2+it}(1+v)^{-1}\,dv
=\pi/\cosh(\pi t)$ by the beta integral. Thus the mixed term is
\[
       \frac{\chi(c)}{2r}\int_\R\frac{\pi}{\cosh(\pi t)}
                                    |\widehat H(t)|^2\,\frac{dt}{2\pi}.
\]
Let $B_\tau$ be the sum of the two class corrections. The coordinate
comparison at each mesh and the preceding upper bounds give
\[
 -\frac{W_\rho(H)}{r}
 \le \liminf_{\tau\downarrow0} B_\tau
 \le \limsup_{\tau\downarrow0} B_\tau
 \le \frac1r\int_\R D_\rho(t)|\widehat H(t)|^2\,\frac{dt}{2\pi},
\]
which is \eqref{eq:axes-positive} with
\[
       D_\rho(t)=rJ(t)+\frac{\pi r}{2}
                         +\frac{\pi\chi(c)}{2\cosh(\pi t)} .
\]
This density is continuous and grows at most logarithmically.
Lemma~\ref{lem:axes-positive} proves $\mathsf A_E$.
\end{proof}

\section{Strictly stable tests in a prescribed rank}\label{sec:geometry}

Let \(E/\Q\) be totally imaginary and Galois, and fix any one
integer \(r\ge2\). We show that the Artin assertion
\(\mathsf A_E\) is equivalent to a family of spectral height
inequalities in \(E^r\) in which all the data are strictly stable
over \(\C\). The rows come from two fixed rational orthonormal bases.
For the forward implication we prove a stronger inequality, with
the entire height term omitted, for a larger class of filtrations.
The proof compares intersections in the local volume with products
of orthogonal projections in a single complex vector space.

\subsection{Filtrations, flags and heights}

We recall the conventions of \cite[\S\S 2--3]{Rank}. Let \(V=E^r\) be the
row space. At \(s=(g,z)\) take a decreasing filtration
\(V\supseteq K_{s,1}\supseteq K_{s,2}\supseteq\cdots\) by
\(E\)-subspaces, eventually zero. The data are constant on a
finite interval partition for each label and vanish outside a
compact subinterval of \((0,\infty)\). Repetitions are allowed.
All subspaces are specified before applying \(g\). Put
\[
 q_{s,i}=\#\{j:\dim K_{s,j}\ge i\},\qquad
 \mu_s=\frac1r\sum_i q_{s,i},\qquad
 a_{s,i}=q_{s,i}-\mu_s,\qquad a_s=(a_{s,i})_{i=1}^r .
\]
For each finite place \(v\) fix a complete flag
\(0=H_{v,0}<H_{v,1}<\cdots<H_{v,r}=V\) over \(E\), with
\(\dim H_{v,i}=i\), and real weights
\(w_{v,1}\ge\cdots\ge w_{v,r}\) of sum zero. Only finitely many
places have nonzero weights. Write
\(\beta_{v,i}=w_{v,i}-w_{v,i+1}\) for \(i<r\). Define
\begin{align*}
 a_v(U)&=w_{v,r}\dim U+\sum_{i<r}\beta_{v,i}\dim(U\cap H_{v,i}),\\
 \mathcal M(U)&=\frac1e\int\sum_j\dim(U\cap K_{s,j})\,dR(s)
                             +\sum_v n_v a_v(U),&
 \Delta&=\frac{\mathcal M(V)}r=\frac{R(\mu)}e .
\end{align*}
We call the data \emph{semistable} if
\(\mathcal M(U)\le\Delta\dim U\) for every subspace over \(E\).
They are \emph{geometrically strictly stable} if the inequality is
strict for every nonzero proper complex subspace after extension
along each embedding \(E\hookrightarrow\C\).

Choose Hermitian metrics at infinity, conjugate at conjugate
embeddings. For the exterior product \(\omega\) of a basis of
\(U\ne0\) use the absolute logarithmic height
\[
 H(U)=\frac1e\sum_{\iota:E\hookrightarrow\C}\log\|\iota\omega\|_\iota
                 -\sum_v n_v\min_I\nu_v(\omega_I),\qquad H(0)=0 .
\]
The coordinates are Pl\"ucker coordinates, and the norm at
infinity is induced on the exterior power. Set
\begin{equation}\label{geo:phi}
 \Phi=\frac1e\int\left(\sum_j H(K_{s,j})-\mu_s H(V)\right)dR(s)
    +\sum_v n_v\sum_i w_{v,i}
                   \bigl(H(H_{v,i})-H(H_{v,i-1})\bigr).
\end{equation}

The archimedean form uses the same sides of the graph of labels
as in the scalar envelope. Take a nonnegative step envelope
\(b_s\ge\max_i|a_{s,i}|\) of compact support, constant in the
label on each side at a given frequency. On a common partition,
each piece with \(a_s=0\) forms a singleton class. In any other
class the labels belong to one component and all the filtrations
admit a common refining complete flag. If a class uses several
labels, the centered vector on that class, extended by zero,
must be independent of the label on each side. Write \(s\sim t\)
for membership in the same class. With \(\alpha_s\) the coefficient
of the square at \(s\) in \(A_\Gamma\), put
\begin{equation}\label{geo:envelope}
 \begin{split}
 \mathcal A_{*,b}(a)
   ={}&\sum_s\alpha_s\|a_s\|^2
           -\sum_{\{s,t\}:s\sim t}\kappa_{st}\langle a_s,a_t\rangle\\
      &+\frac12\sum_{\{s,t\}:s\not\sim t}
        \kappa_{st}b_sb_t
          \left(\left\|\frac{a_s}{b_s}\right\|^2+
                \left\|\frac{a_t}{b_t}\right\|^2\right).
 \end{split}
\end{equation}
The pairs are unordered and distinct. All ratios with zero
denominator are set to zero. This is the vector version of
\eqref{eq:axes-envelope}.

\subsection{The finite places}

We specify the local hypothesis that will allow us to remove
\(\Phi\). For \(v\mid p\), fix \(1\le u<p\) and align the slots as
\(\tau=(g,k)\) at \(s=(g,p^ku)\). In the notation of
\cite[\S 6.2]{ASH}, the component of \(\tau\) is
\[
       c(\tau)=(w,\mathrm{Fr}^{-k}\bar g),\qquad w=g^{-1}v,
\]
where \(\bar g\) is the residue embedding at \(w\) induced by \(g\)
and the chosen embedding at \(v\), and \(\mathrm{Fr}\) is the
\(p\)-power Frobenius. Write \(K_{\tau,j}=K_{s,j}\).
We use the following condition.

\begin{definition}\label{geo:coordinates}
The data \emph{admit integral coordinates on each orbit} if, for
each \(v\mid p\), almost every \(u\in[1,p)\), and each component
\(c=(w,\rho)\) separately, there is a basis of \(\OO_{E_w}^r\)
such that all the \(K_{\tau,j}\) for \(c(\tau)=c\) and all
\(H_{v,i}\) for \(\beta_{v,i}>0\), extended to \(E_w\), are spanned
by subsets of this basis. The basis may vary with \(v,u,c\).
\end{definition}

We use the saturated volume \(\mathfrak d_v\) of \cite{Rank}.
Here are its local rules and the role of the component.
In \(S=A_{\mathrm{inf}}\otimes_\Z\OO_E\), with
\(A_{\mathrm{inf}}=W(\OO_{\C_p^\flat})\), the evaluation
\(\theta_\tau(x\otimes y)=\theta(\varphi^k x)\iota_v g(y)\)
uses just the factor \(S_{c(\tau)}\) of \(S=\prod_c S_c\).
Each \(S_c\) is a domain. On the indicated factor \(\theta_\tau\)
is onto \(\OO_{\C_p}\), with kernel generated by a regular
element \(\xi_\tau\). Take \(\xi_\tau=1\) on all other factors.
The contact
\(c_{\tau\tau'}=p^{-k}\nu_v(\theta_\tau(\xi_{\tau'}))\)
of distinct slots vanishes across components. The coefficient ring
\(\OO_{E_w}\) acts in \(S_c\) through the second factor.

On the component \(c\) take an integral invertible row matrix \(F\)
adapted to the flag at \(v\), and begin with input columns
\[
                   F^{-1}\diag_i(T_{uw_{v,i}})S_c^r .
\]
Here \(T_x\) is a Teichm\"uller lift of tilt valuation \(x\).
At fixed \(u\) first take ordered shifts in the value group and make
them nonnegative by a common translation. For real shifts use
continuity, approximating equal shifts by equal values and preserving
the ordering. For each \(\tau\) in this component
choose rows adapted to the filtration, giving a basis of
\((K_{\tau,j}\otimes_E E_w)\cap\OO_{E_w}^r\) at
every layer \(j\). Such bases exist by successive extension of
bases of saturated submodules. Request row \(i\) to order
\(q_{\tau,i}\), that is, impose divisibility of its output by
\(\xi_\tau^{q_{\tau,i}}\). Each next layer has pivot equal to
the minimum valuation of a nonzero evaluation after dividing out
the previous powers for that row, on the kernel of all preceding
requests. Sum the pivots with factors \(p^{-k}\) and integrate
against \(du/u^2\) over \([1,p)\) to obtain \(\mathfrak d_v\).
The calculation is additive across components. Changes of the
adapted integral bases preserve the result. For the rows this
uses integral combinations of rows of at least the required
order. For the flag it uses the fact that a change preserving
the strict weight prefixes and its inverse preserve the shifted
input lattice. These statements and extension to signed real
shifts follow from \cite[Definition 6.17 and Lemma 6.18]{ASH}.

The local gain \(G_v\) and the intersection sum \(\mathcal I_v\)
are defined by
\begin{align}
 eG_v&=\mathfrak d_v-rC_v(\mu)-\tfrac12\delta_v R(\|a\|^2),
                                                        \label{geo:gain}\\
 \mathcal I_v
  &=\int_1^p\sum_{\{\tau,\tau'\}}c_{\tau\tau'}
       \sum_{i,j}\dim(K_{\tau,i}\cap K_{\tau',j})\,\frac{du}{u^2}
       +\int\sum_j a_v(K_{s,j})\,dB(s).                 \label{geo:intersection}
\end{align}
The dimensions here are taken over \(E\), before applying the
automorphisms. On one component scalar extension to \(E_w\)
preserves all these intersections. The sums over \(v\) below
are finite. Indeed, for large unramified \(p\) with zero flag
weights, the bounded range of frequencies allows only one
\(k\) per orbit, and distinct labels at that \(k\) occupy
distinct components. A single filtration admits a saturated
adapted basis.

\begin{lemma}\label{geo:integral}
We have \(Z_v:=\mathfrak d_v-\mathcal I_v\ge0\).
Under Definition~\ref{geo:coordinates} one has \(Z_v=0\).
\end{lemma}

\begin{proof}
First suppose there is a common integral basis on the component.
Order it by decreasing flag weights. The input and all the
requests split into scalar coordinates. If coordinate \(l\)
has weight \(w_{v,l}\) and occurs in \(q_{\tau}(l)\) layers at
\(\tau\), its contribution at \(u\) is
\[
  uw_{v,l}\sum_{\tau\in c}q_{\tau}(l)
        +\sum_{\{\tau,\tau'\}\subset c}
                         c_{\tau\tau'}q_{\tau}(l)q_{\tau'}(l).
\]
Indeed each scalar layer multiplies the kernel generator by its
parameter. At the next layer division cancels the factors from
that slot, leaving one contact from each previous layer at any
other slot, together with the original shift. Summing over
coordinates gives the intersections in \eqref{geo:intersection}.
For the flag contribution use \(u\,du/u^2=dz/z\) when \(z=p^ku\).

For the lower bound without a common basis, work on one
component with nonnegative shifts in the value group. Complete
the requests at one slot before continuing to the next. At slot
\(\tau=(g,k)\), impose together the \(d=\dim K\) requests for
layer \(j\) of \(K=K_{\tau,j}\), numbered from \(j=1\).
Let \(L\) have as rows a basis of the saturated lattice of \(K\)
and \(M\) be a column basis of the current kernel including the
initial shifts. The matrix of this layer is
\(\theta_\tau(LM/\xi_\tau^{j-1})\). It has full row rank.
Indeed multiply an integral right inverse of \(L\) by
\[
 T_{uw_{v,1}}\,\xi_\tau^{j-1}
         \prod_{\tau'\ \mathrm{completed}}\xi_{\tau'}^{\max_i q_{\tau',i}}.
\]
The resulting columns belong to the current kernel and give
a nonzero scalar times the identity on evaluation of this layer.
Since evaluation is onto, the sum of the discounted pivots in
the layer is \(p^{-k}\) times the minimum valuation of its
maximal minors, by elimination over the valuation ring.

Before division and evaluation, every maximal minor of \(LM\)
is divisible in \(S_c\) by
\begin{equation}\label{geo:divisibility}
 T_{u a_v(K)}\,\xi_\tau^{d(j-1)}
       \prod_{\tau'\ \mathrm{completed}}
          \xi_{\tau'}^{\,\sum_b\dim(K\cap K_{\tau',b})}.
\end{equation}
The current slot gives the factor \(\xi_\tau^{d(j-1)}\)
by the previous \(j-1\) layers. For a fixed completed slot,
temporarily adapt the saturated basis of \(K\) to the descending
chain \(K\cap K_{\tau',b}\). Each adapted row in the \(b\)-th
intersection is an integral combination of earlier rows imposed
to order at least \(b\), so its values lie in
\((\xi_{\tau'}^b)\). Taking the deepest such \(b\) for each
row gives the exponent in \eqref{geo:divisibility}. Each change
of basis affects all the minors by a unit. Adapting instead
to \(K\cap H_{v,i}\), a row first entering at \(i\) has values
in \(T_{uw_{v,i}}S_c\). Their product gives the displayed bracket
up to a unit. The parameter ideals are prime since their
quotients are \(\OO_{\C_p}\). Their generators are pairwise
nonassociate by finite contact and none divides a nonzero bracket.
Thus the indicated factors can be extracted simultaneously.

After division by the powers from \(\tau\), evaluation gives
the lower bound
\[
        u a_v(K)+\sum_{\tau'\ \mathrm{completed}}
                    c_{\tau\tau'}\sum_b\dim(K\cap K_{\tau',b})
\]
for this layer. Each pair is counted once. Translation of all
weights by \(a\) adds \(ua\dim K\) both to the layer contribution
and to its bound. Continuity gives the same assertions for
arbitrary real shifts, first pointwise and then under integration.
\end{proof}

\subsection{When the intersection formula is exact}

\begin{proposition}\label{geo:equality}
For a given \(v\), equality \(Z_v=0\) holds if and only if the
coordinate condition of Definition~\ref{geo:coordinates} holds at \(v\).
The condition at all finite places can be checked by finitely many
intersection dimensions and tests for unit minors.
\end{proposition}

\begin{proof}
One implication is Lemma~\ref{geo:integral}. Conversely, the proof
of that lemma writes \(Z_v\) as the integral of a sum of nonnegative
differences, one for each layer on each component. For each of the
finitely many possible lists of slots fix an order of processing.
At almost every \(u\) all the differences are zero. Work at such
a point on one component with source place \(w\). Contacts between
distinct slots of this component are strictly positive. Indeed the
parameter of the other slot is a nonunit of the local ring \(S_c\).
Its image under the surjection to \(\OO_{\C_p}\) is a nonunit, and
it is nonzero by finiteness of the contact.

Start with an integral basis adapted to all strict weight prefixes.
Suppose that in the present basis every previous layer and every such
prefix is a coordinate space. For an old space \(L\) let \(J_L\)
be its index set. Order the basis by decreasing flag weight.
Let \(K=K_{\tau,j}\), \(\tau=(g,k)\), be the next layer of dimension
\(d>0\), and write \(B\) for a basis matrix of its saturated lattice
in these coordinates. Its rows are supported in \(J_0\), where
\(J_0=\{1,\ldots,r\}\) if \(j=1\) and
\(J_0=J_{K_{\tau,j-1}}\) otherwise. For a \(d\)-element subset
\(I\subset J_0\) with \(\det B_{:,I}\ne0\), put
\[
       b_I(L)=|I\cap J_L|-\dim(K\cap L)\ge0 .
\]
Indeed, projection onto \(I\) is an isomorphism on \(K\) and sends
\(K\cap L\) into the coordinates indexed by \(I\cap J_L\).

In this basis the preceding kernel is diagonal. Each previous layer
requires divisibility on its whole saturated row lattice, hence on
each of its basis rows. By the simultaneous divisibility argument in
\eqref{geo:divisibility}, for \(i\in J_0\) the \(i\)-th diagonal
generator is
\[
  \xi_\tau^{j-1}T_{u w_{v,i}}
              \prod_{\eta\ {\rm completed}}\xi_\eta^{q_\eta(i)} ,
\]
where \(q_\eta(i)\) counts the layers at \(\eta\) containing row
\(i\). As before we first take nonnegative shifts in the value group.
Insert these columns in the minimum over maximal minors and subtract
the lower bound of Lemma~\ref{geo:integral}. The difference for this
layer is
\begin{equation}\label{geo:pivot-test}
 \min_I\left\{
   p^{-k}\nu_w(\det B_{:,I})
    +u\sum_{\beta_{v,i}>0}\beta_{v,i} b_I(H_{v,i})
    +\sum_{\eta\ {\rm completed}} c_{\tau\eta}
                       \sum_b b_I(K_{\eta,b})
               \right\}.
\end{equation}
Here \(\nu_w(p)=\log p\). The formula extends to real signed weights
because both sides are continuous with the equal weights kept equal,
and the difference is invariant under a common translation.

The minimum is zero. Some \(I\) therefore gives a unit determinant
and \(b_I(L)=0\) for every strict prefix and every layer at a completed
slot. Replace the basis rows indexed by \(I\) by the rows of
\(B_{:,I}^{-1}B\), in the corresponding order. This is an integral
change of basis and makes \(K\) a coordinate space. Since projection
on \(I\) maps \(K\cap L\) onto the whole coordinate space indexed by
\(I\cap J_L\), the replacement rows indexed by \(I\cap J_L\) belong
to \(L\). Thus every such \(L\) keeps its index set. The earlier
layers of \(\tau\) contain \(K\) and keep theirs as well. This proves
the assertion by induction.

This argument supplies a finite procedure. Any minimizing subset
with zero cost can be used, since the difference at the next step
is determined by the preceding requests. If the frequencies lie in
\([z_-,z_+]\), it suffices to examine ramified primes, places with a
nonzero flag weight, and primes \(p\le z_+/z_-\). At all other places
a component has at most one active slot. Subdivide the base interval
at the finitely many rescaled endpoints. In each open piece the
zero cost tests in \eqref{geo:pivot-test} are independent of \(u\).
\end{proof}

\begin{example}\label{geo:three}
The excess can be positive even under geometric strict stability.
Take \(E=\Q(\zeta_5)\), \(r=2\), zero weights and a place \(v\) over
\(5\). At three distinct labels on \([1,2)\) impose a single layer
on the lines generated respectively by
\[
                  (1,0),\qquad (0,1),\qquad (1,1).
\]
All other requests are empty. Each line carries one third of the
mass and any two rows have determinant a unit. Nevertheless \(5\)
is totally ramified, so all three labels lie in a single component.
With uniformizer \(1-\zeta_5\), the difference of any two distinct
conjugates has valuation \((\log 5)/4\). After reading the first two
rows the kernel is diagonal with entries \(\xi_1,\xi_2\). The pivot
of the third row is
\(\min_{j=1,2}\nu_v(\theta_3(\xi_j))=(\log5)/4\), while all pairwise
intersections have dimension zero. Integrating gives
\(Z_v=(\log5)/8\). At the other primes the interval is too short for
contacts at unequal frequencies and there is no ramification.
\end{example}

\subsection{Balancing by a sequence of metrics}

For a single embedding \(\iota:E\hookrightarrow\C\), consider
orthogonal projections in \(V_\iota=V\otimes_{E,\iota}\C\)
with its usual inner product. We will use simultaneous limits
\(P_K=\lim_l P_{T_l\iota K}\) for \(T_l\in\GL(V_\iota)\),
where \(P_U\) denotes orthogonal projection onto \(U\).
Only finitely many different subspaces from the filtrations and
the strict weight prefixes are required. Define Hermitian matrices
\[
 X_s=\sum_j P_{K_{s,j}}-\mu_s I,\qquad
 Y_v=w_{v,r}I+\sum_{i<r}\beta_{v,i}P_{H_{v,i}} .
\]
Terms with \(\beta_{v,i}=0\) are omitted. We call such a family
of limits \emph{balanced} if
\begin{equation}\label{geo:balance}
                  R(X)/e+\sum_v n_vY_v=0.
\end{equation}
Use \(\langle A,B\rangle=\Tr(AB)\) on the real space of
Hermitian matrices.

\begin{lemma}\label{geo:balancing}
For semistable data, \(\Phi\ge0\) for every compatible system of
metrics. At each embedding a balanced family of limiting
projections exists.
\end{lemma}

\begin{proof}
Collect the finitely many layer spaces and strict weight prefixes
as \(W_i\) with positive coefficients \(c_i\), adding the masses
\(dR/e\) of their occurrences in the layers and the weights
\(n_v\beta_{v,j}\) of their occurrences as prefixes. Put
\(\rho=\Delta-\sum_v n_v w_{v,r}\). Summation by parts gives
\[
 \begin{aligned}
 D(U)&:=\rho\dim U-\sum_i c_i\dim(U\cap W_i)
                  =\Delta\dim U-\mathcal M(U)\ge0,\\
 \Phi&=\sum_i c_i H(W_i)-\rho H(V),\qquad D(V)=0 .
 \end{aligned}
\]
In particular the possibly negative bottom weights have been
absorbed into \(\rho\).

For fixed metrics, submodularity of height gives
\[
          H(U)+H(W)\ge H(U\cap W)+H(U+W).
\]
Take a basis of the intersection and complete it in each of
\(U,W\). At infinity, after projecting off the intersection,
the volume of the combined vectors is at most the product of
their two volumes. At a finite place choose saturated integral
bases in this argument. The intersection basis extends in each
saturated lattice, and the combined exterior product has maximum
norm at most one. Changing these compatible bases multiplies the
two sides of the local norm comparison by the same factor.
The desired inequality follows on summing the logarithms.

Start at \(U_0=0\) and choose \(U_j\supsetneq U_{j-1}\) to
minimize the slope
\[
 \lambda_j=\frac{H(U_j)-H(U_{j-1})}
                  {\dim U_j-\dim U_{j-1}}
\]
over all strict enlargements, stopping at \(U_d=V\).
The minimum exists by finiteness of points of bounded height
over \(E\) in the Pl\"ucker embedding, since the given archimedean
norms are equivalent to the standard ones. The slopes are
nondecreasing, as otherwise combining two consecutive steps
improves the first. Apply submodularity to \(W_i\cap U_j\)
and \(U_{j-1}\) and then use minimality to obtain
\[
  H(W_i\cap U_j)-H(W_i\cap U_{j-1})
     \ge\lambda_j\bigl(\dim(W_i\cap U_j)-\dim(W_i\cap U_{j-1})\bigr).
\]
This holds also when the dimension does not increase. Summing
with weights \(c_i\) and subtracting \(\rho H(V)\) gives
\[
          \Phi\ge\sum_{j<d}(\lambda_{j+1}-\lambda_j)D(U_j)\ge0 .
\]

Now vary just the metrics at \(\iota\) and \(\bar\iota\) by
\(T\) and \(\bar T\), leaving the others fixed. For fixed exterior
representatives \(\omega_i\) of the \(W_i\), \(d_i=\dim W_i\),
the dependence of \(\Phi\) on \(T\) is an additive constant plus
\(2/e\) times
\[
   F(T)=\sum_i c_i\log\|(\textstyle\bigwedge^{d_i}T)\iota\omega_i\|
                                    -\rho\log|\det T| .
\]
Thus \(F\) is bounded below. Along \(\exp(tA)T\) for Hermitian
\(A\) of norm one, its derivative at zero is
\[
        \left\langle A,\sum_i c_i P_{T\iota W_i}-\rho I\right\rangle .
\]
This follows by taking an orthonormal basis in each transformed
subspace. Its second derivative along the entire path is at most
\(2r^2\sum_i c_i\). Indeed, in an eigenbasis of \(A\) each squared
exterior norm is a sum of nonnegative multiples of
\(\exp(2t\lambda)\), where \(\lambda\) is a sum of at most \(r\)
eigenvalues and \(|\lambda|\le r\). Twice the variance of
\(\lambda\) is the second derivative of the logarithm of the norm.

Take \(F(T_l)\to\inf F\). With
\(M_l=\sum_i c_i P_{T_l\iota W_i}-\rho I\), choosing
\(A=-M_l/\|M_l\|\) when \(M_l\ne0\) gives, for every \(t>0\),
\[
         t\|M_l\|\le F(T_l)-\inf F+t^2 r^2\sum_i c_i.
\]
First take the upper limit in \(l\) and then let \(t\downarrow0\).
The matrices \(M_l\) tend to zero. A subsequence gives simultaneous
limits of the projections by compactness. Their weighted sum is
\(\rho I\), which is exactly \eqref{geo:balance}.
\end{proof}

\subsection{An identity for the difference of the two sides}

For any balanced family set
\[
     d(K,L)=\Tr(P_KP_L)-\dim(K\cap L).
\]
For each actual pair of transformed subspaces, extend an
orthonormal basis of their intersection to one of the first
subspace. Summing squared lengths after projection onto the
second gives at least the dimension of the intersection. Hence
\(d(K,L)\ge0\) by passage to the limit. When the original spaces
are nested the limit projections are nested and \(d(K,L)=0\).
In particular \(X_s,Y_v\) have eigenvalues \(a_{s,i},w_{v,i}\),
respectively, in decreasing order, and both have trace zero.
Pieces in a common class have
\(\langle X_s,X_t\rangle=\langle a_s,a_t\rangle\), since a
single nested family gives all their projections.

Define \(J_v\) by replacing each intersection dimension in the
first integral of \eqref{geo:intersection} by \(d(K,L)\) for
the corresponding two spaces, and replacing \(a_v(K)\) in the
second by \(\sum_{i<r}\beta_{v,i}d(K,H_{v,i})\).
Thus \(J_v\ge0\). Extend scalar quadratic forms to Hermitian
matrix valued profiles by summing over a real orthonormal basis.
This is independent of that basis, by polarization. For example,
\[
 \mathcal W(X)= A_\Gamma(X)+\frac{D_E}2 R(\|X\|^2)
      +\frac1e\langle R(X),B(X)\rangle-C(X).
\]
Directly from the intersection formula we get
\begin{equation}\label{geo:pair}
 \mathcal I_v+J_v
       =r C_v(\mu)+C_v(X)+\langle B(X),Y_v\rangle .
\end{equation}
Indeed a pair of slots contributes the inner product of
\(\mu_s I+X_s\) and \(\mu_t I+X_t\), multiplied by the contact.
The flag terms pair \(\mu_s I+X_s\) with \(Y_v\) against \(dB\).
Thus, with \(Z=\sum_v n_v Z_v\), the balance equation and
\(\|X_s\|^2=\|a_s\|^2\) give
\begin{equation}\label{geo:identity}
      A_\Gamma(X)-e\sum_v n_v G_v
         =\mathcal W(X)+\sum_v n_vJ_v-Z .
\end{equation}
In particular the term involving \(R(X)\) and \(B(X)\) in the
Weil form is supplied by the weighted flags. It can be nonzero.

On the other hand, completing the square on pairs in distinct
classes gives
\begin{equation}\label{geo:pair-square}
 \mathcal A_{*,b}(a)-A_\Gamma(X)
   =\frac12\sum_{\{s,t\}:s\not\sim t}
      \kappa_{st} b_s b_t
        \left\|\frac{X_s}{b_s}+\frac{X_t}{b_t}\right\|^2\ge0 .
\end{equation}
Together \eqref{geo:identity} and \eqref{geo:pair-square}
decompose the difference in the spectral bound
\begin{equation}\label{geo:full}
                e\sum_v n_v G_v\le e\Phi+\mathcal A_{*,b}(a)
\end{equation}
of \cite{Rank}. These identities do not use that bound.
Under \(\mathsf A_E\), Theorem~\ref{thm:weil} gives
\(\mathcal W(X)\ge0\) by applying the scalar formula coordinate
by coordinate. In \eqref{eq:projection} the pole correction in
\(\mathcal W\) cancels the two contributions of the trivial
representation at \(0\) and \(1\), so no condition \(R(X)=0\)
is needed. For general data the term \(Z\) enters
\eqref{geo:identity} with a minus sign. Under
Definition~\ref{geo:coordinates}, Lemma~\ref{geo:integral}
removes it entirely.

\subsection{Tests from two bases}

Fix the coordinate basis \(e_i\) and the rows \(u_i\) of one
rational orthogonal matrix with no zero entry. For example, take
\[
 U=\begin{cases}
   \tfrac15\begin{pmatrix}3&4\\-4&3\end{pmatrix}&(r=2),\\[2mm]
   I-\tfrac2r\mathbf{1}\mathbf{1}^{\mathsf T}&(r\ge3),
 \end{cases}
\]
where \(\mathbf{1}\) is the column of ones. Use standard metrics
and zero finite weights. The following choices specify the tests.

\begin{itemize}
\item Take a compactly supported integer step profile \(f\) with
\(R(f)=0\). At each main slot give the coordinate rows, in their
fixed order, the orders
\begin{equation}\label{geo:orders}
             |f_s|+f_s,\quad |f_s|-f_s,\quad
                  \underbrace{|f_s|,\ldots,|f_s|}_{r-2}.
\end{equation}
Layer \(j\) is spanned by those rows with order at least \(j\).
\item Take \(2r\) disjoint auxiliary intervals of equal positive
\(dz/z^2\) mass, outside the support of \(f\) at all labels.
Assign one interval to each of the lines \(Ee_i,Eu_i\).
On it take that line as the only layer at every label. A frequency
in an auxiliary interval, upon multiplication or division by
\(p^k\) for any prime \(p\) and any \(k\ge1\), must avoid all
auxiliary intervals and the support of \(f\) at every label.
Endpoints can be ignored.
\item At each label group all positive main pieces into one
class and all negative ones into another. All other pieces form
singleton classes. Use any permitted envelope. The sorted centered
vector on a main piece is
\(|f_s|(1,0,\ldots,0,-1)\), with just \((|f_s|,-|f_s|)\) when
\(r=2\). Thus \(b_s\ge |f_s|\) suffices there, and \(b_s=1\)
suffices on each auxiliary piece.
\end{itemize}

With the standard projections, the main matrix is
\(X_s=f_s D\), \(D=\diag(1,-1,0,\ldots,0)\).
The auxiliary matrices are \(P_L-I/r\). Their sum for either
orthonormal basis is zero. Equal interval masses and \(R(f)=0\)
therefore give \eqref{geo:balance} with the identity transformation.
The data are geometrically strictly stable. Indeed, multiplying
the balance relation by \(P_Y\) for a complex subspace \(Y\) and
taking traces gives semistability by the projection inequality.
Equality requires every auxiliary line to lie in \(Y\) or be
orthogonal to it. The coordinate lines would then make \(Y\)
a coordinate subspace. The nonvanishing of every entry of \(U\)
rules out each nonzero proper coordinate subspace.

Each orbit meeting an auxiliary interval sees only that line at
a single frequency, possibly at several labels. Its primitive
representative over the source valuation ring extends to an
integral basis. All other active orbits use coordinate subspaces.
Thus Definition~\ref{geo:coordinates} holds. Moreover, the standard
projections of any two layers having positive contact commute, so
their \(d(K,L)\) vanishes. As the flag weights are zero, \(J_v=0\)
for every \(v\). Hence these tests satisfy the identities
\begin{equation}\label{geo:two-bases}
 e\sum_v n_vG_v
      = C(X)-\frac{D_E}{2}R(\|X\|^2)
      = A_\Gamma(X)-\mathcal W(X).
\end{equation}

\begin{theorem}\label{thm:geometry}
For each fixed \(r\ge2\) and each fixed choice of the two bases
above, the following statements are equivalent.
\begin{enumerate}
\item[\textup{(i)}] \(\mathsf A_E\) holds.
\item[\textup{(ii)}] For every semistable system of rank \(r\)
admitting integral coordinates on each orbit, including arbitrary
weighted finite flags as above, and every balanced family of
limiting projections, one has
\begin{equation}\label{geo:free}
       e\sum_v n_v G_v\ \le\ A_\Gamma(X)\ \le\ \mathcal A_{*,b}(a)
\end{equation}
for all permitted classes and envelopes.
\item[\textup{(iii)}] For the strictly stable tests from the two
bases, the first inequality in \eqref{geo:free} holds with the
standard projections.
\item[\textup{(iv)}] For those tests, \eqref{geo:full} holds with
the prescribed classes and all permitted envelopes. It suffices
to use envelopes common to all labels.
\end{enumerate}
\end{theorem}

\begin{proof}
The preceding identities prove (i) \(\Rightarrow\) (ii)
\(\Rightarrow\) (iii). Equation \eqref{geo:pair-square} and
\(\Phi\ge0\) give (iii) \(\Rightarrow\) (iv).
Assume (iv), using only common envelopes. We recover the scalar
inequality of Theorem~\ref{thm:axes} for every real step profile
with \(R(f)=0\), with its positive and negative pieces grouped
separately at each label. For every common scalar envelope \(b\)
we claim
\begin{equation}\label{geo:return}
     C(f)-\frac{D_E}2R(f^2)\le A_{*,b}(|f|).
\end{equation}
For \(f=0\) this is immediate.

\smallskip
\noindent\emph{Inserting the auxiliary intervals.}
First take \(f\) with rational values and a common partition for
\(f,b\) with rational endpoints in reciprocal frequency \(x=1/z\).
In this coordinate the positive measure \(dz/z^2\) becomes
ordinary length. Contain both supports in a fixed interval
\([a,A]\subset(0,\infty)\) with rational endpoints. Take a closed
interval \(J\) with positive rational endpoints at positive distance
from \([a,A]\), with \(\max J<2\min J\).
In \(J\) choose \(2r\) disjoint rational intervals of a common small
rational length \(\epsilon>0\). No two points of \(J\) have ratio
a nontrivial power of a prime. Only a fixed finite set of prime
powers can carry a point of \(J\) into \([a,A]\) by multiplication
or division.

At every label set the main profile to zero on the images in
\([a,A]\) of the chosen intervals under these maps. This deletes
a bounded number of intervals of total length \(O(\epsilon)\)
and changes \(R(f)\) by \(O(\epsilon)\). Inside one fixed nonzero
piece at one label, the longest surviving subinterval has length
bounded below independently of \(\epsilon\). Change its value by
a rational \(O(\epsilon)\) to restore \(R(f)=0\) exactly, preserving
the sign there. Denote the resulting profile by \(f_\epsilon\).
Refine the partition at all labels and increase \(b\) by a common
\(O(\epsilon)\) wherever it was positive, enough to dominate
\(|f_\epsilon|\). Call this main envelope \(b_\epsilon\).
It still agrees on each side, and it is allowed to be positive
on the deleted pieces.

\smallskip
\noindent\emph{Increasing the main orders.}
With \(\epsilon\) fixed, take \(N\) through multiples of a common
denominator of \(f_\epsilon\). Use \eqref{geo:orders} with
\(Nf_\epsilon\), the main envelope \(Nb_\epsilon\), and the
auxiliary intervals just constructed with order and envelope one.
These are tests of (iv). The height term \(e\Phi\) stays bounded
as \(N\to\infty\) since every main layer is a coordinate subspace
of height zero and the auxiliary layers are fixed. The main and
auxiliary pieces have no finite contact with each other. By
\eqref{geo:two-bases} and \(\Tr(D^2)=2\), the left side of
\eqref{geo:full} equals
\[
     2N^2\left(C(f_\epsilon)-\frac{D_E}{2}R(f_\epsilon^2)\right)
                                                   +O_\epsilon(1).
\]
In \eqref{geo:envelope}, the main terms alone give
\(2N^2 A_{*,b_\epsilon}(|f_\epsilon|)\). Indeed the sorted main
vectors are all multiples of a fixed vector of squared norm two,
including the zero vector on unmarked pieces. The terms involving
both types of piece are \(O_\epsilon(N)\) and the purely auxiliary
terms are \(O_\epsilon(1)\). Dividing by \(2N^2\) and taking the
limit proves \eqref{geo:return} for \(f_\epsilon,b_\epsilon\).
This step uses the exact local identity for these integral data.

\smallskip
\noindent\emph{Removing the perturbations.}
As \(\epsilon\downarrow0\), the left side converges to that of
\eqref{geo:return}. On a fixed compact support, contacts of
distinct frequencies involve only finitely many prime powers.
Contacts at the same frequency occur only above ramified primes.
In reciprocal frequency the profiles are uniformly bounded and
\(\|f_\epsilon-f\|_{L^1(dR)}=O(\epsilon)\). In each integral the
two profiles are evaluated at fixed dilations. Expanding the
difference of products and changing variables bounds the change
by \(O(\epsilon)\).

For the right side, first subdivide the original data at the
new endpoints, keeping the original classes on marked pieces.
The diagonal term and the within-class terms between the new
subpieces recombine to the old diagonal term by the endpoint
identity for \(A_\Gamma\). An unmarked piece has zero centered
value, so splitting it into unmarked singletons has the same
invariance. Terms involving an interval of length \(l\) tending
to zero have size \(O(l(1+|\log l|))\) for bounded data on the
fixed compact range. For the diagonal this follows from the
function \(x\log x\). For a pair of disjoint intervals of the
same label it follows, even at a common endpoint, from
\[
  \int_0^l\int_l^B\frac{dy\,dx}{y-x}
       = B\log B-(B-l)\log(B-l)-l\log l
       \qquad (0<l<B),
\]
using a fixed upper bound \(B\) on the total span. The reflected
kernel is bounded on the compact range. The number of subpieces
is bounded. On all retained pieces with positive envelope the
original positive envelope values have a common positive lower
bound, so the coefficients in \eqref{geo:envelope} vary
continuously under the small changes. This proves the desired
limit, including the case of positive envelope on a deleted piece.

Finally approximate arbitrary real endpoints by rational ones
in the same order, and approximate nonzero values of \(f\) by
rational values of the same sign, keeping all zeros. Correct the
integral on one nonzero piece as before and increase the positive
envelope values by a common quantity tending to zero if needed.
The same convergence argument gives \eqref{geo:return} in full.
Theorem~\ref{thm:axes} yields (i).
\end{proof}

The auxiliary intervals have positive mass in each test, but
their mass relative to the main orders can approach zero.
The criterion therefore uses strict stability without imposing
a uniform lower bound on the relative stability margin.

\section{Interpolation on a tree of discs}\label{sec:localasymptotic}

The local volumes of Section~\ref{sec:geometry} involve simultaneous
divisibility conditions. To compute their quadratic term we first
study polynomial interpolation at distinct points of a discrete
valuation ring. The points determine a tree. We will maximize a
quadratic expression over flags at its vertices, then bound the
maximum using projections at the leaves alone.

\subsection{Interpolation data and the quadratic term}

Let \(\OO\) be a discrete valuation ring of mixed characteristic
\((0,p)\), with fraction field \(F\) and valuation \(\nu\) normalized
by \(\nu(\pi)=1\) for a uniformizer \(\pi\). Fix distinct points
\(a_1,\ldots,a_s\in\OO\) and matrices \(B_i\in\GL_r(\OO)\). Let
\(H_{i,j}\) be the span of the first \(j\) rows of \(B_i\). For
integers \(n_{i1}\ge\cdots\ge n_{ir}\ge0\), write \(D(\mathbf n)\)
for the length over \(\OO\) of the cokernel of
\begin{equation}\label{loc:map}
 \OO[T]^r\longrightarrow\bigoplus_{i,j}\OO[T]/(z_i^{n_{ij}}),
 \qquad f\longmapsto\big((B_i f)_j\big)_{i,j},
 \qquad z_i=T-a_i .
\end{equation}
It is finite by the Chinese remainder theorem over \(F\). The
length depends only on the flags with their weights. Indeed, a change
of adapted integral basis is block lower triangular, and the induced
map on the targets is invertible.

Allow real weights \(q_{i1}\ge\cdots\ge q_{ir}\ge0\) on the same
flags, and call the resulting weighted flags \(H_i\). We work over
\(\overline F\) when comparing flags. Two flags \(U,V\) admit a
common adapted basis, obtained by choosing complements in each
intersection of prefixes to the sum of the two preceding
intersections. Denote their weights in this basis by \(u_b,v_b\)
and put
\[
 \langle U,V\rangle=\sum_b u_bv_b,\qquad
 \|U\|^2=\sum_b u_b^2,\qquad
 d(U,V)^2=\sum_b(u_b-v_b)^2.
\]
The multiplicities of the pairs of weights are determined by the
intersection dimensions. These definitions also apply to flags with
signed real weights. We may refine a flag at equal weights at will.

Choose integers \(t_i>0\) strictly above all the contact depths
\(c_{ij}=\nu(a_i-a_j)\) for \(j\ne i\). Join the root \(v_0\) to
the leaves \(v_i\) by paths of lengths \(t_i\), identifying the
initial segments of paths \(i,j\) up to depth \(c_{ij}\). This gives
a tree by the ultrametric inequality. Its vertices are the root, the
branch points and the leaves. Write \(\ell_a\) for the length of an
edge \(a=(v,w)\), oriented away from \(v_0\). At each vertex choose a
flag \(Y_v\) with real weights, with all weights zero at \(v_0\).
Define
\begin{equation}\label{loc:energy}
\begin{aligned}
 P(Y)&=\sum_i\langle Y_{v_i},H_i\rangle,&
 E(Y)&=\sum_{a=(v,w)}\frac{d(Y_v,Y_w)^2}{\ell_a},\\
 E_*&=\max_Y\{2P(Y)-E(Y)\},&
 B_*&=\sum_i t_i\|H_i\|^2,\qquad
 \mathcal V=\tfrac12(E_*-B_*).
\end{aligned}
\end{equation}
There are finitely many patterns of intersection dimensions for
adjacent flags and for each \(Y_{v_i},H_i\). In each realizable
pattern the weights vary in closed order cones, \(P\) is linear
and \(E\) is positive definite since the root is fixed. This proves
attainment. At any maximum \(P(Y)=E(Y)=E_*\) by scaling. If all
leaf data \(q_{ij}\) lie in \([0,M]\), then \(E_*=O(M^2)\) and every
maximizing weight is \(O(M)\). Indeed, along the path to depth \(t\)
we have \(\|Y_v\|\le\sqrt{t E(Y)}\) by Cauchy--Schwarz. Evaluating
each of two objectives at a maximizer of the other now shows that
changing all \(q_{ij}\) by at most \(h\) within this box changes
\(E_*\) and \(B_*\) by \(O(Mh)\). Both are homogeneous of degree two.

\begin{theorem}\label{thm:localasymptotic}
For fixed points and integral bases, uniformly for the leaf weights
\(\mathbf q\) in a bounded set,
\begin{equation}\label{loc:asymptotic}
     D(\lfloor N\mathbf q\rfloor)
        =N^2\mathcal V(\mathbf q)+O(N\log(2N))\qquad(N\ge1).
\end{equation}
In particular \(\mathcal V\) is independent of the chosen depths
\(t_i\). It satisfies
\begin{equation}\label{loc:sandwich}
 \mathcal I:=\sum_{i<j}c_{ij}\langle H_i,H_j\rangle
   \ \le\ \mathcal V\ \le\
       \sum_{i<j}c_{ij}\Tr(\widehat H_i\widehat H_j),
\end{equation}
where the operators use orthogonal projections of the prefixes after
a common field embedding and a single complex change of basis, as
in Lemma~\ref{tree:projection}.
\end{theorem}

We prove the asymptotic first for an arbitrary integer array
\(\mathbf n\), with error \(O(M\log(2+M))\) for
\(M=\max n_{ij}\). All constants below may depend on the fixed ring,
points, bases and tree. Put \(L=\log(2+M)\). The main step is to
compare the maximum in \eqref{loc:energy} with the energy of lattices
obtained from the kernel of \eqref{loc:map}.

\subsection{Two measurements of minors}

There is an integral polynomial matrix \(K\) whose columns form a
basis of the kernel in \eqref{loc:map}, with
\begin{equation}\label{loc:kernel}
 \deg K\le\sum_{i,j}n_{ij},\qquad
 \det K\in\OO^\times\prod_i z_i^{\sum_j n_{ij}},\qquad
 H K'=K R,\quad H=\prod_i z_i,\quad R\in M_r(\OO[T]).
\end{equation}
Starting with the identity, impose one new coefficient at a time.
The new condition on the multiplier column is a constant row applied
to its value at \(a_i\). This row is nonzero by surjectivity over
\(F\). An invertible integral column operation leaves just one
nonzero entry, so we multiply the corresponding basis column by
\(z_i\). This proves the first two assertions. Differentiation
lowers each order by at most one, giving the last.

For a point \(v\) of path \(i\) at depth \(t\), including its
continuation beyond \(v_i\), use the Gauss valuation
\[
 \nu_v\left(\sum_d x_d z_i^d\right)=\min_d\{\nu(x_d)+dt\}.
\]
The value is independent of the chosen center on a shared path.
Write \(\nu_v\) of a matrix for the least valuation of its entries.
For a \(j\)-dimensional constant row space \(W\) take a basis
\(B_W\) of its intersection with the standard lattice. Let \(b_v(W)\)
be the least \(\nu_v\) of the maximal minors of \(B_W K\).
At vertices define the additive norm and its unit ball by
\[
       U_v(x)=\nu_v(xK),\qquad \mathscr L_v=\{x:U_v(x)\ge0\}.
\]
If \(C B_W\) is a basis of \(\mathscr L_v\cap W\), put
\(u_v(W)=-\nu\det C\). Equivalently, replace \(T\) by
\(a_i+\pi^t Z\) in \(B_W K\) and concatenate the coefficient
matrices of all powers of \(Z\). Then \(u_v(W)\) is the minimum
valuation of its \(j\)-rowed minors, by duality of the column lattice
with the indicated row lattice. All these definitions at vertices
are valid over finite extensions with the original normalization.

\begin{lemma}\label{loc:wronskian}
At every vertex and for every constant subspace, even after finite
extension,
\[
               0\le b_v(W)-u_v(W)\ll L .
\]
The implied constant is independent of the extension and the subspace.
\end{lemma}

\begin{proof}
First consider \(j\) linearly independent polynomials \(f_h(Z)\)
of degree at most \(d\). With \(\nu_G\) the minimum coefficient
valuation and \(B(f)\) the minimum valuation of the maximal minors
of their coefficient matrix, we claim
\[
 0\le \nu_G\det(f_h^{(k)})_{1\le h\le j,\,0\le k<j}-B(f)
                          \ll_j \nu(p)\log(2+d).
\]
The lower bound follows by expanding in monomials. Both terms change
by the same amount under a constant row operation. We may therefore
assume that the polynomials are integral and linearly independent
after reduction. For \(j=1\) the assertion follows immediately.
For \(j>1\) set \(g_h=f_1 f_h'-f_1'f_h\) for \(h>1\).
For every primitive integral combination \(h_0\) of \(f_2,\ldots,f_j\),
the corresponding combination of the \(g_h\) is \(f_1^2(h_0/f_1)'\).
Translate to a point where \(f_1\) is a unit, adjoining an
indeterminate with the Gauss valuation if needed. Translation by an
integral element preserves the Gauss valuation. In the integral
series for \(h_0/f_1\) one of the coefficients of degrees 1 through
\(d\) is a unit, since otherwise the reductions of \(h_0,f_1\)
would be proportional. Thus differentiation gives a coefficient
of valuation at most \(\nu(p)\lfloor\log_p d\rfloor\), and
multiplication by \(f_1^2\) preserves the minimum valuation. By
Smith reduction each elementary divisor of the coefficient array
of the \(g_h\) has valuation at most this bound. Their degrees are
at most \(2d\), and their Wronskian is \(f_1^{j-2}\) times that
of the \(f_h\), by the product rule applied to \(f_h/f_1\).
Induction proves the claim.

Now write \(X=(B_WK)(a_i+\pi^t Z)\), with \(d=\deg K\), and let
\(u=(1,Z^{d+1},\ldots,Z^{(r-1)(d+1)})^{\mathsf t}\).
The entries of \(f=Xu\) have disjoint coefficient ranges for the
contributions of the different columns. Thus \(B(f)=u_v(W)\).
By \eqref{loc:kernel}, \(X'=X A\), where
\(A=(\pi^t R/H)(a_i+\pi^t Z)\) has Gauss valuation bounded below by
\(-\sum_{h\ne i}c_{ih}\). Indeed the \(i\)-th factor in \(H\) has
valuation \(t\) and the others have valuations at most \(c_{ih}\).
For \(\nabla u=u'+A u\) one has \(f^{(k)}=X\nabla^k u\).
Differentiation of rational functions does not decrease \(\nu_G\),
so the first \(j\) such columns \(\nabla^k u\) have valuations
bounded below independently of \(\mathbf n\). Expanding the
Wronskian by minors gives valuation at least \(b_v(W)-O(1)\).
The claim gives the upper bound, since \(\deg f\le r(d+1)-1\).
Expanding the polynomial minors in coefficients gives
\(b_v(W)\ge u_v(W)\).
\end{proof}

\subsection{The energy of the vertex lattices}

For now take \(\mathbf q=\mathbf n\) in the leaf flags \(H_i\).
For each edge \(a=(v,w)\) choose a common basis of the two norms by
Smith reduction. In such a basis \(e_b\) the value of a row
\(\sum_b x_b e_b\) is \(\min_b(\nu(x_b)+U_v(e_b))\) at \(v\),
and similarly at \(w\). Put
\[
 D_{a,b}=U_w(e_b)-U_v(e_b),\qquad
 \mathscr E=\sum_a\frac{\|D_a\|^2}{\ell_a},\qquad
 S=\sum_{i,j}\Delta n_{ij}\,u_{v_i}(H_{i,j}),
\]
where \(\Delta n_{ij}=n_{ij}-n_{i,j+1}\) with \(n_{i,r+1}=0\).
The root norm is standard since \(K\) is integral and its determinant
has unit leading coefficient. The entries of \(D_a\) are \(O(M)\),
by the determinant formula and the adjugate of \(K\) at bounded depths.

\begin{lemma}\label{loc:upper}
One has \(\mathscr E\le S+O(ML)\).
\end{lemma}

\begin{proof}
At any point of the tree or its continuing rays, let \(m_j\) be the
minimum Gauss valuation of the \(j\)-rowed minors of \(K\), with
\(m_0=0\). The numbers \(\lambda_j=m_j-m_{j-1}\) are nondecreasing
in \(j\) by elimination over the Gauss valuation ring. Each \(m_j\)
is concave and piecewise affine on each edge. In particular \(m_r\)
is affine there by \eqref{loc:kernel}.

On an edge of length \(\ell=\ell_a\), measure distance \(x\) from
its initial vertex \(v\). Let \(C\) have rows \(e_b\) as above and
set \(h_b(x)=U_v(e_b)+xD_{a,b}/\ell\). The rows of \(CK\) have
valuations at least \(h_b(x)\) by concavity. Also
\[
        0\le \nu_x\det(CK)-\sum_b h_b(x)\ll L ,
\]
where \(\nu_x\) denotes the valuation at distance \(x\). This follows
at the ends by Lemma~\ref{loc:wronskian} for the full space, hence
throughout by affinity. Compare \(m_j\) with
\[
 \widetilde m_j(x)=\min_{|I|=|J|=j}
      \left(\nu\det(C^{-1})_{I,J}+\sum_{b\in J}h_b(x)\right).
\]
Then \(0\le m_j-\widetilde m_j\ll L\). The first inequality follows
by expanding \(K=C^{-1}(CK)\). For the second, replace the rows of
\(C\) indexed by a minimizing \(J\) by the standard rows indexed
by \(I\). This multiplies its determinant, up to sign, by
\(\det(C^{-1})_{I,J}\). Expand the resulting determinant after
multiplication by \(K\) along the replaced rows, using \(m_j\) on
these rows and the lower bounds \(h_b\) on the others.

Write \(\widetilde\lambda_j=\widetilde m_j-\widetilde m_{j-1}\).
There are \(O_r(1)\) affine pieces for \(\widetilde\lambda\).
At a differentiability point its derivatives are a permutation
of the \(D_{a,b}/\ell\). Indeed, scale the columns of \(C^{-1}\)
by elements of valuations \(h_b(x)\), adjoining variables with
these Gauss weights if needed. At each elimination step choose an
entry of least valuation in the remaining matrix. The first \(j\)
pivot rows and columns yield a minor attaining \(\widetilde m_j\),
since its determinant is the product of those pivots and the
eliminating operations are integral and invertible. The minimizing
column sets can therefore be chosen nested. All affine terms attaining a
minimum at a differentiability point have the same slope.
Integrate
\(\|\lambda'\|^2\ge2\lambda'\cdot\widetilde\lambda'
-\|\widetilde\lambda'\|^2\)
on each of the pieces. The error from replacing \(\lambda\) at
their endpoints by \(\widetilde\lambda\) is \(O(L\|D_a\|/\ell)\).
Thus
\begin{equation}\label{loc:edge}
       \int_0^\ell\|\lambda'\|^2\,dx
             \ \ge\ \|D_a\|^2/\ell-O(ML).
\end{equation}

On the ray beyond \(v_i\) take a basis of \(\mathscr L_{v_i}\)
adapted to the prefixes \(H_{i,j}\) by extending saturated bases
successively. Its row matrix is \(C=C_i B_i\) with \(C_i\) lower
triangular. At depth \(t\ge t_i\) row \(b\) of \(CK\) has valuation
at least \(h_b(t)=n_{ib}(t-t_i)\), since it is divisible by
\(z_i^{n_{ib}}\) and has Gauss valuation zero at \(t_i\).
The determinant valuation exceeds \(\sum_b h_b(t)\) by a constant
\(O(L)\) on the whole ray. These two bounds suffice for the
preceding argument, with the same basis throughout. For \(T>t_i\),
\begin{equation}\label{loc:ray}
 \int_{t_i}^T\|\lambda'\|^2\,dt
      \ \ge\ (T-t_i)\sum_j n_{ij}^2-O(ML),
\end{equation}
uniformly in \(T\), since the comparison slopes are now \(n_{ib}\).

Set \(R_0=\frac12\|\lambda\|^2\). For large \(T\) the \(\lambda_j\)
are affine on the ray, with slopes the \(n_{ib}\) in increasing
order, by comparison with \(\widetilde m_j\). When
\(\Delta n_{ij}>0\), the minimum for \(\widetilde m_{r-j}\)
eventually uses the last \(r-j\) columns. We may drop the integral
invertible left factor \(B_i^{-1}\) of \(C^{-1}\). In \(C_i^{-1}\)
only the last \(r-j\) rows can give a nonzero minor in these columns.
Subtracting from the full determinant gives
\[
 m_r(T)-m_{r-j}(T)
   =(T-t_i)\sum_{b\le j}n_{ib}+u_{v_i}(H_{i,j})+O(L),
\]
since \(-\sum_{b\le j}\nu((C_i)_{bb})=u_{v_i}(H_{i,j})\).
Multiplying by the jumps and summing gives the outward derivative
\[
 R_{0,i}'(T)=(T-t_i)\sum_j n_{ij}^2+
            \sum_j\Delta n_{ij}\,u_{v_i}(H_{i,j})+O(ML).
\]

At any interior point other than the root, let \(\Delta\) denote
the sum of the outgoing derivatives. The Gauss valuation of a
polynomial has nonpositive \(\Delta\). Each linear factor over an
algebraic closure contributes slope one along the path toward its
root until that path leaves the tree, and zero on other branches.
Taking a finite minimum preserves the inequality, by choosing any
minimizer at the point. Hence \(\Delta m_j\le0\), with
\(\Delta m_r=0\) since all determinant roots are on the given paths.
It follows that
\[
       \Delta R_0=\sum_{j<r}(\lambda_j-\lambda_{j+1})\Delta m_j
             \ge0 .
\]
At the root \(\lambda=0\). On each open affine piece of \(\lambda\)
one has \(R_0''=\|\lambda'\|^2\). Summing the integrals up to a
common sufficiently large \(T\), the sum of the terminal derivatives
dominates the total integral. Inserting \eqref{loc:edge} and
\eqref{loc:ray} cancels all terms containing \(T-t_i\), proving
the lemma.
\end{proof}

\subsection{Comparison with flags}

\begin{lemma}\label{loc:compare}
For \(M\ge1\) one has
\[
      E_*\le\mathscr E+O(ML),\qquad
      2S-\mathscr E\le E_*+O(M).
\]
Consequently \(S=E_*+O(ML)\).
\end{lemma}

\begin{proof}
For the first inequality, take a maximizing system \(Y\) in
\eqref{loc:energy}. All its flags are defined over a finite
extension. For a flag \(U\) with decreasing weights \(u_j\) and
prefixes \(U_j\), put
\[
 B_v(U)=u_r b_v(\overline F^r)+
               \sum_{j<r}(u_j-u_{j+1})b_v(U_j),
\]
computing the volumes over a finite field extension of definition.
At vertices write \(B_v^0(U)\) for the expression using \(u_v\)
in place of \(b_v\). For \(U=Y_w\) their difference is \(O(ML)\)
by Lemma~\ref{loc:wronskian} and the weight bound after
\eqref{loc:energy}.

For fixed \(U\), the function \(B_v(U)\) is concave along each edge
and has nonpositive sum of outgoing derivatives away from the root.
Indeed the polynomial minors defining \(b_v(U_j)\) have this property
as above, and the determinant term is affine with zero sum of
outgoing derivatives, allowing \(u_r\) of either sign. On the ray
at \(i\) the eventual slope of \(b_v(W)\) is
\(\sum_j\Delta n_{ij}\dim(W\cap H_{i,j})\). To see this, write
\begin{equation}\label{loc:residual}
 B_iK=\diag_j(z_i^{n_{ij}})R_i(T),\qquad R_i(a_i)\in\GL_r(F).
\end{equation}
The least order at \(a_i\) among the maximal minors is unchanged
by the last factor. In the \(B_i\) basis it is the minimum sum
of the \(n_{ij}\) over nonzero Pl\"ucker coordinates of \(W\).
Such an index set contains at least \(\dim(W\cap H_{i,j})\)
of the first \(j\) indices for every \(j\). Taking the jumps of
\(\dim(W\cap H_{i,j})\) as pivots attains all these minima at once.
This proves the slope formula and gives eventual slope
\(\langle U,H_i\rangle\) for \(B_v(U)\).

At each nonroot vertex \(v\), apply the outgoing derivative inequality
with \(U=Y_v\). Replace the slope along each finite edge by its
average and on each ray by its final value, which can only decrease
the sum. Add over vertices, using \(Y_{v_0}=0\), and pass to
\(B_v^0\) at the endpoints. We obtain
\begin{equation}\label{loc:bilinear}
 P(Y)\le
 \sum_{a=(v,w)}
 \frac{B_v^0(Y_v)-B_w^0(Y_v)-B_v^0(Y_w)+B_w^0(Y_w)}{\ell_a}
       +O(ML).
\end{equation}

We bound each numerator in absolute value by
\(\|D_a\|\,d(Y_v,Y_w)\). The common norm basis remains adapted
after scalar extension, by Smith reduction of the coefficient
matrices at both endpoints. In this basis \(e_b\)
interpolate from \(U_v(e_b)\) to \(U_w(e_b)\) on \([0,1]\).
The volume of a subspace in this basis is the minimum, over its
nonzero Pl\"ucker coordinates, of the coordinate valuation plus
the corresponding sum of interpolated weights. This agrees with
\(u_v,u_w\) at the endpoints by the formula for the determinant
of the lattice in the subspace.

For the prefixes of both flags and their mutual intersections,
we can choose minimizing index sets \(I(W)\) preserving inclusions
on each open interval of affinity. Choose an interior rational
parameter and scale the coordinates by elements with the specified
valuations in a finite extension. Intersect each transformed
subspace with the standard lattice and reduce modulo the maximal
ideal. The reductions preserve dimensions and inclusions by
saturation. For each reduction take the jumps of its intersection
dimensions with the standard coordinate flag. They give a nonzero
minor after reduction, hence a minimizing index set before reduction.
A vector witnessing a jump for a smaller subspace also witnesses
that jump for a larger one. In particular
\[
            |I(W)\cap I(W')|\ge\dim(W\cap W').
\]
Every minimizing term at the chosen parameter has the derivative
of the minimum throughout the open interval. The nested index
sets give permutations \(y,y'\) of the weights of \(Y_v,Y_w\)
respectively. Expanding in prefix differences now gives
\(y\cdot y'\ge\langle Y_v,Y_w\rangle\). Thus the derivative of
the difference of the two interpolated flag volumes satisfies
\[
     |(y-y')\cdot D_a|
      \le \|y-y'\|\,\|D_a\|\le d(Y_v,Y_w)\|D_a\|.
\]
Integration proves the numerator bound. Cauchy--Schwarz in
\eqref{loc:bilinear} gives \(P(Y)\le\sqrt{\mathscr E E(Y)}+O(ML)\),
and \(2P(Y)-E(Y)\le\mathscr E+O(ML)\) follows.

For the other inequality we construct flags from the lattices.
At each vertex choose \(C_v\in\GL_r(\OO)\) putting the norm in
Smith form relative to the standard lattice, so that
\[
       U_v(xC_v)=\min_j\big(\nu(x_j)+\eta_{v,j}\big).
\]
Order the rows so that the integers \(\eta_{v,1},\ldots,\eta_{v,r}\)
are nonincreasing. They are nonnegative, bounded by \(O(M)\), and
zero at the root. Consider all square minors of the matrices
\[
           C_v C_w^{-1}\quad(a=(v,w)),\qquad
           B_i C_{v_i}^{-1}\quad(1\le i\le s).
\]
There is a constant \(c\), independent of the weights, and a
simultaneous choice of \(C'_v\in\GL_r(\overline F)\) such that
every listed minor of valuation greater than \(c\) vanishes after
the replacement \(C_v\mapsto C'_v\). To prove this, take variable
matrices and inverses, with polynomial equations for the inverse
relations. For each subset of the listed minors whose vanishing
is incompatible with these equations, the Nullstellensatz expresses
1 as a polynomial combination of the equations and the minors.
The coefficients may be taken in \(F\) by linear algebra. Choose
\(c\ge0\) so that all coefficients in these finitely many identities
have valuation at least \(-c\). Substitution of the actual integral
matrices and inverses rules out every such incompatible subset
among the minors of valuation greater than \(c\).

Give the rows of \(C'_v\) weights \(\eta_{v,j}\), obtaining flags
\(Z_v\). At a leaf, \(u_{v_i}(H_{i,j})\) is the minimum over the
maximal minors of the first \(j\) rows of \(B_i C_{v_i}^{-1}\)
of the valuation plus the sum of the selected column weights.
After replacement, minimizing just the weight sum over nonzero
minors gives the pairing of \(Z_{v_i}\) with the flag of weight
one on \(H_{i,j}\) and zero elsewhere, by the pivot argument above.
Every such minor had valuation at most \(c\) before replacement.
Multiplication by \(\Delta n_{ij}\) and summation give
\(S\le P(Z)+O(M)\).

For an edge \(a=(v,w)\), arrange the components of \(D_a\) in
increasing order \(b_1\le\cdots\le b_r\). Smith reduction gives
\[
 \sum_{h=1}^j b_h=
  \min_{|I|=|J|=j}
    \left(\nu\det(C_v C_w^{-1})_{I,J}
        +\sum_{k\in J}\eta_{w,k}-\sum_{k\in I}\eta_{v,k}\right).
\]
In a basis adapted to both \(Z_v,Z_w\) let the final weights minus
the initial ones, sorted increasingly, be \(\xi_1,\ldots,\xi_r\).
The sum of the first \(j\) of these is the same minimum with the
new matrices and the trivial valuation on \(\overline F\).
Indeed, over \(\overline F((z))\), multiply each basis row by
\(z\) to the negative of its weight. The resulting lattice depends
only on the flag, since adapted changes of basis and their inverses
use only rows of equal or higher weight. The two lattices have
relative exponents \(\xi_h\) in their common adapted basis. Consequently
\(\sum_{h\le j}(b_h-\xi_h)\le c\), and the sum is zero for \(j=r\).
Summation by parts gives
\[
 \sum_h(b_h^2-\xi_h^2)
   =-\sum_{j<r}\left(\sum_{h\le j}(b_h-\xi_h)\right)
          (b_{j+1}+\xi_{j+1}-b_j-\xi_j)\ge -O(M).
\]
Thus \(E(Z)\le\mathscr E+O(M)\), and using \(Z\) in
\eqref{loc:energy} proves \(2S-\mathscr E\le E_*+O(M)\).
Combining the two inequalities with Lemma~\ref{loc:upper} gives
\(S=E_*+O(ML)\).
\end{proof}

\subsection{Increments and rounding}

We use \(\Delta\) for successive differences in the row index,
appending a zero after the last entry as for \(\Delta n_{ij}\).
To recover the length from \(S\), write
\(V_{ij}(\mathbf n)=u_{v_i}(H_{i,j})\), displaying the dependence
on the integer orders. Consider nonincreasing nonnegative integer
increments \(h_{i1}\ge\cdots\ge h_{ir}\) bounded by \(r\). We claim
\begin{equation}\label{loc:increment}
 D(\mathbf n+\mathbf h)-D(\mathbf n)
    =\sum_{i,j}\Delta h_{ij} V_{ij}(\mathbf n)
      -\sum_{i,j}t_i n_{ij}h_{ij}+O(L).
\end{equation}

First fix \(i\). For the residual matrix \(R_i\) of
\eqref{loc:residual}, let \(w_j\) be the minimum Gauss valuation
at \(v_i\) of the maximal minors of its first \(j\) rows and
let \(w_j^0\) be the minimum after evaluation at \(a_i\). Then
\begin{equation}\label{loc:center}
       L_j:=V_{ij}(\mathbf n)-t_i\sum_{b\le j}n_{ib}
            \ \le\ w_j\ \le\ w_j^0\ \le\ L_j+O(L).
\end{equation}
The first inequality is Lemma~\ref{loc:wronskian} applied to the
prefix, and the second follows by evaluation. For the last take
the leaf basis \(C=C_iB_i\) used in Lemma~\ref{loc:upper}, and put
\(Y=\diag_b(z_i^{-n_{ib}})CK\). This is a polynomial matrix since
\(C_i\) is lower triangular and the orders decrease. Row \(b\) has
Gauss valuation \(-t_i n_{ib}\). The determinant of \(Y\) has the
same valuation at the center as on the disc, since its only roots
are among the other points, all outside the disc. This valuation
is \(-t_i\sum_b n_{ib}+O(L)\) by Lemma~\ref{loc:wronskian}.
Expanding the determinant at the center along the first \(j\) rows
shows that one of their minors has valuation at most
\(-t_i\sum_{b\le j}n_{ib}+O(L)\). The corresponding minors of
\(Y\) and \(R_i\) differ by the factor
\(\prod_{b\le j}(C_i)_{bb}\) of valuation \(-V_{ij}(\mathbf n)\).
This proves \eqref{loc:center}.

For a column in the old kernel, written \(Kx\), the added
conditions at \(i\) are the vanishing of the first \(h_{ib}\)
coefficients of row \(b\) of \(R_i x\) in \(z_i\). At step
\(0\le d<h_{i1}\) take the coefficient of degree \(d\) on the
first \(j=\#\{b:h_{ib}>d\}\) rows, restricting to inputs satisfying
all preceding steps. The length added is the colength of their
joint image in \(\OO^j\), by projecting the new target onto the
previous one. Its value is between \(w_j-jd t_i\) and \(w_j^0\).
Indeed, assemble \(j\) such multiplier columns \(x\) into \(X\).
The determinant
of the coefficient vectors is the coefficient of \(z_i^{jd}\)
in the determinant of the first \(j\) rows of \(R_iX\), since
all earlier terms vanish. Expanding by minors proves the lower
bound. Taking \(z_i^d\) times standard columns for the inputs
realizes the minors at the center and proves the upper bound.
We have used that the colength of a full lattice is the least
valuation of its maximal minors. Each prefix \(j\) occurs
\(\Delta h_{ij}\) times. Thus row \(b\) contributes its subtracted
term \(t_i n_{ib}\) exactly \(h_{ib}\) times. The losses \(jd t_i\)
sum to \(t_i\sum_b\binom{h_{ib}}2=O(1)\). This proves
\eqref{loc:increment} at one point by \eqref{loc:center}.

Process the points in order. When point \(i\) is reached the new
kernel lies between the original one and its multiple by
\(\prod_{k<i}z_k^{h_{k1}}\). The Gauss valuation of this multiplier
at \(v_i\) is bounded by \(r\sum_{k<i}c_{ik}\). Expressing columns
in the respective polynomial bases shows that the row norms at
\(v_i\) increase by at most this amount. If the bound is \(c\),
the new lattice in a prefix of dimension \(j\) lies between the
old one and its multiple by \(\pi^{-c}\). Its volume thus changes
by at most \(jc=O(1)\), proving \eqref{loc:increment} in full.

\begin{proof}[Proof of \eqref{loc:asymptotic}]
Suppose \(M\ge1\) and put \(\mathbf x=\mathbf n/M\). For
\(0\le b\le M\) form integer orders from their successive differences
\[
 \Delta n^{(b)}_{ij}=\lfloor b\,\Delta x_{ij}\rfloor,\qquad
 n^{(b)}_{ij}=\sum_{k\ge j}\Delta n^{(b)}_{ik}.
\]
These run from zero to \(\mathbf n\), and each increment
\(\mathbf h^{(b)}=\mathbf n^{(b+1)}-\mathbf n^{(b)}\) satisfies
the hypotheses of \eqref{loc:increment}. For each \(i,j\) the
quantities \(V_{ij}(\mathbf n^{(b)})\) are nondecreasing in \(b\)
by inclusion of the kernels, and \(O(b)\) by the determinant bound.
The partial sums of
\(\Delta h^{(b)}_{ij}-\Delta x_{ij}\) have absolute value at most
one, and those of \(h^{(b)}_{ij}-x_{ij}\) at most \(r\). By
summation by parts we may replace the increments by \(\mathbf x\)
in the sum of the right sides of \eqref{loc:increment}, with
total error \(O(M)\).

For \(b\ge1\), the estimate \(n^{(b)}_{ij}=b x_{ij}+O(1)\),
Lemma~\ref{loc:compare} and the continuity bound following
\eqref{loc:energy} give
\begin{align*}
 \sum_{i,j}\Delta x_{ij}V_{ij}(\mathbf n^{(b)})
 &=b^{-1}S(\mathbf n^{(b)})+O(1)
   =b E_*(\mathbf x)+O(\log(2+b)),\\
 \sum_{i,j}t_i n^{(b)}_{ij}x_{ij}
 &=b B_*(\mathbf x)+O(1).
\end{align*}
These estimates include the case when \(\mathbf n^{(b)}\) vanishes,
with zero energy and zero length. Summing from \(b=0\) to \(M-1\)
yields \(D(\mathbf n)=\mathcal V(\mathbf n)+O(ML)\). The zero
array is immediate. Applying the same continuity bound to
\(\lfloor N\mathbf q\rfloor\) and \(N\mathbf q\) now proves
\eqref{loc:asymptotic}.
\end{proof}

For the lower bound in \eqref{loc:sandwich}, impose all orders at
one point at a time. When adding the layer of degree \(d\) at \(i\),
let \(W\) be the span of its active rows. Take as many admissible
input columns as \(\dim W\), and form the square output matrix on
these rows. Its determinant is divisible by \(z_i^{d\dim W}\).
For each earlier point \(k\) the determinant is also divisible by
\[
           z_k^{\,\sum_j\Delta n_{kj}\dim(W\cap H_{k,j})}.
\]
Indeed, in \(W\) we can use a saturated basis adapted to the
successive intersections with \(H_{k,j}\). A row in such an
intersection is an integral combination of the first \(j\) rows
of \(B_k\), so its output is divisible by \(z_k^{n_{kj}}\).
These separate basis changes affect the determinant only by units,
and the distinct \(z_k\) are nonassociate primes. Divide out the
power of \(z_i\) and evaluate at \(a_i\). The resulting valuation
bound for the new coefficient minors, summed over the layers, gives
\(D(\mathbf n)\ge\sum_{k<i}c_{ik}\langle H_i,H_k\rangle\)
with integer weights \(\mathbf n\). Apply this to
\(\lfloor N\mathbf q\rfloor\) and divide by \(N^2\). Passing to
the limit proves the lower bound. The upper bound below completes
the proof of Theorem~\ref{thm:localasymptotic}.

\subsection{Projection bound on the tree}

For the upper bound in \eqref{loc:sandwich}, we compare the maximum
over flags with a sum involving only the prescribed leaf flags.
Choose bases for their subspaces and embed
the field generated over \(\Q\) by the entries into \(\C\). For
leaf flags defined over a number field one may take bases over
that field and prescribe its embedding. Extend the embedding to
the field obtained by adjoining the entries of bases for a
maximizing family of flags. This is possible by mapping a
transcendence basis to algebraically independent complex numbers
and then extending over a finite algebraic extension. We may apply
one common invertible complex transformation to the resulting
subspaces. All intersection dimensions are preserved. The depths
\(c_{ij}\) are kept as real coefficients throughout.

In a common Hermitian metric, assign to a flag \(U\) with weights
\(u_1\ge\cdots\ge u_r\) and prefixes \(U_j\) the operator
\[
 \widehat U=u_r I+\sum_{j<r}(u_j-u_{j+1})P_{U_j}.
\]
Here \(P_{U_j}\) is orthogonal projection. This construction preserves
the squared norm. For two flags put
\[
 \delta(U,V)=\Tr(\widehat U\widehat V)-\langle U,V\rangle .
\]
Expanding in the weight differences gives a sum of the nonnegative
quantities \(\Tr(P_{U_j}P_{V_k})-\dim(U_j\cap V_k)\) with coefficients
\((u_j-u_{j+1})(v_k-v_{k+1})\). The terms containing a bottom weight
cancel, even for signed weights. Thus
\[
       d(U,V)^2=\|\widehat U-\widehat V\|^2+2\delta(U,V),
       \qquad \delta(U,V)\ge0,
\]
where the matrix norm is the Hilbert--Schmidt norm.

\begin{lemma}\label{tree:projection}
For every such realization of the prescribed flags,
\begin{equation}\label{tree:projection-bound}
     \mathcal V\le
       \sum_{i<j} c_{ij}\Tr(\widehat H_i\widehat H_j).
\end{equation}
The bound holds also for simultaneous limits of the leaf projections.
\end{lemma}

\begin{proof}
Let \(Y\) be a maximizing family with zero weights at the root.
For an edge \(a=(v,w)\) directed away from the root, let
\(\ell_a\) be its length and put \(L_a=\sum_{i:\,a\in[v_0,v_i]}
\widehat H_i\), where \(v_0\) is the root. The common path to two
leaves has length \(c_{ij}\). Counting each pair of leaves and
telescoping along each path gives
\begin{align*}
 \sum_a\ell_a\|L_a\|^2
   &=B_*+2\sum_{i<j}c_{ij}\Tr(\widehat H_i\widehat H_j),\\
 \sum_{a=(v,w)}\Tr\!\left(L_a(\widehat Y_w-\widehat Y_v)\right)
   &=P(Y)+\sum_i\delta(Y_{v_i},H_i).
\end{align*}
Using \(2\mathcal V=2P(Y)-E(Y)-B_*\), completion of the square yields
\begin{align*}
 &\sum_{i<j}c_{ij}\Tr(\widehat H_i\widehat H_j)-\mathcal V\\
 &\quad=\frac12\sum_{a=(v,w)}
       \frac{\|\widehat Y_w-\widehat Y_v-\ell_a L_a\|^2}{\ell_a}
       +\sum_{a=(v,w)}\frac{\delta(Y_v,Y_w)}{\ell_a}
       +\sum_i\delta(Y_{v_i},H_i)\ge0 .
\end{align*}
In \eqref{tree:projection-bound} the left side is fixed by the
original local data, and the right side is continuous in the leaf
projections. This proves the assertion for limits.
\end{proof}

\section{From local volumes to interpolation}\label{sec:witt}

We now return to the filtrations \(D\) of Section~\ref{sec:geometry}.
Write \(ND\) for the result of repeating each layer \(N\) times
and multiplying the finite flag weights by \(N\). The intersection
term in \eqref{geo:intersection} then scales by \(N^2\). The volume
itself need not scale exactly. We determine the leading term of the
difference \(Z_v=\mathfrak d_v-\mathcal I_v\).

\begin{theorem}\label{local:limit}
At every finite place \(v\) there is a number \(Z_{v,\infty}(D)\)
such that
\[
 Z_v(ND)=N^2 Z_{v,\infty}(D)+O_{D,v}(N\log(2N)).
\]
It satisfies \(0\le Z_{v,\infty}(D)\le J_v\) for every simultaneous
limit of projections as in Section~\ref{sec:geometry}. The expansion
holds for real flag weights and requires no semistability assumption.
\end{theorem}

The proof uses one polynomial variable on each component of the
coefficient ring. Passing to all roots of each polynomial increases
both the volume and the intersection term by the same amount.
This leaves an interpolation problem to which the tree estimate
applies.

\subsection{A polynomial for each slot}

Fix \(v\mid p\), a base frequency \(1\le u<p\), and a component
\(c=(w,\rho)\) containing at least one active slot
\(\tau=(g,k_\tau)\). Throughout the component calculation \(\tau\)
ranges over the finitely many active slots in \(c\).
Let \(K=E_w\), \(O=\OO_K\), and let \(v_K\) have value one on a
uniformizer \(\pi\). Put
\[
 k_*=\max_\tau k_\tau,\qquad D_\tau=p^{k_*-k_\tau},\qquad
 d_v=\frac{\log p}{e(E_v/\Q_p)},\qquad \beta=p^{-k_*}d_v .
\]
Choose a uniformizer \(\varpi\) of the target field \(E_v\).
Since \(g\) induces an isomorphism \(K\to E_v\), we can set
\[
 \alpha_\tau=g^{-1}(\varpi),\qquad f_\tau(T)=T^{D_\tau}-\alpha_\tau
          \quad\text{in } O[T].
\]
In \(A_{\rm inf}\) choose a Teichm\"uller lift \(t=[z]\) with
\(\theta(\varphi^{k_*}t)=\varpi\) by taking compatible roots.
Its tilt valuation is \(\nu^\flat(z)=\beta\). On \(S_c\) we have
\[
       \theta_\tau(t^{D_\tau})=\varpi,\qquad
       \ker\theta_\tau=(f_\tau(t)).
\]
Indeed the kernel formula of \cite[\S6.2]{ASH} applies with
\(\alpha_\tau\) as the source uniformizer and \(t^{D_\tau}\) as
the lift of its image.

The polynomials are separable and pairwise coprime over \(K\).
Roots for different degrees have distinct valuations \(1/D_\tau\).
For equal degrees the two labels agree on the maximal unramified
subfield of \(K\) by the definition of \(c\). If they also gave the
same \(\alpha_\tau\), they would agree on this uniformizer and
hence on \(K\), so the two slots would coincide.

\subsection{Length under substitution}

Use saturated adapted row bases \(B_\tau\in\GL_r(O)\) for the
filtrations before applying \(g\), with orders \(q_{\tau j}\).
Write \(F\in\GL_r(O)\) for an adapted row basis of the finite flag.
For initial shifts \(d=(d_j)\) let \(\ell_N(d)\) be the contribution
of this component to the saturated volume at \(u\), with orders
\(Nq_{\tau j}\), before integration. For nonnegative integers
\(m_1\ge\cdots\ge m_r\) take \(d_j=\beta m_j\).
In \(R_0=O[T]_{(\pi,T)}\) consider the map
\begin{equation}\label{witt:map}
\begin{aligned}
 R_0^r &\longrightarrow
    \bigoplus_j R_0/(T^{m_j})\ \oplus\
    \bigoplus_{\tau,j}R_0/(f_\tau^{Nq_{\tau j}}),\\
 P&\longmapsto
    \big((FP)_j\bmod T^{m_j},\
               (B_\tau P)_j\bmod f_\tau^{Nq_{\tau j}}\big).
\end{aligned}
\end{equation}
We omit zero orders. The first group of outputs is surjective,
with kernel \(F^{-1}\diag_j(T^{m_j})R_0^r\).
Writing \(M\) for the cokernel of the full map, we claim that
\begin{equation}\label{witt:length}
                 \ell_N(\beta m)=\beta\,\operatorname{length}_{O} M .
\end{equation}

Every modulus in \eqref{witt:map} is monic and reduces to a power
of \(T\) modulo \(\pi\). This also holds for their product.
The corresponding polynomial quotients are finite free over \(O\)
and local with maximal ideal induced by \((\pi,T)\). Applying this
to the product shows that polynomial columns already give the whole
image. Over \(K\) the Chinese remainder theorem separates the slots
and the point \(0\), and the row bases are invertible. Thus \(M\)
has finite length over \(O\). Its length over \(R_0\) is the same,
since the residue fields agree.

Substitution \(T\mapsto t\) gives a local homomorphism \(R_0\to S_c\).
The sequence \(\pi,t\) is regular in \(S_c\), since \(\pi\) is
regular and \(S_c/\pi S_c=\OO_{\C_p^\flat}\) is a domain in which
\(z\ne0\). The Koszul resolution of \(R_0/(\pi,T)\) therefore
gives vanishing of all positive \(\operatorname{Tor}^{R_0}\) with
\(S_c\) for this residue field. Induction along a composition series
gives the same vanishing for all modules of finite length over \(R_0\).
After tensoring, each factor of the series for \(M\) becomes
\(S_c/(\pi,t)=\OO_{\C_p^\flat}/(z)\), of valuation length \(\beta\).
Each such factor is \(A_{\rm inf}/(p,t)\) as an \(A_{\rm inf}\)-module.
Extensions remain finitely presented and are killed by powers of
\(p\) and \(t\). Additivity of the
truncated length \cite[\S6.2]{ASH} gives total length
\(\beta\,\operatorname{length}_O M\). Eliminating the first group
of outputs after substitution gives exactly the shifted image in
\cite[Definition~6.17]{ASH}, with the shifts represented by
\(t^{m_j}\). This proves \eqref{witt:length}.

\subsection{Splitting the slots}

Let \(H_\tau\) be the filtration with orders \(q_{\tau j}\) at
\(\tau\). For a vector \(x=(x_j)\) of decreasing weights let
\(F(x)\) denote the flag with row basis \(F\) and these weights.
With the flag pairing of the preceding section define
\begin{equation}\label{witt:pair}
 I_N(d)=N^2\sum_{\{\tau,\sigma\}} c_{\tau\sigma}
                         \langle H_\tau,H_\sigma\rangle
               +N\sum_\tau\langle H_\tau,F(d)\rangle .
\end{equation}
The sum is over unordered pairs of distinct slots. For
\(d_j=Nu w_{v,j}\) this is the contribution to
\(\mathcal I_v(ND)\) before integration against \(du/u^2\).
Indeed the flag pairing expands into the intersection dimensions
in \eqref{geo:intersection}, and \(d(p^{k}u)/(p^ku)=du/u\).

Choose a finite splitting field \(L/K\) for the polynomials
\(f_\tau\), with ramification index \(e'\) and integer valuation
\(v_L|_K=e'v_K\). Denote by \(R_\tau\) the set of roots of \(f_\tau\).
In \eqref{witt:map} extend scalars to \(\OO_L\) and replace each
output modulo \(f_\tau^a\) by its outputs modulo \((T-x)^a\)
for \(x\in R_\tau\). Keep the conditions at \(0\). Denote the
resulting cokernel length over \(\OO_L\) by \(D_N^{\rm pt}(m)\).
Each \(x\in R_\tau\) has the flag \(NH_\tau\), and the point \(0\)
has flag \(F(m)\). Write \(I_N^{\rm pt}(m)\) for the sum over
unordered pairs of distinct points of \(v_L(x-y)\) times the
pairing of their flags.

\begin{lemma}\label{witt:splitting}
For nonnegative integral \(m\) as above,
\begin{equation}\label{witt:cancel}
     \ell_N(\beta m)-I_N(\beta m)
           =\frac{\beta}{e'}\big(D_N^{\rm pt}(m)-I_N^{\rm pt}(m)\big).
\end{equation}
\end{lemma}

\begin{proof}
Extending scalars multiplies \(\operatorname{length}_O M\) by
\(e'\), since \(\OO_L\) is free over \(O\) and \(\OO_L/(\pi)\)
has length \(e'\). For one row with exponent \(a\), the map
\[
 \OO_L[T]/(f_\tau^a)\longrightarrow
          \bigoplus_{x\in R_\tau}\OO_L[T]/(T-x)^a
\]
is injective by torsion freeness and the Chinese remainder theorem
over \(L\). Order the roots. On adjoining a root \(x\), the columns
vanishing at all previous roots \(y\) to order \(a\) are multiples
of \(\prod_y(T-y)^a\), by monic division. Multiplication by this
polynomial modulo \((T-x)^a\) has triangular matrix with constant
diagonal \(\prod_y(x-y)^a\). Thus the length added at this step
is \(a^2\sum_y v_L(x-y)\). The injection on the targets takes
the original image onto the new image. Summing over rows gives
\begin{equation}\label{witt:splitcost}
 D_N^{\rm pt}(m)=e'\operatorname{length}_{O}M+
 N^2\sum_\tau\|H_\tau\|^2
                 \sum_{\{x,y\}\subset R_\tau}v_L(x-y).
\end{equation}
The last sum uses distinct roots.

In \(I_N^{\rm pt}(m)\), pairs from the same slot give exactly the
second term of \eqref{witt:splitcost}. For different slots one has
\begin{equation}\label{witt:contacts}
 \frac{\beta}{e'}\sum_{x\in R_\tau,\,y\in R_\sigma}v_L(x-y)
     =c_{\tau\sigma},\qquad
 \frac1{e'}\sum_{x\in R_\tau}v_L(x)=1.
\end{equation}
Indeed \(v_L(x)=e'/D_\tau\). At distinct degrees the double sum
divided by \(e'\) is \(\min(D_\tau,D_\sigma)\). At a common degree
\(D'\), evaluating \(f_\sigma\) at each root of \(f_\tau\) gives
\(D'v_K(\alpha_\tau-\alpha_\sigma)\) after division by \(e'\).
Multiplication by \(\beta\) gives precisely the contact formula
of \cite[\S6.2]{ASH}, using \(\alpha_\sigma\) as source uniformizer
in the equal degree case. The second equality of
\eqref{witt:contacts} counts the contribution of the point \(0\).
Thus after subtracting the terms within each slot, the remaining
pairing sum is \(e'I_N(\beta m)/\beta\). Apply \eqref{witt:length}.
\end{proof}

\subsection{Real weights and the integrated excess}

\begin{proof}[Proof of Theorem~\ref{local:limit}]
Write \(Q=\sum_{\tau,j}q_{\tau j}\) and \(d_j=Nu w_{v,j}\).
Subtract \(Nu w_{v,r}\) from every shift. The change in each of
\(\ell_N\) and \(I_N\) is \(-N^2 u w_{v,r}Q\), by the common shift
rule of \cite[Lemma~6.18]{ASH} and \eqref{witt:pair}. Set
\[
     \gamma_j=\frac{u(w_{v,j}-w_{v,r})}{\beta},\qquad
     m_j=\lfloor N\gamma_j\rfloor .
\]
The translated shifts lie between \(\beta m\) and
\(\beta(m+\mathbf1)\) coordinatewise. Both quantities are monotone
in the shifts, for \(\ell_N\) by inclusion of images and for \(I_N\)
by the flag pairing. Rounding down therefore decreases each by at
most \(\beta N Q\). Together with Lemma~\ref{witt:splitting} this gives
\begin{equation}\label{witt:round}
 \left|\ell_N(d)-I_N(d)
         -\frac{\beta}{e'}\big(D_N^{\rm pt}(m)-I_N^{\rm pt}(m)\big)
                                                    \right|\le\beta NQ .
\end{equation}

Use the unscaled flags \(H_x=H_\tau\) for \(x\in R_\tau\)
and \(H_0=F(\gamma)\). Put
\[
 \mathcal I^{\rm pt}=\sum_{\{x,y\}}v_L(x-y)\langle H_x,H_y\rangle ,
\]
including \(0\) among the points. Write \(\mathcal V\) for the
quadratic coefficient of the tree with these leaf flags.
By Theorem~\ref{thm:localasymptotic} and \eqref{witt:round},
\begin{equation}\label{witt:localmain}
 \ell_N(d)-I_N(d)=
    N^2\frac{\beta}{e'}(\mathcal V-\mathcal I^{\rm pt})
                      +O_{D,v}(N\log(2N)).
\end{equation}
In the pairing sum, rounding the weights at \(0\) costs only
\(O_{D,v}(N)\) since the other weights are \(O_{D,v}(N)\).
There are finitely many subintervals of \([1,p)\) on which all
active slots and their row filtrations are fixed. On each, the
points, the integral bases and the tree can be chosen once.
Only the weights at \(0\) vary, in a bounded interval. The uniform
estimate for the interpolation length therefore applies throughout
each subinterval. In particular the leading term is measurable,
also by taking the pointwise limit on the left after division by
\(N^2\).

By Lemma~\ref{tree:projection} the coefficient in
\eqref{witt:localmain} is at most
\[
 \frac{\beta}{e'}\sum_{\{x,y\}}v_L(x-y)
     \big(\Tr(\widehat H_x\widehat H_y)-\langle H_x,H_y\rangle\big).
\]
The effective prefixes are defined over \(E\) before scalar
extension. Choose the same embedding and simultaneous transformations
as for the projections in Section~\ref{sec:geometry}. The terms
within a slot vanish, since the two flags agree. Equation
\eqref{witt:contacts} converts the pairs between different slots to
their original contacts. For the pairs with \(0\), the factor
\(\beta\) changes the successive differences of the weights
\(\gamma_j\) into \(u\beta_{v,j}\). Thus the displayed sum is the
component of the integrand of \(J_v\). This inequality persists
in the simultaneous limit of the projections. Sum
\eqref{witt:localmain} over components and integrate against
\(du/u^2\). The upper bound follows, and Lemma~\ref{geo:integral}
gives nonnegativity after division by \(N^2\) and passage to the limit.
\end{proof}

\begin{example}\label{witt:three}
For the three lines of Example~\ref{geo:three} the excess at \(v\mid5\)
satisfies
\[
             Z_v(D)=\frac{\log5}{8},\qquad
             Z_{v,\infty}(D)=\frac{3\log5}{32}.
\]
Indeed all three shifts are zero, so the three polynomials have
degree one. The three points have pairwise contact depth one over
\(E_v\) in the integer normalization. We may omit the point \(0\)
since its orders are zero. The intersection term vanishes.

Choose leaf depths two. At the common vertex of depth one give both
coordinates weight \(3/2\). At each leaf increase the weight on the
prescribed line by one. Then \(P(Y)=E(Y)=15/2\) and \(B_*=6\) in
\eqref{loc:energy}, giving \(\mathcal V\ge3/4\).
For the upper bound take one complex change of coordinates sending
the three lines to lines generated by real unit vectors at angles
\(0,\pi/3,2\pi/3\). Such a map exists since any three distinct
points on a projective line can be sent to any other ordered triple.
Each pair of projections has trace of its product equal to \(1/4\).
Lemma~\ref{tree:projection} gives \(\mathcal V\le3/4\). The length
unit is \(\beta=(\log5)/4\), and \([1,2)\) has mass \(1/2\).
Equation~\eqref{witt:localmain} now gives the stated limit.
\end{example}

\section{The quadratic term in arbitrary rank}\label{sec:quadratic}

Fix a totally imaginary Galois extension \(E/\Q\) and a rank \(r\ge2\).
For a system \(D\) as in Section~\ref{sec:geometry}, let \(ND\) repeat
every layer \(N\) times and multiply every finite flag weight by \(N\).
Keep the classes and multiply the envelope by \(N\). Semistability is
preserved, and the same limiting projections give the matrices
\(NX_s,NY_v\). We shall compare
\[
 \mathcal L_N(D)=e\sum_v n_vG_v(ND),\qquad
 \mathcal L_\infty(D)=\lim_{N\to\infty}\frac{\mathcal L_N(D)}{N^2}
\]
with the archimedean forms of the original system. The limit allows
arbitrary filtrations, including those for which the local excess in
Lemma~\ref{geo:integral} is positive.

\subsection{The global bound}

\begin{proposition}\label{prop:quadratic}
For every system \(D\) the limit exists and
\begin{equation}\label{quad:asymptotic}
      \mathcal L_N(D)=N^2\mathcal L_\infty(D)+O_D(N\log(2N)).
\end{equation}
For semistable \(D\) and every balanced family of limiting projections,
\begin{equation}\label{quad:bound}
             \mathcal L_\infty(D)\le A_\Gamma(X)-\mathcal W(X).
\end{equation}
Both assertions hold without any hypothesis on zeros or poles.
\end{proposition}

\begin{proof}
Put \(Z_N=\sum_v n_v Z_v(ND)\). The intersection sum
\eqref{geo:intersection} scales by \(N^2\), since a pair of layers
occurs \(N^2\) times and each repeated layer meets flag weights
multiplied by \(N\). Both subtractions in \eqref{geo:gain} scale
by the same factor. Hence
\begin{equation}\label{quad:exact}
       \mathcal L_N=N^2(\mathcal L_1-Z_1)+Z_N .
\end{equation}
The finite set of places that can contribute is independent of
the dilation, since the support, the ramified primes and the places
with nonzero flag weights are unchanged. Summing the local estimates
of Theorem~\ref{local:limit} gives
\[
 Z_N=N^2Z_\infty+O_D(N\log(2N)),\qquad
 Z_\infty=\sum_v n_v Z_{v,\infty}(D).
\]
This proves \eqref{quad:asymptotic}, with
\(\mathcal L_\infty=\mathcal L_1-Z_1+Z_\infty\).

For semistable \(D\), take a balanced family as in
Lemma~\ref{geo:balancing}. Put \(J=\sum_v n_vJ_v\). The local
projection bound gives \(0\le Z_\infty\le J\). Inserting the
expression for \(\mathcal L_\infty\) into \eqref{geo:identity} gives
\begin{equation}\label{quad:gap}
 A_\Gamma(X)-\mathcal L_\infty=\mathcal W(X)+J-Z_\infty .
\end{equation}
This proves \eqref{quad:bound}. For the envelope bound one adds
the sum of squares in \eqref{geo:pair-square} to the right side.
\end{proof}

\subsection{Strict positivity on a fixed partition}

To pass from the limit to all sufficiently large integers, we need
a positive lower bound for \(\mathcal W(X)\) independent of the
choice of balancing projections. It suffices to work on the finite
partition of the given system.

\begin{lemma}\label{quad:positive}
Assume \(\mathsf A_E\). Fix a compact interval in \((0,\infty)\)
and a finite partition of it for each label. There is a constant
\(c>0\) depending only on the field and these partitions such that
\[
                    \mathcal W(f)\ge c R(f^2)
\]
for all real step profiles on these pieces, extended by zero.
\end{lemma}

\begin{proof}
First fix \(\rho\in\widehat G\), including the possibility \(\rho=1\).
For every \(\eta>0\), the interval \((T-\eta,T+\eta)\) contains
a zero ordinate of \(\Lambda(s,\rho)\) for every sufficiently large
\(T\). To see this, apply \eqref{eq:signed-explicit} to
\(V(y)=\exp(-iTy)h(y)\), where \(h\) is smooth of compact support.
We obtain
\begin{equation}\label{quad:modulation}
 \sum_\gamma m_{\rho,\gamma}|\widehat h(\gamma-T)|^2
       =r_\rho\|h\|_2^2\log T+O_{\rho,h}(1).
\end{equation}
Indeed the modulation multiplies each of the finitely many prime
correlations by a phase. The polar term is bounded. By Stirling's
formula \(M_\rho(t)=r_\rho\log(2+|t|)+O_\rho(1)\), and
\(\log(2+|T+x|)-\log T=O(\log(2+|x|))\) for \(T\ge2\).
The integral in \eqref{eq:wrho} now gives the claimed main term
by Plancherel and rapid decay.

By dilating a nonzero smooth function of compact support, choose
\(h\) with \(\|h'\|_2^2<\eta^2\|h\|_2^2\). Subtract
\eqref{quad:modulation} for \(h'\) from \(\eta^2\) times the same
formula for \(h\). The resulting sum
\[
  \sum_\gamma m_{\rho,\gamma}
       \bigl(\eta^2-(\gamma-T)^2\bigr)|\widehat h(\gamma-T)|^2
\]
is positive for all sufficiently large \(T\). As the multiplicities
are nonnegative, this proves the assertion about ordinates.

Suppose now that \(\mathcal W(f)=0\). By \eqref{eq:weilsum},
\(\widehat F_\rho(\gamma)=0\) at every such ordinate, where
\(F_g(y)=\exp(-y/2)f_g(\exp y)\). Each component of
\[
                  (it-1/2)\widehat F_\rho(t)
\]
is a finite sum \(\sum_j b_j\exp(it y_j)\) over distinct logarithms
of endpoints, by integration on the pieces. Its derivative is bounded.
Since \(\eta\) can be arbitrarily small, the assertion about ordinates
forces this sum to tend to zero as \(t\to+\infty\). Its mean square
on \([0,T]\) tends to \(\sum_j|b_j|^2\), so every coefficient vanishes.
This holds for every \(\rho\), and Fourier uniqueness gives \(f=0\)
almost everywhere. The form is continuous on the fixed finite
dimensional space of profiles by \eqref{eq:energy}. Minimizing on
the unit sphere for \(R(f^2)\) proves the lemma.
\end{proof}

\subsection{Equivalence in each fixed rank}

\begin{theorem}\label{thm:quadratic}
For any one fixed rank \(r\ge2\) the following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.3em]
\item \(\mathsf A_E\) holds.
\item For every semistable system \(D\) of rank \(r\) and every
balanced family of limiting projections,
\[
                       \mathcal L_\infty(D)\le A_\Gamma(X).
\]
\item For every such system and all permitted classes and envelopes,
\[
                       \mathcal L_\infty(D)\le\mathcal A_{*,b}(a).
\]
\item For each semistable system \(D\) of rank \(r\) there is an
integer \(N_0(D)\) such that for all integers \(N\ge N_0(D)\),
\begin{equation}\label{quad:eventual}
             \mathcal L_N(D)\le N^2 A_\Gamma(X)
                               \le N^2\mathcal A_{*,b}(a)
\end{equation}
for all balanced families of limiting projections and all permitted
classes and envelopes.
\end{enumerate}
If \(\mathsf A_E\) holds and \(R(\|a\|^2)>0\), the first gap in
\eqref{quad:eventual} is at least \(c_DN^2\) for some \(c_D>0\)
and all sufficiently large \(N\), uniformly in the same choices.
For the implication \textup{(iii)} \(\Rightarrow\) \textup{(i)}
it suffices to use the strictly stable tests of
Theorem~\ref{thm:geometry}\textup{(iv)}.
\end{theorem}

\begin{proof}
Under (i), the nonnegativity in \eqref{eq:weilsum} and
\eqref{quad:bound} give (ii). Equation \eqref{geo:pair-square}
gives (ii) \(\Rightarrow\) (iii).

Still assuming (i), apply Lemma~\ref{quad:positive} in a real
orthonormal basis of the Hermitian matrices. Since
\(\|X_s\|^2=\|a_s\|^2\), this gives
\[
                \mathcal W(X)\ge c R(\|a\|^2).
\]
The partition need only record the original filtrations. All the
matrices \(X_s\) are constant on its pieces, even when a choice of
classes or envelope uses a refinement. By \eqref{quad:asymptotic}
and \eqref{quad:bound},
\[
 N^2 A_\Gamma(X)-\mathcal L_N(D)
        \ge cN^2 R(\|a\|^2)-O_D(N\log(2N)).
\]
For \(R(\|a\|^2)>0\) this proves the asserted gap. If
\(R(\|a\|^2)=0\), every nonzero layer is the whole space. In a
basis adapted to the finite flag all coordinates then have the
same orders. The flag weights sum to zero, so
\(\mathfrak d_v(ND)=rN^2 C_v(\mu)\) by the scalar calculation in
Lemma~\ref{geo:integral}. Thus \(\mathcal L_N=0\) and \(X=0\).
This proves (iv) in both cases. Dividing by \(N^2\) and taking
the limit gives (iv) \(\Rightarrow\) (iii).

Finally take one fixed test from the two bases in
Theorem~\ref{thm:geometry}. Repeating the layers preserves
integral coordinates on each orbit. Lemma~\ref{geo:integral}
gives \(Z_N=0\) for every \(N\), so \eqref{quad:exact} gives
\(\mathcal L_\infty(D)=\mathcal L_1(D)\). Hence (iii) gives the
bound for these tests at their original orders, even with the
height term omitted. Adding \(e\Phi\ge0\) gives precisely the
hypothesis of Theorem~\ref{thm:geometry}\textup{(iv)}, which implies
(i). Here the common dilation limit was taken separately for each
fixed test, before varying its main and auxiliary intervals.
\end{proof}

This also proves Theorem~\ref{thm:mainquadratic}. Indeed, the
eventual bound by \(N^2\mathcal A_{*,b}(a)\) alone gives
\(\mathcal L_\infty(D)\le\mathcal A_{*,b}(a)\) by passage to
the limit.

The threshold in \eqref{quad:eventual} can depend on the entire
system of filtrations and finite flags. For general data the argument
controls \(Z_\infty\) by \(J\). To recover \eqref{geo:full} at the
original orders one would need to bound \(Z_1\) by
\(e\Phi+J+\mathcal W(X)+\mathcal A_{*,b}(a)-A_\Gamma(X)\).

\subsection{A linear difference at identical quadratic terms}

\begin{example}\label{quad:linear}
Let \(E=\Q(\sqrt{-7})\), let \(r=2\), and take zero flag weights.
Set \(I=[1,6/5)\) and \(m_I=\int_I du/u^2=1/6\). At every label
use one layer on \(L=E(1,0)\) over \(I\) and two layers on \(M\)
over \(2I\), with no other requests. Denote the systems by \(D_0,D_1\)
according as
\[
                        M=M_0=E(0,1)
              \quad\text{or}\quad M=M_1=E(1,2).
\]
The two lines have equal mass since \(2I\) has mass \(m_I/2\).
In each case one can map the two lines to the same ordered pair
of orthogonal axes over \(\C\). This gives balance and semistability
and makes the profiles \(X\) identical. Nevertheless, for every
positive integer \(N\),
\begin{equation}\label{quad:linear-gap}
           \mathcal L_N(D_1)-\mathcal L_N(D_0)=e\,m_I N\log 2 .
\end{equation}

Indeed the two systems have the same orders and intersection
dimensions, so only \(Z_N\) can differ in \eqref{quad:exact}.
The first system has integral coordinates everywhere. For the second,
any component seeing a single line has integral coordinates too.
A contact between
the two bands requires a prime power in \((5/3,12/5)\), hence \(2\).
Since \(-7\equiv1\bmod 8\), the prime \(2\) splits in \(E\).
At either place above \(2\) there are \(e\) components, one for
each label. For \(u\in I\) each has
the two slots at \(u,2u\), with distinct lines and zero intersection.
Choose \(2\) as uniformizer. In \eqref{witt:length} the two
moduli are \(T^2-2\) and \(T-2\), with length unit \((\log 2)/2\).
For columns \((f,g)\) the requested outputs are
\[
           f\bmod (T^2-2)^N,\qquad
           f+2g\bmod (T-2)^{2N}.
\]
The first output is onto. On its kernel the second output has
image generated by \((T^2-2)^N\) and \(2\), so the cokernel is
\[
     \Z_2[T]\big/\big((T^2-2)^N,(T-2)^{2N},2\big)
             \simeq\mathbb F_2[T]/(T^{2N}).
\]
Its length is \(2N\). Integrating over \(I\), summing over components
and using \(\sum_{v\mid2}n_v=1\) proves \eqref{quad:linear-gap}.

Thus the limits \(\mathcal L_\infty\) coincide. The linear difference
also has a height interpretation. For these data
\[
              e\Phi(ND_i)=e\,m_I N\bigl(H(L)+H(M_i)-H(V)\bigr).
\]
The displayed generators are primitive at every finite place.
At infinity the product of their lengths is at least the norm of
their exterior product, with equality for orthogonal generators.
Their determinants in the coordinate basis are \(1\) and \(2\),
respectively. Minimizing over compatible metrics therefore gives
height costs \(0\) and \(e\,m_I N\log 2\). The difference in
\eqref{quad:linear-gap} is exactly the difference of these minima.
\end{example}

\section{Detection by a single family of windows}\label{sec:harmonic}

We return to a finite Galois extension \(E/\Q\) of either signature.
Both the packet construction and the finite tests will produce the
same upper bound for a prime sum. The weight below keeps its squared
integral bounded while its integral tends to infinity. This separates
a pole from the archimedean contribution even with a logarithmic loss.

For \(T>0\) define \(w_T\) on \([0,T)\) and extend it by zero to
the rest of the real line. Put
\[
 w_T(y)=\frac1{1+T-y}\quad(0\le y<T),\qquad
 Q(F)=\mathcal P(F)-\mathcal J(F).
\]
Use the constant signal \(F_g(y)=w_T(y)\). For each nontrivial
irreducible character \(\chi=\chi_\rho\) of degree \(r\) and each
\(\omega\in\R\), use also the two signals
\begin{equation}\label{hw:signals}
 \begin{aligned}
 F_{R,g}(y)&=w_T(y)\big(B+\Re(\chi(g)\exp(-i\omega y))\big),\\
 F_{I,g}(y)&=w_T(y)\big(B+\Im(\chi(g)\exp(-i\omega y))\big),\qquad
 B=2r(1+|\omega|).
 \end{aligned}
\end{equation}
All three signals are nonnegative. The choice of \(B\) makes
\(\exp(y/2)F_g(y)\) nondecreasing inside the window.

\begin{theorem}\label{thm:harmonic}
The assertion \(\mathsf A_E\) is equivalent to the bounds
\[
            \limsup_{T\to\infty}\frac{Q(F)}{\log^2(2+T)}\le0
\]
for the constant signal and both signals in \eqref{hw:signals} for
every fixed \(\rho,\omega\) as above. In fact \(\mathsf A_E\) gives
an upper bound independent of \(T\) for each such signal.
\end{theorem}

We use the following form of Landau's argument.

\begin{lemma}\label{lem:landau}
Let \(U\) be a real locally integrable function of exponential order
on \([0,\infty)\) such that, for every \(\varepsilon>0\),
\(U(T)\le C_\varepsilon\exp(\varepsilon T)\) for large \(T\).
If its Laplace transform admits holomorphic continuation along the
positive real axis, the integral converges absolutely throughout
\(\Re z>0\).
\end{lemma}

\begin{proof}
Discard a bounded initial interval and take the nonnegative difference
\(C_\varepsilon\exp(\varepsilon T)-U(T)\) on the remaining interval.
Its transform continues along the real interval
\((\varepsilon,\infty)\). If the abscissa of convergence
\(\sigma\) were larger than \(\varepsilon\), the transform would be
holomorphic on a disk about \(\sigma\). For small \(h>0\) its Taylor
series at \(\sigma+h\) would then converge at \(\sigma-h\). Each term
there is the integral of the nonnegative difference times
\(\exp(-(\sigma+h)T)(2hT)^j/j!\). Monotone convergence gives convergence
of the integral at \(\sigma-h\), a contradiction. Now let
\(\varepsilon\) tend to zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:harmonic}]
On a band of length \(\log2\) at distance about \(j\log 2\) from the
right endpoint the supremum and variation of each signal are
\(O_B((1+j)^{-1})\). Consequently \(\mathcal A(F)=O_{E,B}(1)\)
by Lemma~\ref{lem:bv}. The implication from \(\mathsf A_E\) follows
from \eqref{eq:weil}.

\smallskip
\noindent\emph{Locating the divisor.}
Assume the stated upper bounds. We pair a function \(U(T)\) with a
meromorphic function \(H(z)\) in two ways. Write
\[
 \begin{aligned}
 H_1(z)&=d_1(1/2+z)-(z-1/2)^{-1}-(z+1/2)^{-1},\\
 H_\rho(z)&=\tfrac12\big(d_\rho(1/2+z+i\omega)
                      +d_\rho^\#(1/2+z-i\omega)\big),
 \qquad d^\#(s)=\overline{d(\bar s)}.
 \end{aligned}
\]
The pairs are
\[
 (Q(w_T),H_1),\qquad
 \big(Q(F_R)+Q(F_I),\,2B^2H_1+H_\rho/r\big).
\]
Here \(w_T\) is used at every label. For either pair set
\[
 M(z)=z\int_0^\infty\exp(-zT)U(T)\,dT,\qquad
 L_0(z)=\int_0^\infty\frac{\exp(-zu)}{1+u}\,du
       =\int_0^\infty\frac{\exp(-t)}{z+t}\,dt .
\]
In particular \(L_0\) has positive real part on \(\Re z>0\).
We claim that for \(\Re z>1/2\)
\begin{equation}\label{hw:transform}
 M(z)=\int_0^\infty \exp(-v)L_0(z+v)H(z+v)\,dv,
       \qquad M(z)-M'(z)=L_0(z)H(z).
\end{equation}

For \(x\ge0\) the autocorrelation of \(w_T\) at \(x\) is
\[
 K_T(x)=\int_0^{(T-x)_+}\frac{du}{(1+u)(1+u+x)} .
\]
The contribution of \(\mathcal J(w_T)\) is the integral of this
function on the positive half axis against
\((\exp(x/2)+\exp(-x/2))\,dx\). This gives exactly the two subtractions
in \(H_1\). In the second pair the constant terms contribute
\(2B^2 Q(w_T)\). The mixed terms vanish since \(\E_g\chi(g)=0\).
Adding the real and imaginary products gives the real part of the
complex product with a conjugate on the second factor. The identity
\[
       \E_g\chi(g)\overline{\chi(\tau^{-1}g)}=\chi(\tau)/r
\]
then gives the remaining transform \(H_\rho/r\), with the shift
\(+i\omega\) in \(d_\rho\).

Indeed, for each such measure on the shifts, first integrating in
\(T\) sends \(K_T(x)\) to
\[
 \begin{aligned}
 z\int_0^\infty \exp(-zT)K_T(x)\,dT
 &=\exp(-zx)\int_0^\infty\frac{\exp(-zu)}{(1+u)(1+u+x)}\,du\\
 &=\int_0^\infty \exp(-v)L_0(z+v)\exp(-(z+v)x)\,dv .
 \end{aligned}
\]
All interchanges are absolutely convergent for \(\Re z>1/2\)
by \eqref{eq:logder} and the displayed polar density. This proves
the integral in \eqref{hw:transform}. For real \(z>1/2\) substitute
\(t=z+v\) and differentiate at the lower endpoint. The derivative
identity follows throughout this half plane by holomorphy.

Whenever \(H\) has no pole on the positive real axis, the equation
\((\exp(-z)M)'=-\exp(-z)L_0H\) continues \(M\) holomorphically
along that axis. Indeed, on a sufficiently narrow neighborhood of
each compact segment the right side has a primitive. The function
\(U\) is locally bounded and of exponential order by the defining
prime sums. The assumed upper bounds and Lemma~\ref{lem:landau}
now give a holomorphic \(M\) on \(\Re z>0\).
Since \(L_0\) has no zero there,
\(H=(M-M')/L_0\) is holomorphic on that entire half plane.

Apply this first to \(H_1\). The pole of \(d_1\) at \(1\) has been
removed. The Euler product for \(s>1\) and the alternating series for
\(0<s<1\) exclude real zeros of \(\zeta\). Thus \(H_1\) has no pole
on the positive real axis and we get RH. Next fix \(\rho\ne1\).
Choose \(\omega\) outside the countable set of half sums of ordinates
of two poles of \(d_\rho\) in \(\Re s>1/2\), allowing repetition.
Then the two terms in \(H_\rho\) have no pole on the positive real
axis and no common pole in the open right half plane. Applying the
argument to the second pair shows that \(d_\rho\) has no pole to the
right of the critical line. Doing this for every \(\rho\) and using
the functional equation gives the line condition.

\smallskip
\noindent\emph{Determining the sign.}
We may now take any real \(\omega\). The integral and the total
variation of the zero extension of \(w_T\) give
\[
 \widehat w_T(0)=\log(1+T),\qquad
 |\widehat w_T(t)|\le 2/|t|\quad(t\ne0).
\]
In \eqref{eq:weil} the constant parts of the two signals contribute
\(O_{E,B}(1)\) to the sum over zeros since \(\zeta(1/2)\ne0\).
Splitting the complex signal into real and imaginary parts gives
half the sum of the squares for the signal and its conjugate.
These two sums agree by
\(m_{\bar\rho,-\gamma}=m_{\rho,\gamma}\). The character has norm one,
so the total nontrivial contribution to the spectral sum is
\[
          \frac1r\sum_\gamma m_{\rho,\gamma}
                     |\widehat w_T(\gamma-\omega)|^2 .
\]
Away from \(\gamma=\omega\) this is \(O_{E,\omega}(1)\) by discreteness
and the summability in the proof of Theorem~\ref{thm:weil}. Hence
\begin{equation}\label{hw:sign}
 Q(F_R)+Q(F_I)=-\frac{m_{\rho,\omega}}{2r}\log^2(1+T)
                         +O_{E,\rho,\omega}(1).
\end{equation}
A negative order contradicts the assumed two upper bounds. This
proves \(\mathsf A_E\).
\end{proof}

\section{The scalar volume comparison}\label{sec:scalar}

Throughout this section \(E/\Q\) is a fixed totally imaginary finite
Galois extension, with \(G=\Gal(E/\Q)\) and \(e=|G|\).
We compute the difference between the two sides of the volume
comparison of \cite[Theorem~8.4 and Corollary~8.5]{ASH} when every
block has dimension one. Two terms of this difference are controlled
by positivity of \(\mathcal W\). The other two are nonnegative by
linear algebra. This will give the implication from \(\mathsf A_E\)
to the full scalar comparison over the given field \(E\).

\subsection{Packets and leading coordinates}

We recall the data of \cite[Definition~8.1]{ASH}. Fix an ordered
coordinate system on the row space \(E^r\), \(r\ge 1\), and let
\(H_h\) be the span of the first \(h\) coordinate rows, \(0\le h\le r\).
The scalar blocks are the lines \(H_h/H_{h-1}\). Choose \(k\ge1\)
rows \(L_i\in E^r\), called packet rows. Each packet has the same
\(m\ge2\) leaves with shares
\[
 c_\ell=2^{-\lambda_\ell},\qquad
 \lambda_\ell\in\Z_{>0},\qquad \sum_{\ell=1}^m c_\ell=1 .
\]
For each \(i,\ell\) take an indicator profile \(d_{i\ell}\) on
the slots \(s=(g,u)\). All slot data are constant on a common
finite interval partition at each label, with endpoints ignored.
The indicators have compact support in frequency. In sums over
pieces we use a compact interval containing all these supports.
Write
\[
 q_i=\sum_{\ell=1}^m d_{i\ell},\qquad
 B_i=B(q_i),\quad R_i=R(q_i),\qquad I=\{i:R_i>0\}.
\]
At each slot the rows with \(q_i(s)>0\) must be linearly independent.
For \(j\ge1\) let
\[
       V_{s,j}=\operatorname{span}_E\{L_i:q_i(s)\ge j\}.
\]

At the slot \(s\) choose a new basis of \(V_{s,1}\) with positive
integer orders. The rows of order at least \(j\) must form a basis
of \(V_{s,j}\) for every \(j\). The last nonzero coordinates of the
new rows must occur at distinct indices. For the row ending at
\(h\) denote its order by \(p_h(s)\) and its last coefficient by
\(b_h(s)\in E^\times\). If there is no such row put \(p_h(s)=0\),
\(b_h(s)=1\). These coefficients are specified before applying \(g\).
Write \(D_j(s)\) for the determinant expressing the new basis of
\(V_{s,j}\) in the original packet basis of that space and set
\[
       D_{\rm mult}(s)=\prod_{j\ge1}D_j(s),\qquad
       \Delta_h=\frac{R(p_h)}e .
\]
Empty determinants are one. The two bases at each level have the
same size. Thus the multisets of positive orders agree at the slot,
and in particular
\begin{equation}\label{sc:squares}
                  \sum_i q_i(s)^2=\sum_h p_h(s)^2 .
\end{equation}

At each embedding \(\iota:E\hookrightarrow\C\) choose a Hermitian
metric on the row space, with conjugate metrics at conjugate
embeddings. Denote the dual norm on columns by \(\|\cdot\|_{*,\iota}\).
Let \(\eta_{h,\iota}\) be the length of the image of the \(h\)-th
coordinate row in the quotient metric on \(H_h/H_{h-1}\) at \(\iota\).
Use \(\operatorname{avg}_\iota\) for the average over the \(e\)
embeddings and put \(G_h=\operatorname{avg}_\iota\log\eta_{h,\iota}\).
For \(i\in I\) choose positive numbers \(t_{i,\iota}\), equal at
conjugate embeddings, subject to the frame bound
\begin{equation}\label{sc:frame}
       \sum_{i\in I}t_{i,\iota}^2|\iota(L_i)y|^2
                     \le \|y\|_{*,\iota}^2
                     \qquad(y\in\C^r).
\end{equation}
The choice \(t_{i,\iota}=1/(\sqrt k\,\|\iota(L_i)\|_\iota)\) always
satisfies this bound by duality.

\subsection{Local volumes and the comparison}

At a finite place the flag basis in a scalar block is a unit of
\(\OO_E\) and its single weight is zero, since the weights on a block
sum to zero. Multiplication by a unit preserves the input lattice.
The local volume of
the leading rows on block \(h\) in \cite[Definition~6.17]{ASH} is
\begin{equation}\label{sc:local}
 D_v(h)=C_v(p_h)+\int p_h(s)\,\nu_v\bigl(g(b_h(s))\bigr)\,dR(s).
\end{equation}
Indeed, the row \(1\) with orders \(p_h\) has volume \(C_v(p_h)\)
by \cite[Lemma~6.18(a)]{ASH}. At \(v\mid p\) write a frequency
as \(p^a u_0\), \(1\le u_0<p\). Multiplying the row at
\(s=(g,p^a u_0)\) by \(b_h(s)\) adds
\(p_h(s)p^{-a}\nu_v(g(b_h(s)))\) to the discounted pivot sum
by \cite[Lemma~6.18(b)]{ASH}. Since
\(p^{-a}du_0/u_0^2=d(p^a u_0)/(p^a u_0)^2\), integration gives
\eqref{sc:local}, including for fractional coefficients. This
formula retains the contacts at ramified places. Summing it gives
\begin{equation}\label{sc:product}
 \sum_v n_vD_v(h)=C(p_h)+
   \int p_h(s)\operatorname{avg}_\iota\log|\iota(b_h(s))|\,dR(s).
\end{equation}
Here the product formula applies to \(g(b_h(s))\), and composition
with \(g\) permutes the embeddings in the average.

The \emph{scalar comparison} is the assertion that for every choice
of the preceding data one has
\begin{equation}\label{sc:D}
\begin{aligned}
  \sum_v n_v\sum_h D_v(h)
  &\le \sum_h\Delta_h\bigl(B(p_h)-eG_h\bigr)\\
  &\quad +\sum_i\left(C(q_i)-\frac{B_iR_i}{e}
                      +\sum_\ell\frac{\mathcal W(d_{i\ell})}{c_\ell}\right)\\
  &\quad +\int\operatorname{avg}_\iota\log|\iota(D_{\rm mult}(s))|\,dR(s)
               -\sum_{i\in I}R_i\operatorname{avg}_\iota\log t_{i,\iota}.
\end{aligned}
\end{equation}
This is the specialization of \cite[Corollary~8.5]{ASH} to scalar
blocks. The particular weights following \eqref{sc:frame} recover
\cite[Theorem~8.4]{ASH} for these blocks. For the comparison with
blocks of general rank see also \cite[\S9]{Rank}. We now deduce
\eqref{sc:D} directly from a condition on real profiles.

\subsection{An identity for the difference}

The contribution from the leaves and the change in the
archimedean pairings will be denoted by
\begin{align}
 \mathcal D&=\sum_i\left(\sum_\ell\frac{\mathcal W(d_{i\ell})}{c_\ell}
                                     -\mathcal W(q_i)\right),\label{sc:leaf}\\
 \mathcal D_\Gamma&=\sum_i A_\Gamma(q_i)-\sum_h A_\Gamma(p_h).
                                                          \label{sc:pairs}
\end{align}
At a level \(j\) define the product of the lengths in the quotient
lines by
\[
    V_{\iota}(s,j)=
        \prod_{h:\,p_h(s)\ge j}\bigl(|\iota(b_h(s))|\,\eta_{h,\iota}\bigr).
\]
Define the metric contribution by
\begin{equation}\label{sc:metric}
\begin{aligned}
 \mathcal H=\int\operatorname{avg}_\iota\Big(&
      \log|\iota(D_{\rm mult}(s))|
        -\sum_{i\in I}q_i(s)\log t_{i,\iota}\\
       &-\sum_{j\ge1}\log V_{\iota}(s,j)\Big)\,dR(s).
\end{aligned}
\end{equation}
All products and sums over levels are finite after empty levels
are omitted.

\begin{theorem}\label{thm:scalar}
For every scalar presentation and every frame satisfying
\eqref{sc:frame}, the right side of \eqref{sc:D} minus its left
side is exactly
\begin{equation}\label{sc:decomposition}
          \mathcal D+\mathcal D_\Gamma+\mathcal H+\sum_h\mathcal W(p_h).
\end{equation}
The terms \(\mathcal D_\Gamma\) and \(\mathcal H\) are always nonnegative.
If \(\mathcal W(f)\ge0\) for every real profile \(f\), each term
in \eqref{sc:decomposition} is nonnegative. In particular
\(\mathsf A_E\) implies the scalar comparison.
\end{theorem}

\begin{proof}
For any input packet the definition of \(\mathcal W\) gives
\[
 C(q_i)-\frac{B_iR_i}{e}
     =A_\Gamma(q_i)+\tfrac12D_E R(q_i^2)-\mathcal W(q_i).
\]
For the outputs, expanding the product of the quotient lengths gives
\[
\begin{aligned}
 \int\operatorname{avg}_\iota\sum_{j\ge1}\log V_{\iota}(s,j)\,dR(s)
   &=\sum_h R(p_h)G_h\\
   &\quad+\sum_h\int p_h(s)\operatorname{avg}_\iota
                                 \log|\iota(b_h(s))|\,dR(s).
\end{aligned}
\]
Subtract \eqref{sc:product} for every \(h\) from the right side
of \eqref{sc:D}. The logarithms of the leading coefficients and the
terms \(e\Delta_h G_h\) combine with the last line of \eqref{sc:D}
to give \(\mathcal H\). Insert the input identity above and use
\eqref{sc:squares} to transfer the whole discriminant term to the
outputs. After removing \(\mathcal D+\mathcal D_\Gamma+\mathcal H\), what
remains is
\[
 \sum_h\left(A_\Gamma(p_h)+\frac{D_E}{2}R(p_h^2)
                   +\frac{R(p_h)B(p_h)}e-C(p_h)\right)
        =\sum_h\mathcal W(p_h).
\]
This proves the identity without a positivity hypothesis.

\smallskip
\noindent\emph{The pairings.}
For \(U\le E^r\) let
\[
 J(U)=\{h:\dim(U\cap H_h)>\dim(U\cap H_{h-1})\}.
\]
Each jump has size one, and \(h\in J(U)\) exactly when some row
of \(U\) ends at \(h\). Consequently \(J(U)\subseteq J(U')\) for
\(U\subseteq U'\). The distinct last coordinates in the chosen basis
give
\[
 J(V_{s,j})=\{h:p_h(s)\ge j\},
\]
since the largest last coordinate in a nonzero combination cannot
cancel. Now take two distinct pieces \(s,z\) and levels \(j,l\ge1\).
We have
\[
\begin{aligned}
 |J(V_{s,j})\cap J(V_{z,l})|
    &\ge \dim(V_{s,j}\cap V_{z,l})\\
    &\ge \#\{i:q_i(s)\ge j,\ q_i(z)\ge l\}.
\end{aligned}
\]
The first inequality follows by taking the jumps of the intersection.
For the second, the packet rows counted on the right belong to both
spaces and are independent at \(s\). Summing over \(j,l\) gives
\(\sum_h p_h(s)p_h(z)\ge\sum_i q_i(s)q_i(z)\).
By \eqref{sc:squares} the diagonal terms in \eqref{sc:pairs} cancel.
Using the coefficient \(-\kappa_{sz}\) of an unordered pair gives
\begin{equation}\label{sc:pairwise}
 \mathcal D_\Gamma=\sum_{\{s,z\}}\kappa_{sz}
     \left(\sum_h p_h(s)p_h(z)-\sum_i q_i(s)q_i(z)\right)\ge0 .
\end{equation}
The sum runs over unordered pairs of distinct pieces.

\smallskip
\noindent\emph{The metrics.}
Fix an embedding and one level \(j\) at \(s\). By duality in
\eqref{sc:frame}, the map from the Euclidean space with basis indexed
by \(I\) to the row space sending its \(i\)-th basis vector to
\(t_{i,\iota}\iota(L_i)\) has norm at most one. The volume of any
subset of these images is therefore at most one, by the Gram
determinant formula. Undo the scalings for \(q_i(s)\ge j\) and
change to the new basis of the level. Its volume is at most
\[
       |\iota(D_j(s))|\prod_{i:\,q_i(s)\ge j}t_{i,\iota}^{-1}.
\]
Orthogonally identify the successive quotients with the lines
\(H_h\cap H_{h-1}^{\perp}\) at this embedding. Project the new rows
onto the sum of these lines for \(p_h(s)\ge j\). In order of last
coordinate the projected matrix is triangular, with diagonal
entries of moduli \(|\iota(b_h(s))|\eta_{h,\iota}\).
Projection cannot increase volume. Thus \(V_{\iota}(s,j)\) is
bounded by the displayed expression. Taking logarithms, summing
over \(j\), averaging and integrating proves \(\mathcal H\ge0\).

\smallskip
\noindent\emph{The energies.}
Expanding the quadratic form and using both \(\sum_\ell c_\ell=1\)
and \(\sum_\ell d_{i\ell}=q_i\) gives
\begin{equation}\label{sc:variance}
    \mathcal D=\sum_{i,\ell}c_\ell\,
                    \mathcal W(d_{i\ell}/c_\ell-q_i).
\end{equation}
Positivity on real profiles applies to these signed differences
and to every \(p_h\). Under \(\mathsf A_E\) this positivity follows
from \eqref{eq:weilsum}, proving the final assertion.
\end{proof}

\subsection{A form with equal leaf shares}

For the converse we will use only the following special case.
Take rational packet rows, the standard Hermitian metrics,
\(b_h=1\) on all active blocks, and
\(|\iota(D_j(s))|=1\) at every embedding and level. Let \(m\)
be a power of two with \(m\ge2\) and \(c_\ell=1/m\). Use
\(t_{i,\iota}=1/(\sqrt k\,\|L_i\|_2)\). Then
\[
       \mathcal H=D_{\rm row}
          :=\sum_{i\in I}R_i\log(\sqrt k\,\|L_i\|_2).
\]
The identity \eqref{sc:decomposition} makes \eqref{sc:D}
equivalent for these data to
\begin{equation}\label{sc:standard}
\begin{aligned}
 \sum_h\mathcal W(p_h)
 &\ge -\sum_i\left(m\sum_\ell\mathcal W(d_{i\ell})
                                      -\mathcal W(q_i)\right)\\
 &\quad -\left(\sum_i A_\Gamma(q_i)-\sum_h A_\Gamma(p_h)\right)
              -D_{\rm row}.
\end{aligned}
\end{equation}
This reformulation is algebraic. In using \eqref{sc:standard} to
deduce \(\mathsf A_E\) in Theorem~\ref{thm:packets}, we assume the
comparison for the stated examples and use no sign condition on
the individual energies.

\section{Three packets per cell}\label{sec:packets}

In this section \(E/\Q\) is totally imaginary and Galois. We give a
family of scalar comparisons with a prescribed integer matrix for
each scale. It suffices to change the endpoints of intervals and
one common truncation. The main issue is to keep the cost of the
displaced orders small even near the right end of the harmonic window.

\subsection{The restricted family}

Put \(L=\log 2\). For each integer \(N\ge 1\) set
\begin{equation}\label{pk:parameters}
 \ell_s=\left\lfloor\log_2\big(2^{s/2}(1+sL)\big)\right\rfloor,\qquad
 M_s=4^{\ell_s},\qquad m=M_N,\qquad h_s=m\,2^{-\ell_s}
 \quad(1\le s\le N).
\end{equation}
Thus \(M_s\ge4\), the integers \(h_s\) are powers of two at most \(m\),
and \(h_s^2M_s=m^2\). In particular
\[
 \tfrac14\,2^s(1+sL)^2\le M_s\le 2^s(1+sL)^2,\qquad
 n:=e\sum_{s=1}^N M_s\asymp_E m .
\]
For each \(g\in G\) divide each interval \([2^j,2^{j+1})\),
\(0\le j<N\), into \(M_{N-j}\) equal cells. Order the \(n\) labelled
cells once and for all. For each \(g,j\) choose one subinterval of
\([2^j,2^{j+1})\), possibly empty, and intersect it with the cells
of that label and interval. Denote the labelled intersections by
\(S_i\), \(1\le i\le n\), using intervals closed on the left and open
on the right. Set \(t_i=h_{N-j}\) for a cell in the \(j\)-th interval.

Fix \(X>2^{N+1}\). If \(S_i=\{g_i\}\times[a_i,b_i)\ne\varnothing\),
write \(\delta_i=b_i/a_i-1\) and put, at every label \(g\),
\begin{equation}\label{pk:carry}
 d_i(g,u)=\mathbf 1_{u<X}
 \left(\left\lfloor\frac{u}{a_i}\right\rfloor
      -\left\lfloor\frac{u}{b_i}\right\rfloor
      -\left\lfloor (a_i^{-1}-b_i^{-1})u\right\rfloor\right).
\end{equation}
Put \(d_i=0\) for the empty intersections. Let
\(\alpha_i=\mathbf 1_{S_i}\) and \(\beta_i=d_i-\alpha_i\).
The untruncated expression in parentheses is the carry in adding
\(u/b_i\) and \((a_i^{-1}-b_i^{-1})u\), hence is zero or one.
Since \(0<\delta_i\le M_{N-j}^{-1}\le 1/4\), below \(2a_i\) it is
exactly \(\mathbf 1_{[a_i,b_i)}\). Thus \(\alpha_i,\beta_i\) are
indicators with disjoint supports.

Use the \(3n\) standard row vectors, in the following order,
\[
 u_1,\ldots,u_n,\quad y_1,\ldots,y_n,\quad z_1,\ldots,z_n.
\]
Set \(x_i=u_i+u_n\) for \(i<n\) and \(x_n=u_n\). For each \(i\)
take the three packets
\begin{equation}\label{pk:matrix}
\begin{array}{c|c|c|c}
 &\text{row}&\text{order}&\text{leaf indicators}\\ \hline
 A_i& x_i+z_i &m\alpha_i& m\ \text{copies of }\alpha_i\\
 B_i& z_i     &t_i d_i  & t_i\ \text{copies of }d_i,\quad m-t_i\ \text{zeros}\\
 C_i& y_i+z_i &m\beta_i & m\ \text{copies of }\beta_i
\end{array}
\end{equation}
with all leaf shares \(1/m\). Each coordinate is a scalar block.
Use the standard metrics, the basis \(1\) at every finite place and
zero weights. The matrix in \eqref{pk:matrix} is unimodular. Indeed,
subtracting \(B_i\) from \(A_i,C_i\) gives \(x_i,y_i\), and subtracting
\(x_n\) from \(x_i\) for \(i<n\) recovers the other \(u_i\).
Each row has at most three entries equal to one and all other entries
zero.

The triangularization at a slot is as follows. Where \(\alpha_i=1\),
take \(A_i-B_i\) of order \(t_i\) and \(A_i\) of order \(m\).
Where \(\beta_i=1\), instead take \(C_i-B_i\) of order \(t_i\) and
\(C_i\) of order \(m\). Where \(d_i=0\) take neither pair.
Through level \(t_i\) the change on an active pair has determinant
of absolute value one, and at higher levels the surviving row is
unchanged. At any slot at most one of the \(x_i\) occurs, since the
\(S_i\) are disjoint. Its last nonzero coordinate is always \(u_n\)
with coefficient one. All leading coordinates are distinct and
have coefficient one. The output orders are therefore
\begin{equation}\label{pk:outputs}
 f=\sum_i t_i\alpha_i\ \text{ on }u_n,\qquad
 t_i\beta_i\ \text{ on }y_i,\qquad m d_i\ \text{ on }z_i ,
\end{equation}
with zero on the remaining coordinates.

Let \(\mathsf T_E\) assert that for every \(N\) and every choice of
the subintervals, the standard scalar comparison \eqref{sc:standard}
holds for these data for arbitrarily large common truncations \(X\).

\begin{theorem}\label{thm:packets}
The assertion \(\mathsf T_E\) is equivalent to \(\mathsf A_E\).
It is also equivalent to the same assertion with every
\(X>2^{N+1}\) in place of arbitrarily large \(X\).
\end{theorem}

The implication from \(\mathsf A_E\) for every truncation follows from
Theorems~\ref{thm:weil} and~\ref{thm:scalar}. We prove the converse by
deducing the bounds of Theorem~\ref{thm:harmonic}. We first justify
the limiting argument on the carries. This step uses only classical
facts about the Riemann zeta function.

\subsection{Truncating an ordinary carry}

For real profiles use the polarization
\(2\mathcal W(f,h)=\mathcal W(f+h)-\mathcal W(f)-\mathcal W(h)\).
Write \(\widehat w\) for a function of \(u\) repeated at all labels.

\begin{lemma}\label{pk:null}
Fix \(0<a<b\). Let \(d\) be the untruncated carry of
\eqref{pk:carry} with endpoints \(a,b\), viewed as a function of
\(u\), and put \(d_X=\mathbf1_{u<X}d\). Then
\[
 \lim_{X\to\infty}\mathcal W(\widehat d_X)=0,\qquad
 \lim_{X\to\infty}\mathcal W(\widehat d_X,w)=0
\]
for every fixed real step profile \(w\) of compact support.
\end{lemma}

\begin{proof}
The forms are invariant under simultaneous right translation of
the labels, since the interactions use left multiplication by
complex conjugations, inertia elements and Frobenius lifts. In
the mixed expression we may therefore replace \(w\) by the
repetition of its average over \(G\). Put
\[
 A_0(v)=e^{-1}A_\Gamma(\widehat v),\qquad
 B_0(v)=\int_0^\infty v(u)\frac{du}{u},\qquad
 R_0(v)=\int_0^\infty v(u)\frac{du}{u^2}.
\]
At a common profile the contact at equal frequencies cancels the
different term, since the sum of the inertia weights is the valuation
of the different. Every Frobenius coset acts on a constant vector
as the identity after averaging. Hence
\begin{equation}\label{pk:ordinary}
 \begin{split}
 W_0(v):=e^{-1}\mathcal W(\widehat v)
  ={}& A_0(v)+B_0(v)R_0(v)\\
     &-\sum_{n\ge2}\Lambda(n)\int_0^\infty v(u)v(u/n)\frac{du}{u^2},
 \end{split}
\end{equation}
where \(\Lambda\) is the von Mangoldt function. We polarize \(W_0\)
in the same way as \(\mathcal W\).

\smallskip
\noindent\emph{A smooth test.}
Write \(H_v(s)=\int_0^\infty v(u)u^{-s}\,du/u\). Summing the jumps of
each floor for \(\Re s>1\) gives
\[
 H_d(s)=\frac{\zeta(s)}s
           \bigl(a^{-s}-b^{-s}-(a^{-1}-b^{-1})^s\bigr).
\]
The carry is bounded and vanishes near zero, so the identity extends
to \(\Re s>0\), with a removable singularity at \(1\).
In particular, \(H_{d_X}(\rho)\to0\) at each nontrivial zero
\(\rho=\beta+i\gamma\) of \(\zeta\). Uniformly in \(X\),
\[
 |H_{d_X}(\rho)|\le a^{-\beta}/\beta
                 \ll_a\log(2+|\gamma|).
\]
Here we used the classical region free of zeros and reflection
\cite[Chapters 13 and 15]{Davenport}.

In the normalization of \eqref{pk:ordinary} the ordinary explicit
formula for real compactly supported step functions is
\begin{equation}\label{pk:explicit}
 2W_0(v,w)=\sum_\rho H_v(\rho)H_w(1-\rho),
\end{equation}
counting zeros with multiplicity. To see this without any assumption
on their location, use \eqref{eq:projection} on profiles constant
in the label. Only the trivial representation occurs. Repeat the
contour calculation of Theorem~\ref{thm:weil}, leaving the residues
at their actual positions. For real \(v\) the residue factor at
\(\rho\) is \(H_v(1-\rho)H_v(\rho)\), by the definition of \(H\)
in that proof. The two poles contribute the term canceled by
\(2B_0(v)R_0(v)\). Polarization and the symmetry
\(\rho\mapsto1-\rho\) give \eqref{pk:explicit}. This also explains
why the principal character calculation of \cite[Lemma 9.9]{ASH}
works here over the original field.
For the auxiliary smooth tests below, define the pairing by
\eqref{pk:explicit}. On any fixed compact subinterval of \((0,\infty)\)
this pairing respects almost everywhere convergence with uniformly
bounded suprema and total variations. Indeed integration by parts
gives \(H_v(\rho)=O((1+|\gamma|)^{-1})\) uniformly under these
bounds, and there are \(O(\log(2+|t|))\) zeros with ordinates in
\([t,t+1]\). Thus the zero sum is absolutely convergent and we may
pass to the limit term by term.
For \(w\) smooth with compact support the decay of \(H_w(1-\rho)\)
is faster than any power of \(1+|\gamma|\), uniformly in \(0<\beta<1\).
Dominated convergence in \eqref{pk:explicit} gives
\begin{equation}\label{pk:smooth}
                  W_0(d_X,w)\longrightarrow0.
\end{equation}

\smallskip
\noindent\emph{Separated supports.}
Let \(a_0>0\) be fixed and \(Y>X>\max(2,a_0)\). Suppose that \(w\)
is a smooth or step function supported on \([a_0,X)\), with absolute
value and total variation on each interval of length one bounded
by a fixed constant \(C_*\).
Take a step function \(h\) supported on \([X,Y)\) with \(|h|\le1\).
We claim, uniformly in \(w,h,Y\), that for some \(c>0\),
\begin{equation}\label{pk:sep}
      |W_0(h,w)|\ll_{a_0,C_*}\exp(-c\sqrt{\log X}).
\end{equation}
First take \(w\) to be a step function. We use
\eqref{pk:ordinary} with the kernels in
\cite[\S\S5.1, 8.1]{ASH}. At \(u>v\) the two kernels in the mixed
archimedean term contribute
\(-\tfrac12((u-v)^{-1}+(u+v)^{-1})=-u/(u^2-v^2)\)
against \(du/u\) and \(dv/v\). The part \(R_0(h)B_0(w)\)
adds \(1/u\) to this kernel. In the prime sum only \(h(u)w(u/n)\)
can occur. Consequently
\begin{equation}\label{pk:tailformula}
\begin{aligned}
 2W_0(h,w)=\int_X^Y h(u)\bigg(&R_0(w)
     -\frac1u\sum_{n\ge2}\Lambda(n)w(u/n)\\
     &-\int_0^X w(v)\frac{v^2}{u(u^2-v^2)}\frac{dv}{v}\bigg)\frac{du}{u}.
\end{aligned}
\end{equation}
For smooth \(w\), approximate on \([a_0,X)\) by step functions
converging uniformly with bounded total variations. At fixed \(X,Y\)
the sum is finite and the kernel is integrable even across the
common endpoint, as the following bound shows. Thus both sides of
\eqref{pk:tailformula} pass to the limit by the preceding continuity
of the zero sum and dominated convergence.
The last term in absolute value contributes at most
\[
 C_*\int_X^\infty\frac{-\log(1-X^2/u^2)}{2u^2}\,du\ll C_*/X .
\]
For the other two terms, put \(Z=\exp(\eta\sqrt{\log u})\), with
\(\eta>0\) small. Use
\[
 \sum_{n\le x}\Lambda(n)
   =x+O\bigl(x\exp(-c_0\sqrt{\log x})\bigr)
\]
for some \(c_0>0\) by the classical prime number theorem
\cite[Chapter 18]{Davenport}. The parts with \(v>Z\) in \(R_0(w)\)
and \(n<u/Z\) in the sum divided by \(u\) are \(O(C_*/Z)\).
On \([u/Z,u/a_0]\) the variation of \(w(u/x)\) is
\(O(C_*(1+Z))\). Partial summation thus replaces the remaining
sum divided by \(u\) by
\[
     \frac1u\int_{u/Z}^{u/a_0}w(u/x)\,dx
            =\int_{a_0}^Z w(v)\,\frac{dv}{v^2}
\]
with error \(O_{a_0,C_*}((1+Z)\exp(-c_0\sqrt{\log u}/2))\)
for large \(u\). The functions are extended by zero outside their
supports. Take \(\eta<c_0/4\) and integrate against \(du/u\).
Decreasing \(c\) to absorb the factor \(1+\sqrt{\log X}\) proves
\eqref{pk:sep}.

\smallskip
\noindent\emph{Passing to step functions and to the diagonal.}
For a fixed compactly supported step function \(w\), choose smooth
approximations \(w_j\) converging almost everywhere, on a common
compact subinterval of \((0,\infty)\), with bounded suprema and
uniformly bounded total variations. One can use convolution after
extension by zero. Take \(X\) larger than the upper endpoint of
this subinterval. Apply \eqref{pk:sep} with \(h=d_Y-d_X\) and \(w_j\)
and let \(Y\) tend to infinity. By \eqref{pk:smooth},
\[
        |W_0(d_X,w_j)|\ll_w\exp(-c\sqrt{\log X})
\]
uniformly in \(j\). At fixed \(X\), the transforms of \(d_X,w_j\)
on the critical strip are both \(O_{X,w,a,b}((1+|\gamma|)^{-1})\).
Dominated convergence in \eqref{pk:explicit} therefore gives the
same bound with \(w\). This proves the mixed assertion.

Finally \(d_X\) has total variation bounded on every interval of
length one independently of \(X\), by counting the jumps of the
three floors and the single cutoff. Use \eqref{pk:sep} again with
\(w=d_X\), \(h=d_Y-d_X\). For fixed \(X\) we have just proved
\(W_0(d_Y,d_X)\to0\) as \(Y\to\infty\). It follows that
\(|W_0(d_X)|\ll_{a,b}\exp(-c\sqrt{\log X})\), which proves the lemma.
\end{proof}

\subsection{The contribution of each cell}

Put \(\mathcal U=A_\Gamma-\mathcal W\). In the following sums over
cells omit the empty intersections. Assuming \(\mathsf T_E\), we claim
\begin{equation}\label{pk:cells}
 \mathcal U(f)\le C_E\sum_i
       \bigl(m^2\delta_i^2+t_i^2\delta_i+
                         m\log(3n)\delta_i\bigr)
                 \frac{1+\log(1/\delta_i)}{a_i}.
\end{equation}
In particular there is no dependence on the common truncation in
this bound.

First, for each \(d_i\) at a single label,
\begin{equation}\label{pk:mass}
 \int_0^\infty d_i(g,u)\frac{du}{u^2}
      \ll\frac{\delta_i(1+\log(1/\delta_i))}{a_i}.
\end{equation}
Indeed, below \(Y_i=(a_i^{-1}-b_i^{-1})^{-1}\) the last floor in
\eqref{pk:carry} vanishes, so the support lies in the union of
\([ka_i,kb_i)\) for \(1\le k\le 1+1/\delta_i\). Each interval
has mass at most \(\delta_i/(ka_i)\), and the remaining tail has
mass at most \(1/Y_i\le\delta_i/a_i\).

Write \(A=A_\Gamma\) and
\(I_i=A(\alpha_i)+A(\beta_i)-A(d_i)\). Since the two supports
are disjoint, \(I_i\) comes entirely from the two pair kernels.
On the same label as \(\alpha_i\), the support of \(\beta_i\)
has \(u'\ge2a_i\). Thus for \(a_i\le u<b_i\) one has
\(|u'-u|^{-1}\le4/u'\). At each embedding the one conjugate
label contributes with kernel \(1/(u+u')\le1/u'\).
Both kernels are integrated against \(du/u\) and \(du'/u'\).
By \eqref{pk:mass},
\begin{equation}\label{pk:interaction}
 0\le I_i\ll \log(b_i/a_i)
        \int_0^\infty d_i(g,u')\frac{du'}{(u')^2}
       \ll\frac{\delta_i^2(1+\log(1/\delta_i))}{a_i}.
\end{equation}
The profile \(\alpha_i\) has no finite contact. It has a single
label and the ratio of its endpoints is less than two. Also it
has no reflected pair, since \(E\) is totally imaginary. In
reciprocal coordinates the length is \(l=a_i^{-1}-b_i^{-1}\).
With \(\phi(x)=x\log x\), the single interval formula gives
\[
  2A(\alpha_i)=\phi(a_i^{-1})-\phi(b_i^{-1})-\phi(l)
                             -(\gamma_{\rm Eu}+\log(2\pi))l ,
\]
where \(\gamma_{\rm Eu}\) is Euler's constant. Factoring out \(1/a_i\)
cancels all terms containing \(\log a_i\), giving
\begin{equation}\label{pk:single}
 |A(\alpha_i)|+|\mathcal W(\alpha_i)|
          \ll_E\frac{\delta_i(1+\log(1/\delta_i))}{a_i}.
\end{equation}

Apply \eqref{sc:standard} to the rows \eqref{pk:matrix} with output
\eqref{pk:outputs}. The dispersion comes only from the \(B_i\)
and is \(\sum_i t_i(m-t_i)\mathcal W(d_i)\). The archimedean
difference is exactly
\[
 \sum_{\rm in} A(q)-\sum_{\rm out}A(p)
    =\sum_i\bigl((m^2-t_i^2)I_i+t_i^2 A(\alpha_i)\bigr)-A(f).
\]
Each row has norm at most \(\sqrt3\), and the sum of \(R(q)\) over
the inputs equals \(\sum_i(m+t_i)R(d_i)\). Hence
\[
     D_{\rm row}\le\log(\sqrt{9n})\sum_i(m+t_i)R(d_i).
\]
For this fixed \(N\) and the chosen intervals let \(X\) tend to
infinity through the allowed truncations. Lemma~\ref{pk:null}
gives \(\mathcal W(d_i)\to0\) and
\(\mathcal W(\beta_i)\to\mathcal W(\alpha_i)\).
Thus the output on \(z_i\) and the dispersion contribute zero in
the limit, while the output on \(y_i\) contributes
\(t_i^2\mathcal W(\alpha_i)\). Moving \(A(f)\) to the other side
and using \eqref{pk:mass}--\eqref{pk:single} gives \eqref{pk:cells}.
This argument takes a limit for finitely many fixed cells, with
\(m\) fixed as well.

\subsection{Sampling the harmonic window}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:packets}]
Fix \(T>0\), take \(N=\lceil T/L\rceil\), and use the window
\(w_T\) of Section~\ref{sec:harmonic}. Write
\[
 F_g(y)=w_T(y)(B+V_g(y)).
\]
Here \(V_g=0\) and \(B=1\), or for a nontrivial irreducible character
\(\chi\) of degree \(r\) and \(\omega\in\R\) we take
\(B=2r(1+|\omega|)\) and either of
\[
 V_g(y)=\Re\bigl(\chi(g)\exp(-i\omega y)\bigr),\qquad
 V_g(y)=\Im\bigl(\chi(g)\exp(-i\omega y)\bigr).
\]
On \(J_j=[jL,\min((j+1)L,T))\) the function
\(\exp(y/2)F_g(y)\) is nonnegative and increasing. Indeed
\(0<B+V_g\le 3B/2\) and
\((B+V_g)/2+V'_g\ge0\), by \(|\chi(g)|\le r\).

For \(s=N-j\) put
\[
 H_j=8B\,2^{N/2-\ell_s},\qquad
 \lambda=\frac{m}{8B\,2^{N/2}} .
\]
Then \(\lambda H_j=h_s\), and
\[
 \frac{8B\,2^{j/2}}{1+sL}\le H_j
            <\frac{16B\,2^{j/2}}{1+sL}.
\]
For \(y\in J_j\) we have \(1+sL\le(1+2L)(1+T-y)\).
Since \(3\sqrt2(1+2L)/2<8\), it follows that
\(\exp(y/2)F_g(y)\le H_j\).

Choose independent uniform variables \(U_j\) on \([0,1]\), using the
same \(U_j\) at all labels in the \(j\)-th band. For label \(g\)
use the interval consisting of \(u=\exp y\), \(y\in J_j\), where
\[
                 U_j H_j\le\exp(y/2)F_g(y).
\]
Monotonicity ensures this is an allowed choice. Form \(f\) as in
\eqref{pk:outputs} and put \(F^*_g(y)=\exp(-y/2)f_g(\exp y)/\lambda\).
Then
\begin{equation}\label{pk:random}
  \mathbb E F^*=F,\qquad
  |F_g^*(y)|\le\frac{16B}{1+sL}\quad (y\in J_j).
\end{equation}

On each band at each label,
\(\delta_i\le M_s^{-1}\) and \(\sum_i\delta_i\le1\), since
\(a_i\ge 2^j\) and the selected lengths sum to at most \(2^j\).
Consequently \(m^2\delta_i^2\le h_s^2\delta_i\), and concavity gives
\[
 \sum_i\delta_i(1+\log(1/\delta_i))\le1+\log M_s\ll 1+s .
\]
For the latter estimate extend the summand by zero at zero and
apply Jensen's inequality to all \(M_s\) cells, using monotonicity
on \([0,1]\). Divide \eqref{pk:cells} by \(e\lambda^2\).
Since \(h_s/\lambda=H_j\), this gives, for every realization,
\begin{equation}\label{pk:bound}
\begin{aligned}
 \frac{\mathcal U(f)}{e\lambda^2}
 &\le C_{E,B}\left(
   \sum_{s=1}^N\frac{1+s}{(1+sL)^2}
    +\frac{2^N\log(3n)}{m}
         \sum_{j=0}^{N-1}\frac{1+N-j}{2^j}\right)\\
 &\le C'_{E,B}\log(2+T).
\end{aligned}
\end{equation}
In fact the second term in parentheses is bounded, since
\(m\asymp 2^N(1+N)^2\) and \(n\asymp_E m\).

By \eqref{eq:finite}, applied with the logarithmic profile
\(\lambda F^*\), one has
\[
 \mathcal P(F^*)-\mathcal J(F^*)
 \le\frac{\mathcal U(f)}{e\lambda^2}
       +D_E\int_{\R}\frac1e\sum_{g\in G}|F_g^*(y)|^2\,dy .
\]
Indeed the contact at equal frequencies has absolute value at most
\(D_E R(f^2)/2\), and \(B(f)R(f)/e^2=\lambda^2\mathcal J(F^*)\).
The remaining integral is \(O_B(1)\) by \eqref{pk:random}.

Each displacement \(k\log p\) in \(\mathcal P\) is at least \(L\),
so the two arguments always lie in distinct bands when their
product is nonzero. Independence and \eqref{pk:random} thus give
\(\mathbb E\mathcal P(F^*)=\mathcal P(F)\), including at ramified
primes. The same factorization holds in \(\mathcal J\) for pairs
of distinct bands. Within one band its kernel \(\exp((y-y')/2)\)
is at most \(\sqrt2\), hence
\[
   |\mathbb E\mathcal J(F^*)-\mathcal J(F)|
       \ll_B\sum_{s=1}^N(1+sL)^{-2}\ll_B1 .
\]
All operations involve finitely many prime powers for fixed \(T\).
Taking expectations in the preceding bounds yields
\begin{equation}\label{pk:harmonic}
       \mathcal P(F)-\mathcal J(F)\le C''_{E,B}\log(2+T).
\end{equation}
Theorem~\ref{thm:harmonic} gives \(\mathsf A_E\).
\end{proof}

\section{A fixed matrix when the field contains a primitive cube root of unity}
\label{sec:fixedmatrix}

Suppose \(\zeta_3\in E\), with \(\zeta_3\) of order three. Write
\(g\zeta_3=\zeta_3^{\eta(g)}\), taking \(\eta(g)\in\{1,2\}\).
Every conjugacy class \(K_i\) of \(G\) is contained in one of the
two fibers of \(\eta\), which we call sides. Every complex conjugation
interchanges the sides. Let \(k\) be the number of classes.

In the ordered standard row basis
\[
 u_1,\ldots,u_k,\quad v_1,\ldots,v_k,\quad z_1,\ldots,z_k
\]
put \(x_i=u_i+u_k,\ y_i=v_i+v_k\) for \(i<k\), and
\(x_k=u_k,\ y_k=v_k\). The \(3k\) packet rows are
\begin{equation}\label{fm:matrix}
        A_i=x_i+z_i,\qquad B_i=z_i,\qquad C_i=y_i+z_i
                       \qquad(1\le i\le k).
\end{equation}
The matrix is unimodular, by subtracting \(B_i\) from \(A_i,C_i\)
and then clearing the two common coordinates. Each row contains
at most three ones and otherwise zeros.

\begin{theorem}\label{thm:fixedmatrix}
For \(E\) containing \(\zeta_3\), the assertion \(\mathsf A_E\) is
equivalent to the scalar comparison \eqref{sc:D} for the single
matrix \eqref{fm:matrix}, with standard metrics and
\(t_{j,\iota}=1/(\sqrt{3k}\,\|L_j\|_2)\) for the packet rows \(L_j\).
For this matrix require the comparison for every finite common list
of dyadic shares and every admissible choice of markings and
triangularization with leading coefficients one and determinants
\(\pm1\) at every positive level. In particular the number of leaves
may vary and the shares may be unequal.
\end{theorem}

For instance, take \(E=\Q(\sqrt[3]{2},\zeta_3)\). The cubic
\(X^3-2\) is Eisenstein at \(2\) and has discriminant \(-108\),
so its splitting field has group \(S_3\). There are three conjugacy
classes. Thus one \(9\times9\) matrix suffices for the trivial,
sign and standard representations together. The interval data and
orders still range over a family of tests.

One direction follows from Theorem~\ref{thm:scalar}. To prove the
other, we construct two output coordinates of opposite signs modulo
profiles of vanishing energy. This lets us keep the number of rows
fixed. We use the polarization of Section~\ref{sec:packets} throughout.

\subsection{Extending an interval on one side}

For \(U,V>0,\ c\in\Z\), put \(\theta_h=\{ch/3\}\), the fractional
part, and define the binary carry
\[
 d_h(u)=\lfloor(U+V)u+\theta_h\rfloor
             -\lfloor Uu+\theta_h\rfloor-\lfloor Vu\rfloor ,
               \qquad h=\eta(g).
\]
For \(d^{[X]}=\mathbf1_{u<X}d\) and any second such carry \(d'\),
as \(X\to\infty\) one has
\begin{equation}\label{fm:null}
 \mathcal W(d^{[X]},(d')^{[X]})\longrightarrow0,\qquad
 \mathcal W(d^{[X]},w)\longrightarrow0
\end{equation}
for each fixed step profile \(w\) of compact support. To verify the
field hypothesis in \cite[Lemma~9.6]{ASH}, first use that lemma
over \(\Q(i,\zeta_3)\) with initial field \(\Q(i)\) and auxiliary
prime \(3\), unramified in \(\Q(i)\). On the present field, average
\(w\) over right translations by \(\ker\eta\). This preserves the
pairing by right invariance and makes both arguments functions of
the two sides. For these arguments the form \(\mathcal W/e\)
is the same in both fields. Indeed in \eqref{eq:projection} only the
trivial and quadratic characters of the quotient occur, their
coefficients use the uniform measure on the two sides, and their
Artin functions are \(\zeta\) and the function of the character
modulo \(3\) in either field. The term \(B R/e^2\) also agrees.
This proves \eqref{fm:null} without a hypothesis on the zeros.

\begin{lemma}\label{fm:extension}
Fix a side \(\eta_0\) and rational \(0<a<b\). For every sufficiently
large integer \(Y\) there is a nonnegative integral function \(D\)
on the two sides, a finite integral linear combination of carries
with possibly negative coefficients, such that
\[
 D_h(u)=\mathbf1_{h=\eta_0}\mathbf1_{[a,b)}(u)
                 \quad(0<u<Ya/2),\qquad
 \max_h\int_{Ya/2}^\infty D_h(u)\frac{du}{u^2}=o(1)
                      \quad(Y\to\infty).
\]
\end{lemma}

\begin{proof}
We need the estimates
\begin{equation}\label{fm:mu}
 \sum_{\substack{n\le Y\\ n\equiv j\bmod 3}}\mu(n)=o(Y)
       \quad(j=1,2),\qquad
 \sum_{\substack{n\le Y\\3\nmid n}}\frac{\mu(n)}n=o(1),
\end{equation}
where \(\mu\) is the M\"obius function. For a character \(\chi\)
modulo \(3\), put \(a_\chi(n)=\mu(n)\chi(n)\).
For the principal character \(\chi_0\),
\[
 \sum_{n\le Y}a_{\chi_0}(n)\lfloor Y/n\rfloor
      =\lfloor\log_3Y\rfloor+1 ,
\]
by summing first over the divisors prime to \(3\) of each integer.
In particular \(\sum_{n\le Y}a_{\chi_0}(n)/n=O(1)\).
Logarithmic differentiation of \(1/L(s,\chi)\) gives
\[
 \sum_{n\le Y}a_\chi(n)\log n
      =-\sum_{m\le Y}a_\chi(m)\sum_{d\le Y/m}\chi(d)\Lambda(d).
\]
The inner sum at \(x=Y/m\) is
\(\mathbf1_{\chi=\chi_0}x+o(x)\) by the prime number theorem in
progressions \cite[Chapters 18 and 20]{Davenport}. The main term
contributes \(O(Y)\), and the errors sum to \(o(Y\log Y)\) by
splitting at a fixed large value of \(x\). Replacing \(\log n\)
by \(\log Y\) costs \(O(Y)\). This proves the first part of
\eqref{fm:mu} by character orthogonality. In the floor identity the
fractional parts contribute \(o(Y)\), since \(n\le\delta Y\) costs
at most \(\delta Y\) and \(\{Y/n\}\) has variation bounded in terms
of \(\delta\) on the remaining range. Partial summation followed by
\(\delta\downarrow0\) proves the second part.

Let \(j(n,h)\in\{1,2\}\) represent \(h/(n\eta_0)\bmod3\) when
\(3\nmid n\), and set \(\theta_{n,h}=1-j(n,h)/3\). Define
\[
 S_h(u)=\sum_{\substack{n\le Y\\3\nmid n}}\mu(n)
 \left(\left\lfloor\frac{u}{3na}+\theta_{n,h}\right\rfloor
      -\left\lfloor\frac{u}{3nb}+\theta_{n,h}\right\rfloor\right).
\]
The first floor counts positive \(m\equiv j(n,h)\bmod3\) with
\(mna\le u\). For \(u<Ya\), grouping by \(l=mn\) includes every
divisor of \(l\), with \(l\equiv h/\eta_0\bmod3\).
Since \(\sum_{n\mid l}\mu(n)=\mathbf1_{l=1}\), the two floors
give the required indicator on this range.

The common slope
\[
 s_Y=\tfrac13(a^{-1}-b^{-1})
                    \sum_{\substack{n\le Y\\3\nmid n}}\mu(n)/n
\]
is \(o(1)\). When it is nonzero put \(P=\lceil Ya|s_Y|\rceil\)
and subtract \(\operatorname{sgn}(s_Y)P\lfloor |s_Y|u/P\rfloor\)
from \(S_h\), leaving it unchanged otherwise. Denote the result by
\(\Delta_h\). The correction vanishes below \(Ya\). Each shifted
difference is a carry plus an ordinary floor, since
\(\theta_{n,h}=\{c_n h/3\}\) for a suitable integer \(c_n\).
The ordinary floors have total signed slope zero. Repeatedly
combining two floors into the floor of the sum minus a carry, on
each side of the signed expression, cancels the final two floors.
Thus \(\Delta\) is an integral linear combination of carries.

The zero slope gives \(|\Delta_h|\ll Y\) everywhere. For each fixed
\(L_1>1\) we also have
\[
           \sup_{Ya\le u\le L_1Ya}|\Delta_h(u)|=o_{L_1}(Y).
\]
Indeed for \(n\le\delta Y\) replace the two floors by their linear
terms, at cost \(O(\delta Y)\). The resulting sum is
\(o_{L_1,\delta}(Y)\) by \eqref{fm:mu}. On each residue class for
\(n>\delta Y\) the floors are monotone and bounded in terms of
\(L_1,\delta\), so partial summation gives the same bound.
The correction is \(o_{L_1}(Y)\). Let \(\delta\downarrow0\).

Choose a common multiple \(Q_0>2Ya\) of the denominators of all
slopes. Then \(\Delta\) is periodic of period \(Q_0\). On
\(I_j=[Q_0/2^{j+1},Q_0/2^j)\), \(j\ge0\), let
\(m_j=\sup_{h\in\{1,2\},\,u\in I_j}(-\Delta_h(u))_+\). Set
\[
 D_h(u)=\Delta_h(u)+\sum_{j\ge0}m_j
      \bigl(\lfloor2^{j+1}u/Q_0\rfloor-2\lfloor2^ju/Q_0\rfloor\bigr).
\]
The added carries are periodic of period \(Q_0\), equal one on
\(I_j\) and vanish below it. Only \(Q_0/2^j>Ya\) can contribute.
This finite sum gives nonnegativity on the entire period and
preserves the required values below \(Ya/2\). The integral of
\(|\Delta_h|\) above \(Ya/2\) is \(o_{L_1}(1)+O(1/L_1)\) against
\(du/u^2\). Each added carry has integral at most \(2^{j+1}/Q_0\).
For \(Ya<Q_0/2^j\le L_1Ya\) use \(m_j=o_{L_1}(Y)\), and above that
range use \(m_j=O(Y)\). The two geometric sums give the same
\(o_{L_1}(1)+O(1/L_1)\) bound. Letting \(L_1\to\infty\) proves
the lemma.
\end{proof}

\subsection{Combining two families of leading rows}

For \(1\le\xi\le3\) let
\[
 r_\xi(u)=\lfloor\xi u\rfloor-2\lfloor\xi u/2\rfloor .
\]
Choose pairwise disjoint finite unions \(J_i\) of bounded intervals
in \(\{u:r_\xi(u)=1\}\). For \(a_i\) a nonnegative step function on
\(J_i\), extended by zero elsewhere, put
\[
 \begin{aligned}
 S_i(g,u)&=\mathbf1_{K_i}(g)\mathbf1_{J_i}(u),&
 f_i(g,u)&=a_i(u) S_i(g,u),\\
 v_i^*(g,u)&=a_i(u)
       \big(\mathbf1_{\eta(g)=\eta(K_i)}-\mathbf1_{K_i}(g)\big),&
 f&=\sum_i f_i,\qquad v^*=\sum_i v_i^* .
 \end{aligned}
\]
Write \(A=A_\Gamma\) and
\(\mathcal B(w_1,\ldots,w_k)=\sum_i A(w_i)-A(\sum_i w_i)\).

\begin{proposition}\label{fm:two}
The restricted comparison of Theorem~\ref{thm:fixedmatrix} implies
\begin{equation}\label{fm:twoineq}
 2\mathcal W(f)\ge
   -\mathcal B(f_1,\ldots,f_k)-\mathcal B(v_1^*,\ldots,v_k^*).
\end{equation}
\end{proposition}

\begin{proof}
Assume first that all interval endpoints and breakpoints are
rational and all \(a_i\) are integral with \(0\le a_i\le Z=2^q-1\)
for an integer \(q\ge1\). For disjoint nonnegative profiles put
\(I(a,b)=A(a)+A(b)-A(a+b)\). By the pair kernels in
Section~\ref{sec:explicit}, \(I(a,b)\ge0\), and
\begin{equation}\label{fm:gap}
 I(a,b)\ll B(a)R(b)
 \quad\text{if every frequency in \(b\) exceeds twice every one in \(a\)}.
\end{equation}
In fact both kernels in the original variables \(u,u'\) are then
at most \(2/u'\) against \(du/u\) and \(du'/u'\).

\smallskip
\noindent\emph{Choosing the extensions.}
Apply Lemma~\ref{fm:extension} on side \(\eta(K_i)\) to each
interval of constancy in \(J_i\), including those of value zero.
Sum the extensions with coefficients \(1\) and \(a_i\), respectively,
and truncate every carry of this class at the same \(X_i\).
Call the results \(D_i,P_i\). Then \(0\le P_i\le ZD_i\). Until the
start of their tails they equal
\[
 D_i=\mathbf1_{\eta(g)=\eta(K_i)}\mathbf1_{J_i}(u),\qquad
 P_i=f_i+v_i^* .
\]
For empty \(J_i\) take both functions zero. The start of each tail
may be arbitrarily large, and \(R\) of the tail of \(D_i\) may be
arbitrarily small, uniformly in the later cutoff \(X_i\).

Fix an error tolerance. Process classes successively. For each new
class start its tails above twice all original frequencies and twice
all preceding cutoffs. Then take \(X_i\) above the start of the tails
and all the original frequencies. The frequency supports of the \(D_i\)
are disjoint. Put \(R_i^*=P_i-f_i\). On the original frequencies
\(R_i^*=v_i^*\), and elsewhere \(0\le R_i^*\le ZD_i\). We can make
both
\begin{equation}\label{fm:tails}
 Z^2\sum_i I(S_i,D_i-S_i),\qquad
 \left|\mathcal B(R_1^*,\ldots,R_k^*)-
              \mathcal B(v_1^*,\ldots,v_k^*)\right|
\end{equation}
arbitrarily small. In the first expression the original part of
\(D_i-S_i\) lies on other labels of the same side as \(K_i\). No
pair kernel connects these to \(S_i\). The second expression involves
only pairs from distinct classes with at least one factor in a tail.
For each new tail all original parts and all earlier truncated tails
have fixed finite \(B\)-mass. Hence \eqref{fm:gap} bounds every new
interaction by a fixed constant times the \(R\)-mass of this tail.
This choice precedes the choice of \(X_i\).

\smallskip
\noindent\emph{Orders and a common shift.}
Temporarily give the three rows of index \(i\) the respective orders
\[
                   Z S_i,\qquad P_i,\qquad Z(D_i-S_i).
\]
On \(S_i\) take \(A_i-B_i=x_i\) of order \(f_i\) and \(A_i\) of
order \(ZD_i\). Where \(D_i-S_i>0\) use \(C_i-B_i=y_i\) of order
\(P_i\) and \(C_i\) of order \(ZD_i\). Omit zero orders.
At any slot at most one index is active. The last coordinates of
\(x_i,y_i\) are \(u_k,v_k\), respectively, so the only possible
nonzero output orders are
\begin{equation}\label{fm:outputs}
     f\ \text{on }u_k,\qquad
     \sum_i R_i^*=\sum_i P_i-f\ \text{on }v_k,\qquad
     ZD_i\ \text{on }z_i .
\end{equation}
At levels where both rows are present the change is unimodular.
At higher levels the row of larger order is unchanged.

A common nonnegative integral step profile \(T_0\) may be added to
all input and output orders. Keep the chosen rows, raising their
orders by \(T_0\), and insert the standard row of each unused leading
coordinate at order \(T_0\). The lowest \(T_0\) levels now use all
inputs and all outputs. Their determinants have absolute value one
since the input matrix is unimodular and the output basis is triangular
with diagonal one. Higher levels are the former ones. All these
assertions also hold when we multiply every order by an integer \(b\).

Before multiplication the difference \(\mathcal D_\Gamma\) in
\eqref{sc:pairs} is unchanged by the shift, by equality of the total
input and output profiles. With separate outputs \(f_i,R_i^*\) the
difference for index \(i\) would be
\[
 Z^2 I(S_i,D_i-S_i)-I(f_i,R_i^*)\le Z^2 I(S_i,D_i-S_i).
\]
Indeed \(P_i=f_i+R_i^*\) with disjoint supports. The two common
outputs in \eqref{fm:outputs} add exactly the two terms
\(\mathcal B(f_1,\ldots,f_k)\) and \(\mathcal B(R_1^*,\ldots,R_k^*)\).
Thus \eqref{fm:tails} controls the total from above.

\smallskip
\noindent\emph{Common dyadic shares.}
Let \(r_i=\mathbf1_{u<X_i}r_\xi\), repeated at all labels.
Both \(S_i\) and \(r_i-S_i\) are indicators. Write
\[
 Z(D_i-S_i)=Z(r_i-S_i)+Z(D_i-r_i).
\]
The remaining terms \(P_i\) and \(Z(D_i-r_i)\) are signed sums
of carries of class \(i\). For each carry of this class let its
multiplicity in \(T_i\) be the largest negative part of its
coefficients among all packet rows. Take \(T_0=\sum_i T_i\).
This makes all carry coefficients nonnegative in all packets.
We keep the classes of the summands separate even when two carries
have identical parameters.

Fix an integer \(p\ge0\) with \(2^p\ge k\). For class \(i\), choose
an integer \(t_i\ge0\)
so that \(2^{t_i}\) bounds the number of its carry summands with
multiplicity in any shifted packet, excluding the two distinguished
indicators. The signed expressions and hence \(t_i\) can be fixed
before choosing \(X_i\). Let \(b\) be a power of two. Use the
following shares, common to all \(3k\) packets, to realize \(b\)
times the shifted orders.
\begin{itemize}
\item Use \(bZ\) leaves of share \(1/(b(Z+1))\), each marked by
\(S_i,0,r_i-S_i\) on \(A_i,B_i,C_i\), respectively.
\item Split the remaining share \(1/(Z+1)\) into \(2^p\) equal
groups. Assign one group to each class and use a single zero leaf
in each unused group. Divide group \(i\) into \(b\,2^{t_i}\)
equal leaves. Insert \(b\) copies of each of its carry summands
in the corresponding packet and fill unused positions with zeros.
\end{itemize}
All shares are powers of \(1/2\), strictly less than one, and sum
to one.

Divide the comparison in the form \eqref{sc:decomposition} by
\(b^2\). By \eqref{sc:leaf}, the coefficient of each original carry
summand in the leaf sum of group \(i\) is
\((Z+1)2^{p+t_i}\). The coefficient of a repeated distinguished
indicator is \(Z(Z+1)\). If terms involving carries in the polarized
energies are omitted, the two distinguished indicators reduce to
\(S_i,-S_i\), and the three shifted packet orders before scaling
reduce to \(ZS_i,0,-ZS_i\). The dispersion divided by \(b^2\)
therefore reduces to \(2Z\sum_i\mathcal W(S_i)\). The output
orders in \eqref{fm:outputs} reduce to \(f,-f,0\), so the normalized
sum of output energies reduces to \(2\mathcal W(f)\).

To justify these omissions, choose \(X_i\) at its turn in the
successive construction above, after fixing \(t_i\). In the
normalized quadratic expressions, the coefficients of terms involving
only the original tests and carries of classes through \(i\) cannot
change when later classes are added. Indeed each later \(T_j\)
only adds summands of its own class to every packet and every
output, and the shares of the earlier groups are fixed. The number
of packets and outputs is fixed as well. Apply \eqref{fm:null} at
\(X_i\) to pairs of carries of this class and to each carry paired
with an original test or an earlier truncated carry. The latter are
fixed step profiles. There are finitely many terms at this stage, so
their total error can be made less than the tolerance divided by
\(k\). Pairs involving a later class are handled at its turn.
Finally, for these finite choices, \(\mathcal H=O(b)\) by
\eqref{sc:metric}, since the matrix is fixed and only the orders
are multiplied by \(b\).

Let \(b\) tend to infinity and then let the tolerance tend to zero.
The comparison yields \eqref{fm:twoineq} with the additional term
\(-2Z\sum_i\mathcal W(S_i)\) on the right. For arbitrary nonnegative
values choose \(H\ge\max(1,\max_i\|a_i\|_\infty)\) and replace
\(a_i\) by \(\lfloor Za_i/H\rfloor\). Multiply the inequality by
\((H/Z)^2\) and let \(q\to\infty\). All core pieces are fixed, so
the additional term vanishes and \eqref{fm:twoineq} follows by
quadraticity and continuity. Finally approximate the intervals of
constancy from within by rational intervals. This preserves disjointness
and the restriction \(r_\xi=1\). The archimedean integrals are
continuous in the endpoints by the primitive \(x\log x\) with value
zero at zero, and the fixed compact frequency range involves only
finitely many prime powers. This proves the proposition.
\end{proof}

\subsection{Sampling on the support of one carry}

\begin{proof}[Proof of the converse in Theorem~\ref{thm:fixedmatrix}]
Use a weight large at the left end of the window,
\[
     w(y)=\frac{\mathbf1_{[0,T)}(y)}{4+y},\qquad
     F_g(y)=w(y)(B+V_g(y)),
\]
taking \(w=0\) off the interval. For the constant signal take
\(B=1,\ V_g=0\). For the other two signals take the real or imaginary
part of \(\chi(g)\exp(-i\omega y)\) as \(V_g\), with the same
\(\chi,r,\omega\) as in \eqref{hw:signals}, and now
\(B=4r(1+|\omega|)\). On the interval \(\exp(y/2)F_g(y)\) increases
since \(1/2-1/(4+y)\ge1/4\) and \(|V'_g|\le r|\omega|\).
It is constant on each conjugacy class at a given \(y\).

Choose one uniform \(\xi\in[1,3]\) and write
\(m(u)=\mathbb E_\xi r_\xi(u)\). For \(u\ge v\ge1\),
\begin{equation}\label{fm:cov}
 m(u)=\frac1{2u}\int_u^{3u}r_1(t)\,dt\ge\frac14,\qquad
 |\operatorname{Cov}_\xi(r_\xi(u),r_\xi(v))|\ll v/u .
\end{equation}
Indeed the integration interval contains \(\lfloor u\rfloor\)
periods of length two. The integral of \(r_\xi(u)-1/2\) over
any subinterval of \([1,3]\) in \(\xi\) is \(O(1/u)\).
Multiply by \(r_\xi(v)-m(v)\) and sum over its \(O(v)\)
intervals of constancy.

Put \(L=\log 2\) and
\(B_j=[jL,\min((j+1)L,T))\) for \(0\le j<\lceil T/L\rceil\).
Take
\[
                      H_j=16kB\,2^{j/2}/(4+jL).
\]
On each band use two independent uniform variables \(U_j,V'_j\)
on \([0,1]\), independent across bands and independent of \(\xi\).
At \(y\in B_j\) allocate consecutive disjoint intervals in \([0,1]\)
starting at zero, one per class in the fixed order, of lengths
\[
                    4\exp(y/2)F_{K_i}(y)/H_j .
\]
Their sum is at most \(4\sqrt2(3/2)/16<1\).
Provisionally select the class whose interval contains \(U_j\),
or none if \(U_j\) is outside the intervals. With \(u=\exp y\)
retain the selection only when
\[
                r_\xi(u)=1,\qquad V'_j\le 1/(4m(u)).
\]
Set \(f_g(u)=H_j\) on the retained class and zero otherwise,
with zero outside the window. Put
\(F_g^*(y)=\exp(-y/2)f_g(\exp y)\). Then
\begin{equation}\label{fm:expect}
     \mathbb E(F_g^*(y)\mid\xi)=F_g(y)r_\xi(u)/m(u),\qquad
     \mathbb E F_g^*(y)=F_g(y).
\end{equation}
Here the first equality is on the window. For each band and class,
the provisional selection is an interval since both cumulative
endpoints increase with \(y\). The carry changes \(O(2^j)\) times
on the band. Between successive integer crossings of \(u\) or
\(3u\), the function \(m(u)\) is a constant plus a constant times
\(1/u\). Thus the retained frequency sets are finite unions of
\(O(2^j)\) intervals per band and class. They are pairwise disjoint
in frequency and lie in the support of \(r_\xi\), as required in
Proposition~\ref{fm:two}.

For any resulting \(a=f_i,v_i^*,f,v^*\) we have
\begin{equation}\label{fm:cost}
                -C_{E,B}\le A(a)\le C_{E,B}\log(2+T).
\end{equation}
For the lower bound set \(Y_g(y)=\exp(-y/2)a_g(\exp y)\).
Then \(|Y_g(y)|\ll_{E,B}w(y)\) and \(\|Y\|_2^2=O_{E,B}(1)\).
By \eqref{eq:projection}, \eqref{eq:conductor} and \eqref{eq:schur},
\(2A(a)/e\) is the sum of the Fourier integrals in \(\mathcal A(Y)\)
with \(\log q_\rho\) removed from the multipliers. The resulting
multipliers divided by \(r_\rho\) are bounded below by \eqref{eq:gamma}
since \(J(t)\ge0\). Plancherel proves the lower bound.
For the upper bound all pair terms are nonpositive. On each band
at each label there are \(O_E(2^j)\) intervals, each with value
\(H_j\) or zero. Subdivide each into four equal intervals in \(u\)
if needed to make all relative lengths at most \(1/4\).
The relative lengths sum to at most one per label and band.
The single interval estimate \eqref{pk:single} and concavity as
in Section~\ref{sec:packets} give
\[
       A(a)\le C_E\sum_j H_j^2\,2^{-j}(1+j)
                              \le C_{E,B}\log(2+T)
\]
for suitable constants. This proves \eqref{fm:cost}.
Now \eqref{fm:twoineq} gives
\(A(f)-\mathcal W(f)\le C_{E,B}\log(2+T)\).
By \eqref{eq:finite}, as in the proof of Theorem~\ref{thm:packets},
\[
                  Q(F^*)\le C'_{E,B}\log(2+T).
\]

For points in distinct bands, conditional independence and
\eqref{fm:cov}--\eqref{fm:expect} give
\[
 |\mathbb E(F_g^*(y)F_{g'}^*(y'))-F_g(y)F_{g'}(y')|
      \ll_{E,B} w(y)w(y')\exp(-|y-y'|).
\]
The same bound holds within a band by \(|F_g^*|\ll_{E,B} w\)
and \(|y-y'|\le L\). For a displacement \(l\log p\) in
\(\mathcal P\) the exponential gives \(p^{-l}\), so the total error
in expectation is at most a constant times
\(\|w\|_2^2\sum_{p,l\ge1}(\log p)p^{-3l/2}=O(1)\).
For \(\mathcal J\) the error kernel is bounded by
\(\exp(-|y-y'|/2)\), and integration gives \(O(\|w\|_2^2)\)
by Cauchy--Schwarz at each shift. We conclude that
\begin{equation}\label{fm:bound}
                       Q(F)\le C''_{E,B}\log(2+T).
\end{equation}

\smallskip
\noindent\emph{Reversing the weight.}
We detail the changes in the proof of Theorem~\ref{thm:harmonic}.
In the two pairs \((U,H)\) there, use the present values of \(w,B\).
The autocorrelation at \(x\ge0\) is now
\(\int_0^{(T-x)_+}du/((4+u)(4+u+x))\). In the character pair the
phase difference is still \(-\omega x\), since only the weight has
been reversed. Thus on \(\Re z>1/2\) the same integration gives
\[
 \begin{aligned}
 L_4(z)&=\int_0^\infty\frac{\exp(-zu)}{4+u}\,du
        =\int_0^\infty\frac{\exp(-4v)}{z+v}\,dv,\\
 M(z)&=\int_0^\infty \exp(-4v)L_4(z+v)H(z+v)\,dv,\qquad
                         4M(z)-M'(z)=L_4(z)H(z).
 \end{aligned}
\]
Since \(\Re L_4>0\) on the right half plane, the continuation argument
using \((\exp(-4z)M)'=-\exp(-4z)L_4 H\), Lemma~\ref{lem:landau} and
\eqref{fm:bound} proves the line condition, first for \(H_1\) and
then for the character pairs at the same admissible frequencies as
before. For the sign argument the supremum and variation on \(B_j\)
are \(O_B((1+j)^{-1})\), so Lemma~\ref{lem:bv} still gives bounded
archimedean terms. Now
\(\widehat w(0)=\log(1+T/4)\) and
\(|\widehat w(t)|\le 2/|t|\) for \(t\ne0\) by bounded variation.
Hence \eqref{hw:sign} holds with \(\log^2(1+T/4)\) in place of
\(\log^2(1+T)\). By \eqref{fm:bound} no order \(m_{\rho,\omega}\)
can be negative. This proves \(\mathsf A_E\).
\end{proof}

\section{One group element per band}\label{sec:bands}

We give a finite family of nonnegative tests for each positive
integer $N$. These tests use only unramified primes and their
squares. On each of $N$ dyadic bands one group element is selected,
and the only further choice is where its interval starts.

Put $a=\log 2$ and, for $0\le j<N$, put
\[
 I_j=[2^{-j-1},2^{-j}),\qquad B_j=[-(j+1)a,-ja),\qquad
 b_j=\frac1{j+1},\qquad h_j=2^{-\lceil j/2\rceil}b_j .
\]
Take $g_j\in G$ and a grid point $t_j$ of the subdivision of
$\overline I_j$ into $2^{2N}$ equal parts. The endpoints are
included. Define $f_g(u)$ on $I_j$ to be $h_j$ if $g=g_j$ and
$t_j\le u<2^{-j}$, and zero otherwise. Set it to zero off these
bands. The right endpoint as cut gives an empty band. Write
\[
 F_g(y)=\exp(-y/2)f_g(\exp y),\qquad
 \bar f(u)=\frac1e\sum_{g\in G}f_g(u).
\]
We take interval endpoints up to null sets. For this change of
variables the two quantities used in the test are
\begin{equation}\label{bd:functionals}
 \begin{aligned}
 \mathcal P_2(F)
   &=\sum_{p\nmid\operatorname{disc} E}\sum_{k=1}^2\log p
       \int_0^\infty \mathbb E_{g,\sigma}
              [f_g(u)f_{\sigma^{-k}g}(u/p^k)]\,\frac{du}{u^2},\\
 \mathcal J(F)
   &=\left(\int_0^\infty\bar f(u)\,\frac{du}{u}\right)
     \left(\int_0^\infty\bar f(u)\,\frac{du}{u^2}\right).
 \end{aligned}
\end{equation}
Here $g$ is uniform in $G$ and $\sigma$ is independently uniform in
the arithmetic Frobenius class at $p$. Thus $\mathcal P_2$ keeps the
indicated terms of $\mathcal P$. Let
\[
 Q(F)=\mathcal P(F)-\mathcal J(F),\qquad
 Q_2(F)=\mathcal P_2(F)-\mathcal J(F),\qquad
 M_E(N)=\max_F Q_2(F)
\]
where the maximum is over the grid choices above. In particular
$M_E(N)\ge0$.

\begin{theorem}\label{thm:bands}
For any finite Galois extension $E/\Q$ the following are equivalent.
\begin{enumerate}
 \item $\mathsf A_E$ holds.
 \item $M_E(N)=O_E(1)$.
 \item $M_E(N)=o(\log^2(2+N))$.
\end{enumerate}
\end{theorem}

Only $p^k<2^N$ can occur in \eqref{bd:functionals}. On intersecting
the rational intervals in the first integral we obtain rational
multiples of $\log p$. In the second line the first factor is a
rational linear combination of logarithms of positive rationals
and the second factor is rational. Thus one can compare any two
test values exactly by clearing denominators, exponentiating and
comparing integers. Each candidate has a description of $O_E(N^2)$
bits. This estimates the size of the choices only.

\subsection{Truncation and cuts}

Use the norm $\|F\|_2^2=\int_\R\E_g |F_g(y)|^2\,dy$.
Every translated correlation in $\mathcal P$ has absolute value
at most $\|F\|_2^2$ before multiplication by its prime coefficient,
by Cauchy--Schwarz and invariance under the group translations.
This includes the averages at ramified primes. Consequently
\begin{equation}\label{bd:trunc}
 |Q(F)-Q_2(F)|\le\|F\|_2^2
 \left(\sum_{p\mid\operatorname{disc} E}\frac{\log p}{\sqrt p-1}
       +\sum_p\frac{\log p}{p(\sqrt p-1)}\right).
\end{equation}
The second sum converges. On band $B_j$ a candidate has at most
one nonzero component, bounded by $\sqrt2 b_j$, with variation
$O(b_j)$ there. In particular $\|F\|_2^2=O(1)$ and
Lemma~\ref{lem:bv} bounds $|\mathcal A(F)|$ by $O_E(1)$, since
$\sum_j b_j^2<\infty$. These bounds also hold for arbitrary real
cuts in the closed bands. Under $\mathsf A_E$ all spectral
multiplicities in Theorem~\ref{thm:weil} are nonnegative, so
$Q(F)\le\mathcal A(F)/2$. This proves the second assertion, which
implies the third.

We record the effect of moving the cuts. Suppose the active bands
have indices less than $n$, and each cut moves by at most $\eta$
in logarithmic coordinates, staying within its band. If $F'$ is
the resulting vector then
\[
 \int_\R\max_g|F_g(y)-F'_g(y)|\,dy\ll n\eta .
\]
The change in each correlation is $O(n\eta)$ by the common
supremum bound. The relevant sum of $\log p/p^{k/2}$ for $k=1,2$
is $O(n2^{n/2})$, by comparison with
$\sum_{2\le m<2^n}(\log m)/\sqrt m$. In $\mathcal J$ the kernel
$\exp((y-y')/2)$ is bounded by $2^{n/2}$ on the support square.
Hence
\begin{equation}\label{bd:cut}
 |Q_2(F)-Q_2(F')|\ll n^2 2^{n/2}\eta .
\end{equation}
Rounding to the grid in Theorem~\ref{thm:bands} gives
$\eta\le 2^{-2N}$ by the mean value theorem. Taking $n=N$ in
\eqref{bd:cut} and then using \eqref{bd:trunc}, we obtain, uniformly
over all continuous choices of the cuts,
\begin{equation}\label{bd:continuous}
                Q(F)\le M_E(N)+O_E(1).
\end{equation}

\subsection{Sampling a single interval}

We now prove that the third assertion implies the first. Let the
signal $V_g(y)$ be zero, with $B=1$, or let it be either of
\begin{equation}\label{bd:signals}
 \Re\big(\chi(g)\exp(-i\omega y+i\phi)\big),\qquad
 \Im\big(\chi(g)\exp(-i\omega y+i\phi)\big),
\end{equation}
where $\chi$ is a nontrivial irreducible character of degree $r$,
$\omega,\phi\in\R$ and $B=2r(1+|\omega|)$. In all cases
\[
 0\le B+V_g\le 3B/2,\qquad
 \tfrac12(B+V_g)+V'_g\ge0 .
\]
For $T>0$ set $N=\lceil T/a\rceil$ and
\[
 Y_g(y)=\frac{\mathbf 1_{[-T,0)}(y)}{1-y}\,(B+V_g(y)),\qquad
 \lambda=\frac{a}{4eB}.
\]
Here $e=|G|$. The function $\exp(y/2)Y_g(y)$ is nondecreasing on
each $B_j$, including the possible upward jump at $-T$.
Moreover $(1-y)^{-1}\le b_j/a$ on $B_j$ and
$2^{-j/2}b_j/h_j\le\sqrt2$. In particular
\begin{equation}\label{bd:threshold}
 0\le e\lambda\exp(y/2)Y_g(y)/h_j\le 3\sqrt2/8<1
 \qquad(y\in B_j).
\end{equation}

Independently on each band choose a uniform $g_j\in G$ and
an independent uniform $u_j\in[0,1]$. On that band retain just
the component $g_j$, taking $f^*_{g_j}(\exp y)=h_j$ where $u_j$
is at most the threshold in \eqref{bd:threshold} for $g_j$,
and zero elsewhere. Monotonicity gives an allowed final interval
with a real cut. The associated $F^*$ has mean $\lambda Y$.
We will also use this procedure on individual bands for other
targets satisfying the same monotonicity and probability bounds.

Every prime power translates $y$ by at least $a$, so the two
arguments in a correlation are in distinct bands whenever the
integrand is nonzero. Independence therefore gives
$\mathbb E\mathcal P(F^*)=\lambda^2\mathcal P(Y)$ exactly.
For $\mathcal J$ the same holds on pairs of distinct bands.
Within one band its kernel is at most $\sqrt2$, and the sum of
the absolute errors there is $O(\sum_{j<N}b_j^2)=O(1)$. Taking
expectations in \eqref{bd:continuous} gives
\[
             \lambda^2 Q(Y)\le M_E(N)+O_E(1).
\]
The constants are independent of $\phi$. Both functionals in $Q$
are invariant under common translation of the vector. Taking
$\phi=-\omega T$ and translating the interval by $T$ gives exactly
the tests of Theorem~\ref{thm:harmonic} with weight
$\mathbf 1_{[0,T)}(y)/(1+T-y)$. For each fixed character and frequency
the third assertion therefore gives
\[
 \limsup_{T\to\infty}\frac{Q(Y)}{\log^2(2+T)}\le0,
\]
since $\lambda$ stays fixed and $N=\lceil T/a\rceil$.
Theorem~\ref{thm:harmonic} now proves $\mathsf A_E$, completing
the proof of Theorem~\ref{thm:bands}.

\section{A family of at most linear size}\label{sec:thin}

The maximum in Theorem~\ref{thm:bands} runs over many more choices
than are needed. We give two explicit lists using only the ordering
of the elements of $G$ and the integer $N$ to specify the windows.
No characters enter the lists. We retain all notation of
Section~\ref{sec:bands} and take $N$ sufficiently large.

\paragraph{Two bands.}
Put $j=\lfloor\log_2 N\rfloor$. Allow only bands $0$ and $j$.
The first interval is empty, $[1/2,1)$ or $[3/4,1)$.
On band $j$ use the grid with $2^{\lceil(j+1)/2\rceil}$ equal
parts. Each nonempty interval may use any group element. Counting
the empty choice once per band gives
$(1+2e)(1+e\,2^{\lceil(j+1)/2\rceil})=O_E(\sqrt N)$ tests.

\paragraph{Tables on all bands.}
Put
\[
 H_j=\sum_{0\le i<j}b_i,\qquad
 M=2^{\lfloor(\log_2\log_2 N)/4\rfloor},\qquad
 R=(1+eM)^{2M^2},\qquad K=\lfloor N/R\rfloor .
\]
We have $\log R=O_E(\sqrt{\log N}\log\log N)=o(\log N)$, so $K$
tends to infinity. For each $q=0,\ldots,K-1$, look up the entry
for band $j$ at the address
\begin{equation}\label{tn:address}
 \left(\left\lfloor M H_j/H_N\right\rfloor,\quad j\bmod 2,\quad
       \left\lfloor M\{jq/K\}\right\rfloor\right),
 \qquad 0\le j<N ,
\end{equation}
where braces denote the fractional part. Each of the $2M^2$ entries
is either empty or specifies a group element and one of the $M$
nonempty final intervals on a grid of $M$ equal parts. The same
entry always uses the same relative position in its band.
Take all $R$ tables for each $q$, giving $KR\le N$ tests.
Every grid in both lists is a subgrid of the original grid.

\begin{theorem}\label{thm:thin}
Let $M_E^\circ(N)$ be the maximum of $Q_2$ on the two lists.
The following assertions are equivalent.
\begin{enumerate}
\item $\mathsf A_E$ holds.
\item $M_E^\circ(N)=O_E(1)$.
\item $M_E^\circ(N)=o(\log^2(2+N))$.
\end{enumerate}
The equivalence also holds if one tests just $N=2^j$ as $j\to\infty$.
At size $N$ there are at most $N+O_E(\sqrt N)$ tests. Each sum may
still involve primes up to $2^N$.
\end{theorem}

The first assertion implies the second by Theorem~\ref{thm:bands},
and the second implies the third. Suppose henceforth that the third
assertion holds along the powers of two. We first locate the divisor
of each completed function, and then determine the signs of its
orders on the critical line.

\subsection{Locating the divisor with two bands}

Use the variable $t=-y$ and the real bilinear form
$Q[U,Y]=Q(U+Y)-Q(U)-Q(Y)$. Let $\ell$ be either $a$ or $\log(4/3)$.
For the zero signal and the two signals of \eqref{bd:signals} with
$\phi=0$ use the corresponding $B$ and set
\begin{equation}\label{tn:cross}
 \begin{aligned}
 U_g(-t)&=\exp(t/2)(B+V_g(0))\,\mathbf 1_{[0,\ell)}(t),\\
 Y_g(-t)&=(B+V_g(-t))\,\mathbf 1_{[a,T)}(t).
 \end{aligned}
\end{equation}
For $T\ge0$ let $Y_j$ be the restriction of $Y$ to $B_j$, $j\ge1$.
At size $N=2^j$ sample independently on bands $0$ and $j$ as in
Section~\ref{sec:bands}, with means $\lambda U$ and
$\lambda b_jY_j$, respectively, where $\lambda=a/(4eB)$.
In band zero the sampling threshold is constant on the indicated
interval, so only that interval or the empty one occurs. In band
$j$ the target multiplied by $\exp(y/2)$ is nondecreasing,
including the possible jump at $-T$, and the probability bound
\eqref{bd:threshold} still holds.

Before rounding, every realization $F^*$ satisfies
\[
 Q(F^*)\le M_E^\circ(2^j)+O_E(j+1)
\]
for all sufficiently large $j$. Indeed its support uses only
$j+1$ bands. Rounding the second cut moves it by at most
$2^{-\lceil(j+1)/2\rceil}$ in logarithmic coordinates. The proof of
\eqref{bd:cut} here gives $O((j+1)2^{(j+1)/2})$ times this displacement
because only one cut moves and the support has bounded total length.
Use \eqref{bd:trunc} as well. For a vector supported on one band,
the prime correlations vanish and $Q=-\mathcal J$. The absolute
value of this last quantity for either sampled band is bounded by
an absolute constant, since the kernel is bounded there.
Independence for the cross term gives
\[
 \lambda^2 b_j Q[U,Y_j]
       \le M_E^\circ(2^j)+O_E(j+1).
\]
With $N=2^j$ the second active band is exactly $j$, so every
sufficiently large band index occurs. The right side is
$O_E((j+1)^2)$. Finitely many smaller $j$ have a
uniform upper bound for $Q[U,Y_j]$ by compact support and bounded
amplitude. Summing with $b_j^{-1}=j+1$ proves
\begin{equation}\label{tn:polynomial}
       Q[U,Y]\le C_{E,B}(1+T)^4 .
\end{equation}

Write $d_\rho$ as in \eqref{eq:logder}, $d_\rho^\#(s)=
\overline{d_\rho(\bar s)}$ and
\[
 L_\ell(z)=\int_0^\ell\exp((1/2-z)t)\,dt,\qquad
 A_1(z)=d_1(1/2+z)-\frac1{z-1/2}-\frac1{z+1/2}.
\]
We compute the Laplace transforms in $T$ first for $\Re z>1/2$.
Below, $\equiv$ means equality up to a function holomorphic in
$\Re z>0$. For the zero signal, $B=1$, we obtain
\begin{equation}\label{tn:trivial}
 \int_0^\infty Q[U,Y]\exp(-zT)\,dT
                 \equiv L_\ell(z)A_1(z)/z .
\end{equation}
Indeed a prime power shift $x=k\log p$ takes $t$ in the first
interval to $t+x\ge a$, and the reverse ordering is impossible
apart from endpoints. Integrating the condition $t+x<T$ gives
$\exp(-z(t+x))/z$. For $\mathcal J$ the two orderings together give
the kernel $\exp(x/2)+\exp(-x/2)$ with $x\ge a-t$. Extending the
lower endpoint to zero adds a bounded function of $T$, whose
transform is holomorphic in the required half plane. This gives
the two subtractions in $A_1$.

For the real and imaginary signals write $(U_R,Y_R)$ and $(U_I,Y_I)$
for \eqref{tn:cross}. With $\rho$ the representation of character
$\chi$ and degree $r$, the same calculation gives
\begin{equation}\label{tn:nontrivial}
 \begin{aligned}
 &\int_0^\infty\big(Q[U_R,Y_R]+Q[U_I,Y_I]\big)\exp(-zT)\,dT\\
 &\quad\equiv \frac{2B^2 L_\ell(z)A_1(z)}{z}\\
 &\qquad+\frac{1}{2rz}
  \Big(L_\ell(z+i\omega)d_\rho(1/2+z+i\omega)
      +L_\ell(z-i\omega)d_\rho^\#(1/2+z-i\omega)\Big).
 \end{aligned}
\end{equation}
The character has mean zero. For a group translation $\tau$ the
real and imaginary products sum to the real part of the complex
product with the second factor conjugated. Schur orthogonality gives
$\mathbb E_g\chi(g)\overline{\chi(\tau^{-1}g)}=\chi(\tau)/r$,
and the phase of the product is $\exp(-i\omega(t+x))$.
Averaging over the inertia coset gives the trace on the inertia
invariants. This proves \eqref{tn:nontrivial}, including the ramified
terms, by absolute convergence in the initial half plane.

Both functions of $T$ are locally integrable, since on compact
intervals only finitely many prime powers occur. They have at most
exponential growth in absolute value by the bound
$\sum_{p^k<\exp T}(\log p)p^{-k/2}\ll(1+T)\exp(T/2)$ and the
integral formula for $\mathcal J$. The upper bounds in
\eqref{tn:polynomial} are polynomial.
The pole at $z=1/2$ cancels in $A_1$, and $\zeta$ has no real zeros
in $(1/2,1)$ by the alternating series. Hence $A_1$ is holomorphic
on the positive real axis. Lemma~\ref{lem:landau} applied
to \eqref{tn:trivial} gives holomorphy of the transform throughout
$\Re z>0$. The two functions $L_\ell$ have no common zero, since
their zeros are $1/2+2\pi i n/\ell$ for nonzero integers $n$ and
$\log 2/\log(4/3)$ is irrational by unique factorization.
Thus $A_1$ is holomorphic throughout this half plane, proving RH
by the functional equation.

For a given nontrivial $\rho$ choose $\omega$ outside the countable
set of pairwise means of the ordinates of poles of $d_\rho$ in
$\Re s>1/2$, allowing repetition. Then the two shifted logarithmic
derivatives in \eqref{tn:nontrivial} have no poles on the positive
real axis and no common pole in $\Re z>0$. Apply
Lemma~\ref{lem:landau} again. Any pole of $d_\rho$ in $\Re s>1/2$
would give a pole in one of the two transforms, since the two shifted
$L_\ell$ factors multiplying $d_\rho$ have no common zero. This is
impossible. Applying the functional equations, also for the duals,
puts all zeros and poles of the completed functions on the critical
line, apart from the trivial poles at $0,1$.

\subsection{Detecting negative orders with the tables}

Theorem~\ref{thm:weil} now applies with signed orders. Denote by
$m_{\rho,\gamma}$ the order at $1/2+i\gamma$ of the completed
function for $\rho$. We shall use
\begin{equation}\label{tn:summable}
                 \sum_\gamma\frac{|m_{\rho,\gamma}|}{1+\gamma^2}
                    <\infty.
\end{equation}
This follows as in that theorem by summing the zero counts of
the finitely many Hecke factors in a Brauer decomposition.

Fix a nontrivial $\rho$, its character $\chi$ and any real $\omega$.
For each of the two signals in \eqref{bd:signals} with $\phi=0$, put
\[
 v_N(y)=\sum_{j<N}b_j\mathbf 1_{B_j}(y),\qquad
 Y_g(y)=v_N(y)(B+V_g(y)).
\]
The sum starts at $j=0$. We claim, separately for each signal, that
\begin{equation}\label{tn:small}
                  \limsup_{N\to\infty}\frac{Q(Y)}{H_N^2}\le0
\end{equation}
along the specified sizes.

\paragraph{Approximating the mean.}
Let $\theta=\omega a/(2\pi)$ and choose $0\le q<K$ with
$q/K$ within circular distance $1/K$ of $\theta$ modulo one.
On band $B_j$ write $y=-ja+x$, $-a\le x<0$, and put
$l=\lfloor M\{jq/K\}\rfloor$. Replace the phase by
\[
 \exp(-i\omega y)=\exp(2\pi i j\theta)\exp(-i\omega x)
       \quad\longmapsto\quad \exp(2\pi i l/M)\exp(-i\omega x).
\]
The error is $O(M^{-1}+\min(1,j/K))$. Sample one independent choice
for every table entry. To do so, use the procedure of
Section~\ref{sec:bands} on the target with the modified phase and
round the cut to the nearest grid point among the $M$ equal
subintervals in the original $u$ variable. In the real case, the
sampling threshold for a given $g$ is
\[
 e\lambda\,2^{\lceil j/2\rceil-j/2}\exp(x/2)
    \big(B+\Re(\chi(g)\exp(2\pi i l/M-i\omega x))\big)
\]
with the corresponding imaginary part in the other case. It is
nondecreasing in $x$, lies in $[0,1]$ and depends on $j$ only through
its parity and $l$. Rounding in the relative coordinate $2^ju=\exp x$
is also the same in all bands with a given address. Consequently
these choices really do specify one of the listed tables. Choices
at different values of the first coordinate of \eqref{tn:address}
are independent.

Write $F^*$ for the resulting test, with
$\mathbb E F^*=\lambda\widetilde Y$. On $B_j$,
\begin{equation}\label{tn:meanerror}
 \max_g\|\widetilde Y_g-Y_g\|_{\infty,B_j}
    \ll_{E,B} b_j\big(M^{-1}+\min(1,j/K)\big).
\end{equation}
In fact rounding moves a cut by $O(1/M)$ in $x$, without moving
the cuts for the full or empty interval. At a fixed interior point,
a change of the indicator requires the uniform random number to
lie in the range of the threshold on an interval of length $O(1/M)$
about that point. The derivative of the threshold is bounded in
terms of $E,B$, which proves the rounding part of
\eqref{tn:meanerror}. We use essential suprema throughout.
Furthermore, on each band the sum of the supremum and the variation
of each component of either window is $O_{E,B}(b_j)$. For the mean
this follows by averaging the corresponding bound for the tests.

Since $K=\lfloor N/R\rfloor$ and $H_N\sim\log N$,
\[
 \sum_{j<N} b_j\min(1,j/K)\ll 1+\log(N/K)
                \ll 1+\log R=o(H_N).
\]
Thus $\|\widetilde Y-Y\|_1=o(H_N)$, where the norm integrates
the Euclidean norm on the group with uniform weights. The global
variations, including jumps at band endpoints and the extension
by zero, are $O_{E,B}(H_N)$. Both Fourier transforms are therefore
$O_{E,B}(H_N/(1+|t|))$, by the $L^1$ estimate and integration by
parts. Their difference is uniformly $o(H_N)$. Lemma~\ref{lem:bv}
bounds both archimedean and conductor contributions by $O_{E,B}(1)$.
In the spectral sum of Theorem~\ref{thm:weil} divide by $H_N^2$.
The difference of the squared norms tends to zero at each fixed
ordinate and admits a summable majorant by \eqref{tn:summable}.
Dominated convergence yields
\begin{equation}\label{tn:replace}
                 Q(\widetilde Y)-Q(Y)=o(H_N^2).
\end{equation}

\paragraph{Dependence within a block.}
Group the indices $j$ into blocks $S$ with common first coordinate
in \eqref{tn:address}. Let $A_S=\sum_{j\in S}b_j$.
Each nonempty block has $A_S\le H_N/M+1$, by considering the first
and last $H_j$ in that block and adding the final $b_j$. For the
restriction $F_S$ of a sampled test or of its mean to this block,
the same estimates give
\[
 \|\widehat F_S(t)\|\ll_E\frac{A_S}{1+|t|},\qquad
 |Q(F_S)|\ll_E A_S^2 .
\]
For the second bound use \eqref{tn:summable}, Theorem~\ref{thm:weil}
and Lemma~\ref{lem:bv} with $\sum_{j\in S}b_j^2\le A_S^2$.
Distinct blocks are independent, so the expected bilinear terms
between them coincide with the bilinear terms of the mean. Hence
\begin{align*}
 \big|\mathbb E Q(F^*)-\lambda^2 Q(\widetilde Y)\big|
 &\ll_E\sum_S A_S^2\\
 &\le H_N(H_N/M+1)=o(H_N^2).
\end{align*}
All realizations belong to the list. By \eqref{bd:trunc},
$\mathbb E Q(F^*)\le M_E^\circ(N)+O_E(1)$.
Together with \eqref{tn:replace} this proves \eqref{tn:small}.

\paragraph{The sign at a prescribed ordinate.}
Write $Y_R,Y_I$ for the two targets in \eqref{tn:small}.
The weight has $\widehat v_N(0)=aH_N$ and
$|\widehat v_N(t)|\le 2/|t|$ for $t\ne0$, since its total variation
after extension by zero is two. In Theorem~\ref{thm:weil} the
trivial components contribute $O_{E,B}(1)$ to the spectral sum,
as $\zeta(1/2)\ne0$. The complex signal
$\chi(g)\exp(-i\omega y)v_N(y)$ belongs to the $\rho$ component
and $\|\chi\|_2=1$. Adding the squared norms for its real and imaginary
parts gives half the sum of the squares for the signal and its
conjugate. These last two spectral sums agree by
$m_{\bar\rho,-\gamma}=m_{\rho,\gamma}$. This remains true when
$\rho$ is isomorphic to its dual. All terms away from $\gamma=\omega$ in the
resulting sum are bounded in total by \eqref{tn:summable} and local
finiteness. We obtain
\[
 Q(Y_R)+Q(Y_I)
       =-\frac{m_{\rho,\omega}}{2r}a^2 H_N^2+O_{E,\rho,\omega}(1).
\]
A negative order contradicts \eqref{tn:small}. Thus none of the
nontrivial completed functions has a pole on the critical line,
proving Theorem~\ref{thm:thin}.

\section{One prescribed prime sum at each size}\label{sec:single}

We now distribute the tests over the positive integers $N$ so that
only one sum is evaluated for each $N$. The even sizes will measure
the orders on the critical line. Some odd sizes will check the line
condition itself. We retain $I_j,B_j,h_j,b_j,a$ and $Q_2$ from
Section~\ref{sec:bands} and $H_N=\sum_{j=0}^{N-1}b_j$ from
Section~\ref{sec:thin}. In this section set
\[
 \lambda=\frac1{4e},\qquad d(t)=\frac1{2+4|t|},\qquad
 \eta(t)=\max\left(\{0\}\cup
       \left\{-\frac{m_{\rho,t}}{r_\rho}:
         \rho\in\widehat G,\ \rho\ne1\right\}\right).
\]
At a regular nonzero value the order is zero. For $E=\Q$ take
$\eta$ identically zero. The order data enter only the description
of the limit.

\begin{theorem}\label{thm:single}
For the sequence $Q_N$ defined below, failure of the line condition
gives $\limsup_{N\to\infty}Q_N/H_N^2=+\infty$. Under the line
condition,
\begin{equation}\label{sn:limsup}
 \limsup_{N\to\infty}\frac{Q_N}{H_N^2}
  =\frac{\lambda^2 a^2}{e}
       \max\left\{\frac{d(0)^2\eta(0)}{2},\,
              \frac14\sup_{t>0}d(t)^2\eta(t)\right\}.
\end{equation}
In particular, without any hypothesis on the locations of zeros
or poles, the following are equivalent.
\begin{enumerate}
\item $\mathsf A_E$ holds.
\item $\sup_{N\ge1}Q_N<\infty$.
\item $\limsup_{N\to\infty}Q_N/H_N^2\le0$.
\end{enumerate}
\end{theorem}

\subsection{The sequence}

Order $G$ as $g_0,\ldots,g_{e-1}$. Enumerate by $k=0,1,\ldots$
all pairs $(R_k,v_k)$ consisting of a positive integer and a
vector $v_k\in(\Q+i\Q)^G$ such that
\begin{equation}\label{sn:ball}
              \sum_g v_k(g)=0,\qquad \sum_g|v_k(g)|^2\le1.
\end{equation}
Order the pairs by the maximum of $R_k$, the absolute numerators
and the positive denominators of the reduced real and imaginary
parts. Break ties lexicographically by $R_k$ and then by the pairs
$(\Re v_k(g_i),\Im v_k(g_i))$ in increasing order of $i$.
For $E=\Q$ every $v_k$ is zero.

For $2^m\le N<2^{m+1}$ put
\[
 k=\begin{cases}\nu_2(N)-1&\text{if }N\text{ is even},\\
                  0&\text{if }N\text{ is odd},\end{cases}
 \qquad v=v_k,\qquad \omega=R_k(N/2^m-1),
\]
where $\nu_2$ denotes the exponent of $2$ in an integer.
The default rule, used at every even size, is the following.
For $0\le j<N$ put
\[
 u_j=\{\sqrt2\,(j+1)^2\},\qquad i_j=\lfloor e u_j\rfloor,\qquad
 s_j=e u_j-i_j .
\]
The braces denote fractional part. Write $y=\log u=-ja+x$,
$-a\le x<0$. Use only $g_{i_j}$ on this band. Before rounding,
its interval of height $h_j$ consists of the points satisfying
\begin{equation}\label{sn:rule}
 s_j\le e\lambda\,2^{\lceil j/2\rceil-j/2}\exp(x/2)
   \left(1+d(\omega)\Re\big(v(g_{i_j})\exp(ij\omega a-i\omega x)\big)\right).
\end{equation}
All other values are zero. The right side is positive and at most
$3\sqrt2/8$. Its derivative in $x$ is at least $1/(16\sqrt2)$,
since after removing the positive prefactor the derivative is
bounded below by $1/2-d(\omega)(1/2+|\omega|)=1/4$. Thus the
selected set is a final interval.

Subdivide $I_j$ into $2^m$ equal parts in the original variable $u$.
At each grid point, using the continuous extension to $x=0$
at the right endpoint, approximate the right side of
\eqref{sn:rule} minus $s_j$ to absolute error at most
$1/(1000\cdot2^m)$. Take the first point with nonnegative
approximation as the cut, or the empty interval if there is no
such point. To specify a deterministic convention, take the midpoint
of the first rational interval of width at most $1/(1000\cdot2^m)$
obtained by the following procedure. For $n=1,2,4,\ldots$, use
interval arithmetic with square roots enclosed between consecutive
multiples of $2^{-n}$, choosing the lower endpoint by rounding down.
For $\log 2$ and $x=\log(2^ju)$ use the first $n$ terms of
$\log r=2\sum_{k\ge0}z^{2k+1}/(2k+1)$ with $z=(r-1)/(r+1)$,
bounding the tail by $2|z|^{2n+1}/(1-z^2)$. Use
$\exp(x/2)=\sqrt{2^ju}$ and the degree $n$ Taylor polynomials at
zero for sine and cosine with error at most $A^{n+1}/(n+1)!$
where $A$ is the maximum of the absolute values of the two endpoints
of the argument interval. Use Horner's rule for the Taylor polynomials,
with rational interval operations throughout. These enclosures
shrink to the required value
at each fixed grid point. The integer $i_j$ can be found exactly
by squaring since $e u_j$ is irrational. Consecutive
grid points differ by at least $1/(2\cdot2^m)$ in $x$, so by the
derivative bound the cut differs from the exact one by at most two
grid spacings, including the empty and full cases. All choices within
the stated tolerance have the same limit conclusions.

\paragraph{Modification at odd sizes.}
For each $m\ge1$ form the first list of Section~\ref{sec:thin} at
size $2^m$, using bands $0$ and $m$. Order the pairs of choices
lexicographically, putting the empty choice first on each band
and then ordering by group index and cut. If the list fits among the
odd integers of $[2^m,2^{m+1})$, assign its members in order to the
first such integers. At an assigned $N$ use that member with all
remaining bands empty. If the list does not fit, make no assignments
in that range. This exception occurs only finitely often, since the
list has $O_E(2^{m/2})$ members and there are $2^{m-1}$ odd integers.
Use the default rule at all unassigned sizes, including $N=1$.

With $f^{(N)}$ the resulting vector put
\[
       F_{N,g}(y)=\exp(-y/2)f_g^{(N)}(\exp y),\qquad Q_N=Q_2(F_N).
\]
All cuts lie on the grid of Theorem~\ref{thm:bands}. This specifies
one test at each $N$ without a character table, conductors or zero
data. At an assigned odd size it uses only $p^k<2^{m+1}\le2N$.
In general the cutoff remains $2^N$.

\subsection{The role of the odd sizes}

If $\limsup Q_N/H_N^2<+\infty$, every member of the first list
at size $2^m$ has an upper bound $O_E((1+m)^2)$ for all large $m$.
Indeed, its value is unchanged by adding empty bands and $H_N\ll1+m$
throughout the range of assigned sizes. The proof of
\eqref{tn:polynomial} only uses this upper bound for that list.
Division by $b_m$ costs a factor $m+1$, and summation up to $T/a$
gives $O_{E,B}((1+T)^4)$. The two transforms
\eqref{tn:trivial} and \eqref{tn:nontrivial} and the argument following
them imply the line condition. This proves the assertion in
Theorem~\ref{thm:single} when the line condition fails. For $E=\Q$,
\eqref{tn:trivial} alone gives RH, the whole of $\mathsf A_E$ in this case.

Assume the line condition from now on. For the assigned odd sizes
the $L^1$ norm and total variation of $F_N$ are uniformly bounded,
so $\|\widehat F_N(t)\|\ll_E(1+|t|)^{-1}$. By \eqref{eq:weil},
\eqref{tn:summable}, Lemma~\ref{lem:bv} and \eqref{bd:trunc},
the assigned values satisfy $|Q_N|=O_E(1)$. We next analyze the
default rule.

\subsection{A quadratic sequence in place of independent choices}

Define the comparison vector on the default sizes by
\[
  w_N^*(y)=\sum_{j=0}^{N-1} b_j\mathbf 1_{B_j}(y),\qquad
  Y_{N,g}(y)=\lambda w_N^*(y)
     \left(1+d(\omega)\Re\big(v(g)\exp(-i\omega y)\big)\right).
\]
If $u_j$ were uniform on $[0,1)$, the unrounded test on band $j$
would have mean $Y_N$ there. We show that the prescribed sequence
satisfies
\begin{equation}\label{sn:fourier}
       \|\widehat F_N(t)-\widehat Y_N(t)\|=o(H_N)
\end{equation}
for every fixed real $t$, uniformly in the choices of $v,\omega$.

Write $\mathrm e(x)=\exp(2\pi i x)$. For any fixed nonzero integer
$l$,
\begin{equation}\label{sn:quadratic}
 \sup_{\alpha\in\R}\frac1n
 \left|\sum_{0\le j<n}\mathrm e\big(l\sqrt2\,(j+1)^2+\alpha j\big)\right|
       \longrightarrow0 .
\end{equation}
To see this, replace the summands by their averages over $D$ shifts
$0,\ldots,D-1$. The average over $j$ changes by at most $2D/n$.
By Cauchy--Schwarz its new squared modulus is bounded by the
average of the squared shift averages. The diagonal contributes
$1/D$. For distinct shifts $h,h'$ the product with the conjugate
is a constant of modulus one times a geometric progression of
ratio $\mathrm e(2l\sqrt2\,(h-h'))\ne1$. Its mean tends to zero
uniformly in $\alpha$. Let $n$ tend to infinity, then $D$ to
infinity. Partial summation gives the same conclusion for the sum
to $N$ weighted by $b_j$ and divided by $H_N$. Indeed a bound
$\epsilon n$ on all sufficiently large partial sums contributes at
most $\epsilon H_N$ plus a fixed constant. Restriction to either
parity is allowed by also shifting $\alpha$ by $1/2$.

Fix $g_i$ and a parity. With $z=\exp(ij\omega a)$ and $x$ fixed,
the indicator for this component before rounding is the indicator
of an interval in $u_j$ with left endpoint $i/e$ and length
\[
 \lambda\,2^{\lceil j/2\rceil-j/2}\exp(x/2)
   \left(1+d(\omega)\Re\big(v(g_i)z\exp(-i\omega x)\big)\right).
\]
The length is bounded away from zero and one for fixed $e$. It
depends continuously on $x\in[-a,0]$, $z$ on the unit circle,
$v$ in the compact set in $\C^G$ defined by \eqref{sn:ball}, and
$\omega\in[0,\infty]$. At infinity continuity follows from
$d(\omega)\to0$ uniformly damping the oscillatory term.

Let $D(u,z)$ denote this indicator, with the remaining parameters
implicit, and write $\langle D\rangle_u$ for its average in the
circle variable $u$. Given $\epsilon>0$, bound $D$ from below
and above by continuous functions $D^-,D^+$ with
$\langle D^+-D^-\rangle_u\le4\epsilon$ for every choice of the
parameters. For instance, use linear ramps of width $\epsilon$
on the two sides of each endpoint on the circle. The bounds can
be chosen jointly continuous in the parameters. Their Fej\'er means
in the two circle variables $u,z$ approximate them uniformly by
finite trigonometric polynomials, by compactness and uniform
continuity. For each such polynomial subtracting its average in
$u$ leaves only terms with nonzero $u$ frequency. At
$u=u_j$, $z=\exp(ij\omega a)$, and after multiplication by
$\exp(-itja)$, each term is covered by the weighted version of
\eqref{sn:quadratic}. The linear frequency may depend on $\omega$
and $t$. The remaining coefficients are uniformly bounded.

It follows first for $D^\pm$ that the weighted means of the centered
functions times $\exp(-itja)$ tend to zero. For the discontinuous
indicator the absolute error in replacing the centered $D$ by
the centered $D^-$ is at most
$D^+-D^-+\langle D^+-D^-\rangle_u$. Apply the preceding estimate
to the difference of the bounds with $t=0$. The upper limit of
the normalized error is at most $8\epsilon$, also after multiplication
by any phase of modulus one. Let $\epsilon$ decrease to zero.
Multiplying on each parity by the bounded factor
$2^{j/2-\lceil j/2\rceil}\exp(-x/2+itx)$ and integrating in $x$
proves \eqref{sn:fourier} before rounding. Rounding costs
$O(2^{-m}H_N)$ in $L^1$ because on each band the logarithmic
displacement is $O(2^{-m})$ and the amplitude is $O(b_j)$.
This proves \eqref{sn:fourier} for the actual tests.

\subsection{Evaluating the upper limit}

For a vector $V\in\C^G$ and a real $t$ put
\[
 \mathcal B_t(V)=\sum_{\rho\ne1}
      \frac{m_{\rho,t}}{r_\rho}\|\Pi_\rho V\|^2,\qquad
 K_N(t)=\frac{\widehat{w_N^*}(t)}{aH_N}.
\]
The norms here use the uniform probability on $G$, so
\eqref{sn:ball} says $\|v\|^2\le1/e$. We have
$\mathcal B_{-t}(\overline V)=\mathcal B_t(V)$ by conjugation.
The weight has integral $aH_N$ and total variation two. Hence
$K_N(0)=1$ and
\[
 |K_N(t)|\le\min\{1,2/(aH_N|t|)\}\quad(t\ne0),\qquad
 |K_N(t)-1|\le\frac{a|t|}{H_N}\sum_{j<N}(j+1)b_j .
\]
The second inequality follows by integrating
$|\exp(ity)-1|\le |ty|$. In particular $K_N(t)=1+o(1)$ for
$|t|=O(1/N)$.

On band $B_j$ both $F_N$ and $Y_N$ have supremum and variation
$O(b_j)$ componentwise, using $|\omega|d(\omega)\le1/4$.
Thus Lemma~\ref{lem:bv} and \eqref{bd:trunc} give bounded errors,
and the full variations and $L^1$ norms give
\[
   \|\widehat F_N(t)\|+\|\widehat Y_N(t)\|
                 \ll_E H_N/(1+|t|).
\]
By \eqref{sn:fourier} we may therefore replace $F_N$ by $Y_N$ in
the spectral sum of \eqref{eq:weil} after division by $H_N^2$,
with error $o(1)$ by dominated convergence and \eqref{tn:summable}.
The trivial component of $Y_N$ is the common background
$\lambda w_N^*$. It contributes $o(1)$ after normalization,
since $\zeta(1/2)\ne0$ and $K_N$ tends to zero at each fixed
nonzero ordinate. Expanding the real part of the signal now gives
\begin{equation}\label{sn:expansion}
 \frac{Q_N}{H_N^2}=
 -\frac{\lambda^2a^2}{8}
   \sum_t d(\omega)^2
       \mathcal B_t\big(vK_N(t-\omega)+\bar v K_N(t+\omega)\big)
 +o(1),
\end{equation}
where $t$ runs over the union of the ordinates of zeros and poles
on the line. Keeping $d(\omega)^2$ inside the sum, the preceding
Fourier bound supplies a majorant independent of $\omega$.

From any subsequence of default sizes extract one with $v\to v_*$
and $\omega\to t_*\in[0,\infty]$. If $t_*=\infty$, each fixed
summand tends to zero and so does the sum. Otherwise extract once
more so that $K_N(t_*-\omega)\to\alpha$, $|\alpha|\le1$.
Only the ordinates $t=\pm t_*$ can contribute in the limit.
For $t_*>0$, the terms at opposite ordinates agree, giving the limit
\begin{equation}\label{sn:positive}
     -\frac{\lambda^2a^2d(t_*)^2}{4}
              |\alpha|^2\mathcal B_{t_*}(v_*).
\end{equation}
For $t_*=0$ the two amplitudes combine at one ordinate before
squaring. Since $K_N(-t)=\overline{K_N(t)}$, the limit is
\begin{equation}\label{sn:central}
     -\frac{\lambda^2a^2d(0)^2}{2}
              \mathcal B_0\big(\Re(\alpha v_*)\big).
\end{equation}
These formulas also hold when the relevant orders are zero.
Orthogonality gives $-\mathcal B_t(V)\le\eta(t)\|V\|^2$.
This proves the upper bound in \eqref{sn:limsup}, including the
assigned odd sizes which have limit zero after normalization.
The bound is finite by \eqref{tn:summable}.

For the reverse bound fix $t_*\ge0$ and an index $k$ with $R_k>t_*$.
Only the subsequence of sizes will depend on this choice.
In each sufficiently large interval $[2^m,2^{m+1})$ choose the
integer $N$ with $\nu_2(N)=k+1$ nearest to
$2^m(1+t_*/R_k)$, breaking ties by taking the smaller one.
These integers form a progression of step $2^{k+2}$ before restriction
to the interval. For $t_*=0$ this selects $N=2^m+2^{k+1}$.
Consequently the selected even sizes satisfy
$|\omega-t_*|=O_k(1/N)$, so $\alpha=1$. For fixed $R_k>t_*$ the
enumerated rational vectors are dense in the ball \eqref{sn:ball}.
One can first shrink slightly, then approximate all but one coordinate
and impose the zero sum on the last coordinate.

If $\eta(t_*)>0$ and $t_*>0$, take vectors approaching a unit vector
in the ordinary Euclidean norm in a coefficient space attaining
$-m_{\rho,t_*}/r_\rho=\eta(t_*)$. Its squared norm in our group
normalization is $1/e$. Formula \eqref{sn:positive} attains the
corresponding lower bound in the limit. If $\eta(0)>0$, the sum of the
minimizing coefficient spaces at $0$ is stable under conjugation and thus
contains a real Euclidean unit vector. Use \eqref{sn:central} instead.
Taking $v_k=0$ realizes zero as a limit, including when $G$ is trivial.
This proves \eqref{sn:limsup}. Under the line condition a pole for
a nontrivial representation makes that limit superior strictly
positive, by duality also when its ordinate is negative. If
$\mathsf A_E$ holds, Theorem~\ref{thm:bands} bounds every $Q_N$
from above. The claimed equivalences follow.

\begin{corollary}[Recovering an order]\label{cor:single-order}
Assume the line condition. For a specified $\rho\ne1$ and $t_*>0$,
take the even subsequences just constructed for rational vectors
tending to an ordinary Euclidean unit vector in the coefficient
space of $\rho$. First take the limit of $Q_N/H_N^2$ along each
subsequence, then the limit over the approximating vectors. The
result is
\[
       -\frac{\lambda^2a^2d(t_*)^2}{4e r_\rho}\,m_{\rho,t_*}.
\]
For $t_*=0$ use a real Euclidean unit vector in the sum of the
coefficient spaces of $\rho$ and $\bar\rho$, replacing $4$ by $2$
in the denominator. Negative ordinates follow by passing to
$\bar\rho$. For $E=\Q$ there is no nontrivial order to recover.
\end{corollary}

\begin{proof}
On the specified coefficient space the form $\mathcal B_{t_*}$
equals $m_{\rho,t_*}/r_\rho$ times the squared group norm.
At the center the two conjugate spaces have the same coefficient.
Apply \eqref{sn:positive} and \eqref{sn:central} with $\alpha=1$.
\end{proof}

\section{Rational matrices from primes and three growth laws}\label{sec:matrix}

Fix a finite Galois extension \(E/\Q\), put \(G=\Gal(E/\Q)\)
and \(e=|G|\), and let \(k\) be the number of conjugacy classes.
We construct a sequence of rational matrices of size \(k(N+1)\).
The arithmetic input consists of the group table, the ramification
status of each prime used, and the arithmetic Frobenius class at
each unramified prime. Each such prime enters at its first power.
The group table supplies a constant term compensating for the
mean contribution of the squares.

For an irreducible complex character \(\chi\) put \(d_\chi=\chi(1)\).
Write \(m_\chi(\rho)\) for the order of the completed Artin
function at \(\rho\) in the open critical strip, positive at a
zero and negative at a pole. The trivial character is included.
These orders extend by linearity to virtual characters. Put
\[
 \beta_E=\sup\bigl(\{0\}\cup
 \{\Re\rho-\tfrac12: 0<\Re\rho<1,\ m_\chi(\rho)\ne0
                          \text{ for some }\chi\}\bigr).
\]
We give the growth laws first. The construction of \(A_N\) and the
transform \(M\) follows immediately below.

\begin{theorem}\label{thm:matrix}
The matrix \(A_N\) in \eqref{mx:A} has real spectrum.  Set
\(a_N=\max\{0,\lambda_{\max}(A_N)\}\).  Exactly one of the
following alternatives holds.
\begin{enumerate}
\item Under \(\mathsf A_E\), \(a_N\) converges to the finite limit
in \eqref{mx:finite}.
\item If all zeros and poles in the open strip lie on the critical
line and at least one pole occurs there, then
\begin{equation}\label{mx:linear}
 \lim_{N\to\infty}\frac{a_N}{N}
   =\max_{\chi,\gamma}
       \frac{M(i\gamma)}{d_\chi}
                \bigl(-m_\chi(\tfrac12+i\gamma)\bigr)_+>0 ,
 \qquad t_+=\max(t,0).
\end{equation}
\item If there is a zero or pole off the line in the open strip,
then \(\beta_E>0\) and
\begin{equation}\label{mx:exponential}
 \lim_{N\to\infty}\frac{\log(1+a_N)}{N}=\beta_E .
\end{equation}
If some \(\rho\) of nonzero order has \(\Re\rho=1/2+\beta_E\), then
\(a_N\asymp_E\exp(\beta_E N)/N\). Otherwise
\(a_N=o(\exp(\beta_E N)/N)\).
\end{enumerate}
Consequently \(\mathsf A_E\) is equivalent to
\(a_N<\lceil\sqrt N\rceil\) for infinitely many \(N\), and also
to this inequality for all sufficiently large \(N\).
Each test is decidable by integer arithmetic.
\end{theorem}

The proof will also show that \(\beta_E\) can be defined using just
the zeros of \(\zeta_E\). When \(\beta_E=0\), the two signs of the
spectrum recover separate lists of weighted zero and pole orders.

\subsection{Construction}

\emph{The fixed kernel.}
Use convolution on the real line and put \(\check f(x)=f(-x)\).
Define
\[
 b(x)=2(1-x)\mathbf 1_{[0,1]}(x),\qquad
 \phi=(\tfrac12-\partial_x)(b*b*b),\qquad
 \kappa=\phi*\check\phi .
\]
The function \(b\) has bounded variation, so \(b*b*b\) has a
continuous first derivative and a bounded weak second derivative.
Thus \(\phi\) is Lipschitz and compactly supported, and
\(\kappa\) is even, twice continuously differentiable and supported
in \([-3,3]\).  In particular its second derivative is the negative
autocorrelation of the weak derivative of \(\phi\).
With removable values understood, its bilateral Laplace transform is
\begin{equation}\label{mx:transform}
 \begin{aligned}
 B(z)&=\int_{\R} b(x)\exp(-zx)\,dx
             =2\frac{\exp(-z)-1+z}{z^2},\\
 M(z)&=\int_{\R}\kappa(x)\exp(-zx)\,dx
             =(\tfrac14-z^2)\bigl(B(z)B(-z)\bigr)^3 .
 \end{aligned}
\end{equation}
In each fixed vertical strip \(M(z)\ll(1+|\Im z|)^{-4}\), and
\(M(0)=1/4\). Its only zeros in \(|\Re z|\le1/2\) are
\(\pm1/2\). Indeed, if \(z=\sigma+it\ne0\) is a zero of \(B\) in
this strip, then
\(t^2=\exp(-2\sigma)-(1-\sigma)^2\). For \(\sigma\ge0\)
this is at most \(1\), and for \(\sigma<0\) it is at most
\(\exp(1)-1\). In either case \(|t|<\pi/2\), and the integral for
\(B\) has positive real part. In particular \(M(it)>0\) for every
real \(t\).

For rational evaluation we use
\begin{equation}\label{mx:kernel}
 \begin{aligned}
 \kappa(x)&=\sum_{j=1}^3\sum_{l=0}^7
        [z^l]Q_j(z)\frac{(j-|x|)_+^{11-l}}{(11-l)!},\\
 Q_1(z)&=48(1-4z^2)(z-1)(z^4-5z^2+5),\\
 Q_2(z)&=48(1-4z^2)(z-1)^2(2-z^2),\\
 Q_3(z)&=16(1-4z^2)(z-1)^3 .
 \end{aligned}
\end{equation}
To see this, expand
\[
 z^{12}M(z)=16(1-4z^2)
   \bigl((z-1)\exp z+2-z^2-(z+1)\exp(-z)\bigr)^3 .
\]
The coefficients of \(\exp(jz)\) for \(j=1,2,3\) are the \(Q_j\).
Invert on a vertical line of positive real part at \(-|x|\).
Each monomial \(\exp(jz)z^{l-12}\) gives
\((j-|x|)_+^{11-l}/(11-l)!\), and all terms with \(j\le0\)
vanish. This proves \eqref{mx:kernel} including the endpoints.

\smallskip
\noindent\emph{Rational locations and weights.}
For each unramified rational prime \(p\) set
\(q=\lfloor\log_2p\rfloor\), \(m=q+1\), \(D_p=2^{3q+4}\) and
\[
 \begin{aligned}
 T_m(t)&=2\sum_{j=0}^{m-1}\frac{t^{2j+1}}{2j+1},&
 v_p&=qT_m(1/3)+T_m\left(\frac{p-2^q}{p+2^q}\right),\\
 u_p&=\frac{\lfloor D_pv_p\rfloor+2}{D_p},&
 w_p&=u_p\,\frac{\lfloor\sqrt{\lfloor D_p^2/p\rfloor}\rfloor}{D_p}.
 \end{aligned}
\]
Only rational operations and integer square roots enter this
definition.  In both evaluations of \(T_m\) the argument belongs
to \([0,1/3]\).  The series for \(\log((1+t)/(1-t))\) gives
\[
 0\le\log p-v_p\le\frac{3m}{4(2m+1)9^m}<D_p^{-1}.
\]
Using \(2/D_p\le p^{-3}\) and the fact that the square root
factor divided by \(D_p\) differs from \(p^{-1/2}\) by less than
\(D_p^{-1}\), we obtain
\begin{equation}\label{mx:round}
 0<u_p-\log p\le p^{-3},\qquad
 \left|w_p-\frac{\log p}{\sqrt p}\right|\le(1+\log p)p^{-3}.
\end{equation}

\smallskip
\noindent\emph{The matrix on class functions.}
Give the complex class functions on \(G\) the inner product
\(e^{-1}\sum_g f(g)\overline{h(g)}\), linear in its first entry.
For \(a\in G\) define
\[
 (U_a f)(g)=\frac1e\sum_{v\in G}f(vav^{-1}g),\qquad
 J=\frac1e\sum_{a\in G} U_{a^2}.
\]
Here \(U_a^*=U_{a^{-1}}\), and \(J^*=J\).  Choose an arithmetic
Frobenius representative \(g_p\) at each unramified prime and put
\begin{equation}\label{mx:R}
 R(x)=\sum_{p\ {\rm unramified}}w_p
 \bigl(U_{g_p}\kappa(x-u_p)+U_{g_p}^*\kappa(x+u_p)\bigr)+\tfrac18 J .
\end{equation}
The choice of representative has no effect.  We have \(R(-x)=R(x)^*\).
For \(|x|\le N\) only \(p\le\exp(N+3)\) can contribute, so the integer
bound \(3^{N+3}\) suffices.

Given an integer \(N\ge1\), write \(m_N=1+\lceil\sqrt N\rceil\)
and \(h_N=1-1/m_N\).  Use
\[
     x_j=jh_N,\quad c_j=1\quad(0\le j<N),\qquad c_N=1/N .
\]
Choose \(x_N\in[0,N]\) as follows.  In the class indicator basis,
partition \([0,N]\) at every breakpoint of the translates in
\eqref{mx:R}, including the endpoints \(0,N\).  On each resulting
interval take twelve equally spaced points including its endpoints.
Among all these points take the least at which the absolute value
of some entry of \(R\) attains the maximum over all sampled entries.
This point may coincide with a previous point.  Define
\begin{equation}\label{mx:A}
 A_N=\bigl[c_i c_j R(x_i-x_j)\bigr]_{0\le i,j\le N}.
\end{equation}
Let \(W\) repeat the diagonal matrix of class sizes \(N+1\) times
along its diagonal. Then \(WA_N\) is real symmetric and \(A_N\)
is self-adjoint for the inner product with weight \(W\).
For any positive rational \(t\),
\(a_N<t\) is equivalent to positive definiteness
of \(W(tI-A_N)\). After clearing denominators by a positive
integer we can test the signs of its leading principal minors.

Two properties of the sampling will be used. First, in operator
norm on the class functions,
\begin{equation}\label{mx:sample}
 \sup_{0\le x\le N}\|R(x)\|\ll_E\|R(x_N)\|.
\end{equation}
Every entry has degree at most eleven on each piece, and the
interpolation norm for the twelve nodes is a fixed constant after
affine rescaling.  Equivalence of the matrix norms in this fixed
space gives \eqref{mx:sample}.  Second, the entries of \(A_N\)
admit a common denominator of bit length \(O(N+\log(2e))\), with
the same bound on the bit lengths of the resulting integers.
Indeed all \(D_p\) are powers of two with \(O(N)\) bits.  The
breakpoints are translates of integers by \(\pm u_p\), so the
extra denominators in the sampling locations divide \(11m_N\)
after the common dyadic denominator is removed.  The polynomial
pieces have fixed rational coefficients and degree, and the
remaining denominators divide \(8e^2N^2\). The size of an entry
is bounded by summing over at most \(3^{N+3}\) candidate integers
with weights \(O(1+N)\). This bound on the output size still
allows exponentially many candidates in the construction.

\begin{example}\label{mx:small}
The test with threshold \(\lceil\sqrt N\rceil\) can already fail
at \(N=1\) in a quadratic field. Take \(E=\Q(\sqrt5)\) and its
nontrivial character \(\chi\). Here \(\chi(g_p)\) is \(1\) for
\(p\equiv\pm1\bmod5\) and \(-1\) for \(p\equiv\pm2\bmod5\).
The first diagonal entry in the \(\chi\) block is
\[
 R_\chi(0)=\frac18+
       2\sum_{p\in\{2,3,7,11,13,17,19\}}\chi(g_p)w_p\kappa(u_p).
\]
The support excludes larger primes, and \(5\) ramifies.
For a short rational check, the floors of
\(10^4\cdot 2\chi(g_p)w_p\kappa(u_p)\) from \eqref{mx:kernel},
in the indicated order, are
\[
                 3109,\quad10686,\quad1072,\quad-47,\quad
                 7,\quad0,\quad-1 .
\]
In particular \(a_1\ge R_\chi(0)>8/5\).  The criterion in
Theorem~\ref{thm:matrix} concerns the tail of the sequence.
\end{example}

\subsection{Orders in the open strip}

The irreducible characters form an orthonormal basis. Averaging
the matrix of \(a\) over conjugates and applying Schur's lemma shows
that \(U_a\) has eigenvalue \(\chi(a)/d_\chi\) on \(\chi\).
Write \(R_\chi(x)\) for the scalar of \(R(x)\) there, and
\(A_{N,\chi}\) for the corresponding block of \(A_N\). Thus
\[
 \|R(x)\|=\max_\chi |R_\chi(x)|,\qquad
 R_\chi(-x)=\overline{R_\chi(x)} .
\]

We first record how the positions of the orders are constrained
independently of their signs. For \(0<\Re\rho<1\) use the
Heilbronn character \(\Theta_\rho=\sum_\chi m_\chi(\rho)\chi\).
The following bounds are due to Foote and Murty \cite{FM}.
\begin{equation}\label{mx:Heilbronn}
 |\Theta_\rho(g)|\le\Theta_\rho(1)=\operatorname{ord}_\rho\zeta_E,
 \qquad
 \sum_\chi m_\chi(\rho)^2\le
                     \bigl(\operatorname{ord}_\rho\zeta_E\bigr)^2 .
\end{equation}
Indeed, on any cyclic subgroup \(H\) the coefficient of a character
\(\lambda\) in the restriction is the order at \(\rho\) of the Artin
function for \(\operatorname{Ind}_H^G\lambda\), by Frobenius
reciprocity. This is a Hecke function of \(E^H\), so the order is
nonnegative. Take \(H=\langle g\rangle\) and use the character
bound on this actual representation. The identity at \(1\) follows
by factoring the regular representation, and orthogonality gives
the square bound. Thus every point of nonzero order for any \(\chi\)
is a zero of \(\zeta_E\), and each zero of \(\zeta_E\) in the strip
contributes at least one such point. If it is simple, exactly one
character contributes, with degree and order both one.

We use Brauer induction, Artin formalism and the functional
equations and Euler products of finite order Hecke functions
\cite{Brauer,Horawa}. In particular the completed functions for
nontrivial irreducible characters are regular and nonzero at \(0\)
and \(1\). At \(1\) this follows by counting the trivial Hecke
factors with signs, which gives the inner product with the trivial
character. At \(0\) it follows by the functional equation. On the
rest of the boundary we use nonvanishing on the line of real part
one for Hecke functions and reflection. Outside the closed strip
the completed functions have no zeros or poles. Consequently
\(\mathsf A_E\) amounts to having only nonnegative orders in the
open strip, all nonzero ones on the critical line. By
\eqref{mx:Heilbronn} the assertion that all nonzero orders are
on the line, with either sign allowed, is equivalent to the Riemann
hypothesis for \(\zeta_E\).

\subsection{Removing the higher prime powers}

For \(j=1,2,3\) put
\[
 \chi_j(g)=\chi(g^j),\qquad
 \nu_j=\frac1e\sum_{g\in G}\chi_j(g),\qquad
 D_j(s)=-\frac{L'}{L}(s,\chi_j),
\]
using the finite \(L\)-function. Each \(\chi_j\) is a virtual
character by Newton's identities applied to the exterior powers.
Hence \(J\) acts on \(\chi\) by \(\nu_2/d_\chi\).
For \(x\ge0\) consider
\begin{equation}\label{mx:P}
 P_j(x)=\frac{1}{2\pi i}\int_{(1)}
     M(z)\exp(zx)D_j\bigl(j(\tfrac12+z)\bigr)\,dz ,
\end{equation}
where the vertical line is oriented upwards. With
\(s_j=-1/2-1/(2j)\), shift the contour to obtain
\begin{equation}\label{mx:shift}
 \begin{aligned}
 P_j(x)
   ={}&\frac{\nu_j}{j}M(1/j-1/2)\exp((1/j-1/2)x)\\
      &-\frac1j\sum_\rho m_{\chi_j}(\rho)
                  M(\rho/j-1/2)\exp((\rho/j-1/2)x)+I_j(x),\\
 I_j(x)={}&\frac{1}{2\pi i}\int_{(s_j)}
     M(z)\exp(zx)D_j\bigl(j(\tfrac12+z)\bigr)\,dz
       \ll_E\exp(s_jx).
 \end{aligned}
\end{equation}
The sum runs over distinct points of nonzero order in the open strip.
The pole of \(D_j\) at \(s=1\), when present, has residue \(\nu_j\).
The factor \(M(-1/2)\) kills any residue from \(s=0\), and
\(M(1/2)=0\) removes the first term for \(j=1\).

Here are details justifying the shift even when Artin holomorphy
is unknown. Brauer induction uses only finitely many primitive
Hecke functions for our fixed \(E\) and the characters in question.
For each, the real part formula from the Hadamard product at
\(2+it\) bounds the number of nontrivial zeros in \([t-1,t+1]\)
in ordinate by \(O_E(\log(3+|t|))\), counting multiplicity.
Indeed every such zero contributes a positive absolute lower
bound to the sum of real parts of \((2+it-\rho)^{-1}\), and the
Euler and gamma terms are controlled by absolute convergence
and Stirling's formula \cite[\S2]{TZ}. Subtract the logarithmic
derivative at \(2+it\) from that at \(\sigma+it\) for
\(-1/2\le\sigma\le9/2\) and \(|t|\ge2\). In the Hadamard product,
terms with \(|t-\Im\rho|>1\) have differences
\(O((t-\Im\rho)^{-2})\), with total \(O_E(\log(3+|t|))\).
The remaining terms give \(O_E(\log^2(3+|t|))\) if \(t\) is
separated from every relevant ordinate by
\(\gg_E 1/\log(3+|t|)\). Such a height exists in each sufficiently
high unit interval of either sign, by deleting intervals of
sufficiently small total length. Choose the horizontal sides
at these heights in the variable \(s=j(\tfrac12+z)\).
The decay in \eqref{mx:transform} makes their integrals tend
to zero for each fixed \(x\). On \(\Re s=-1/2\) the functional
equation gives \(D_j(s)\ll_E\log(3+|\Im s|)\) by absolute
convergence on \(\Re s=3/2\). This proves the estimate for
\(I_j\), and the same count proves absolute convergence of
the residue sum.

On the initial line in \eqref{mx:P}, inversion term by term
gives the unramified contribution
\[
 \sum_{p\ {\rm unramified}}\sum_{l\ge1}
    \chi(g_p^{jl})\frac{\log p}{p^{jl/2}}\,
                     \kappa(x-jl\log p).
\]
At each ramified prime the analogous coefficient uses the trace
on inertia invariants, extended linearly for a virtual character.
It is bounded in terms of \(E\). Only a bounded number of exponents
occur for each such prime by the support of the kernel, giving
\(O_E(\exp(-x/2))\) in total.

For \(x\ge4\) the translates by \(-u_p\) in \eqref{mx:R} vanish.
Replacing \(u_p,w_p\) in the positive translates by \(\log p\)
and \((\log p)/\sqrt p\) costs \(O((1+x)\exp(-2x))\)
after division by degree, by \eqref{mx:round} and the Lipschitz
bound for \(\kappa\). Indeed only \(p\asymp\exp x\) can occur.
In \(P_1-P_2-P_3\), the contribution at exponent \(l\) has the
factor \(1-\mathbf1_{2\mid l}-\mathbf1_{3\mid l}\), which vanishes
for \(l=2,3,4\). For \(l\ge5\) the total is
\(O_E(\exp(-3x/10))\). On the support we have
\(p^l\le\exp(x+3)\) and \(p^{-l/2}\ll\exp(-x/2)\).
Chebyshev's estimate bounds the sum of \(\log p\) for \(l=5\)
by \(O(\exp(x/5))\), and that for all \(l\ge6\) by
\(O((1+x)\exp(x/6))\). Thus, also on extending the implied
constant to \(0\le x\le4\),
\begin{equation}\label{mx:subtract}
 d_\chi R_\chi(x)=P_1(x)-P_2(x)-P_3(x)+\nu_2/8
                          +O_E(\exp(-3x/10)).
\end{equation}
The term \(\nu_2/8=\nu_2M(0)/2\) cancels precisely the first
term of \(P_2\) in \eqref{mx:shift}.

For \(j=2,3\) all exponents from the open strip in
\eqref{mx:shift} have negative real part. Absolute summability
therefore gives the unconditional estimate
\begin{equation}\label{mx:unconditional}
 d_\chi R_\chi(x)=
 -\sum_\rho m_\chi(\rho)M(\rho-1/2)\exp((\rho-1/2)x)+O_E(1)
                  \qquad(x\ge0).
\end{equation}
Assume now that all nonzero orders in the strip are on the line.
Write
\begin{equation}\label{mx:decomp}
 \begin{aligned}
 b_{\chi,\gamma}
    &=-\frac{m_\chi(1/2+i\gamma)}{d_\chi}M(i\gamma),&
 Z_\chi(x)&=\sum_\gamma b_{\chi,\gamma}\exp(i\gamma x),\\
 R_\chi(x)&=Z_\chi(x)+r_\chi(x),&
 |r_\chi(x)|&\ll_E\exp(-|x|/6).
 \end{aligned}
\end{equation}
Indeed the coefficients are real and absolutely summable, and
for \(x\ge0\) equations \eqref{mx:shift} and \eqref{mx:subtract}
give more precisely
\[
 \begin{aligned}
 d_\chi r_\chi(x)
   ={}&-\tfrac13\nu_3 M(1/6)\exp(-x/6)\\
     &+\tfrac12\exp(-x/4)\sum_\gamma
           m_{\chi_2}(\tfrac12+i\gamma)
           M(-\tfrac14+i\gamma/2)\exp(i\gamma x/2)
          +O_E(\exp(-3x/10)).
 \end{aligned}
\]
The same decay on the negative axis follows by conjugation.
For the trivial character \(\nu_3=1\), and \(M(1/6)\ne0\), so
the exponent \(1/6\) is sharp for this choice of correction.

\subsection{The spectrum when all orders are on the line}

Suppose \(\beta_E=0\). In the block for \(\chi\), let \(u_N(t)\)
be the column with entries \(c_j\exp(itx_j)/\sqrt N\). Then
\begin{equation}\label{mx:rankone}
 \frac{A_{N,\chi}}{N}=S_N+E_N,\qquad
 S_N=\sum_\gamma b_{\chi,\gamma}u_N(\gamma)u_N(\gamma)^*,
 \qquad \|E_N\|\ll_E N^{-1}.
\end{equation}
The norm estimate follows by bounding the absolute row and column
sums using \eqref{mx:decomp}. The regular points have spacing at
least \(1/2\) and there is just one additional point.
We have \(\|u_N(t)\|^2=1+N^{-3}\).
If \(\Delta\ne0\) is the difference of two fixed frequencies,
the absolute value of the inner product is at most
\[
 \min\left(1,\frac{2}{N|1-\exp(ih_N\Delta)|}\right)+N^{-3},
\]
using \(1\) in the minimum when the denominator vanishes.
For \(\Delta\notin2\pi\Z\) the denominator is of order \(N\).
For \(\Delta=2\pi l\), \(l\in\Z\setminus\{0\}\), the first
term is \(O_\Delta(m_N/N)\) once \(m_N>2|l|\).
Thus the slight variation in the spacing separates even frequencies
that would agree at every integer.

Take the positive eigenvalues and the absolute values of the negative
ones of \(A_{N,\chi}/N\) in two lists, each decreasing and padded by
zeros. They converge entry by entry to the corresponding lists of
the \(b_{\chi,\gamma}\). Indeed for any finite set of frequencies
the Gram matrix of the columns tends to the identity. Writing the
column matrix by polar decomposition, the finite sum is unitarily
equivalent on its span to the diagonal matrix of coefficients
multiplied on both sides by the positive square root of the Gram
matrix. The trace norm of the omitted terms is at most
\((1+N^{-3})\sum_{\rm omitted}|b_{\chi,\gamma}|\), which can be
made arbitrarily small uniformly in \(N\). The variational
characterization of eigenvalues and \eqref{mx:rankone} give the
assertion. Since \(M(i\gamma)>0\), this proves \eqref{mx:linear}
whenever there is a pole on the line.

\smallskip
\noindent\emph{The finite limit.}
If all \(b_{\chi,\gamma}\le0\), the matrices \(S_N\) are
negative semidefinite. In particular \(a_N=O_E(1)\). We claim
\begin{equation}\label{mx:finite}
 \lim_{N\to\infty}a_N
   =\max\left\{0,\max_{\chi,\,0\le\theta\le2\pi} f_\chi(\theta)\right\},
 \qquad
 f_\chi(\theta)=\sum_{n\in\Z}r_\chi(n)\exp(-in\theta).
\end{equation}
These functions are real and continuous by conjugate symmetry and
absolute summability. In \(NE_N\), zeroing the last row and column
costs \(O_E(1/N)\) in norm since \(c_N=1/N\) and the regular
samples of the decaying remainder have bounded absolute sum
uniformly in their translate. On the regular part we can replace
\(r_\chi(h_N(i-j))\) by \(r_\chi(i-j)\) with cost \(o_E(1)\).
Indeed \(r_\chi\) is continuous by \eqref{mx:decomp}, and the
absolute row and column sums of the differences tend to zero by
dominated convergence. For a vector \(v=(v_j)_{j<N}\) the
quadratic form of the resulting Toeplitz matrix is
\[
 \frac1{2\pi}\int_0^{2\pi}
 f_\chi(\theta)\left|\sum_{j<N}v_j\exp(-ij\theta)\right|^2\,d\theta.
\]
Its largest eigenvalue is at most \(\max f_\chi\), proving the
upper bound in \eqref{mx:finite}.

For the reverse bound suppose the maximum is \(L>0\) at
\(\chi,\theta_0\), and fix \(\epsilon>0\). Truncate the diagonals
at \(|n|\le K\) so that the omitted absolute sum is less than
\(\epsilon\). On a consecutive block of \(B>K\) regular indices
take the unit vector with entries \(B^{-1/2}\exp(ij\theta_0)\)
on that block. The \(n\)th diagonal contributes its value in the
truncated Fourier series multiplied by \(1-|n|/B\). Choosing
\(B\) sufficiently large, independently of \(N\), gives a value
at least \(L-2\epsilon\). Separate the blocks by \(K\) unused
coordinates so that the truncated cross terms vanish. Restoring
the tail and the \(o_E(1)\) norm error gives a subspace of
dimension at least \(c_\epsilon N\), for some \(c_\epsilon>0\)
and all sufficiently large \(N\), on which \(NE_N\) is bounded
below by \((L-4\epsilon)I\).

Keep a finite set of frequencies in \(S_N\) with remaining
absolute sum less than \(c_\epsilon\epsilon/4\). Intersect this
subspace with the orthogonal complement of the retained columns.
The dimension is still at least \(c_\epsilon N/2\) for all large
\(N\). The remaining part of \(NS_N\) has trace norm at most
\(Nc_\epsilon\epsilon/2\). Averaging over an orthonormal basis
of the intersection yields a unit vector whose loss from \(NS_N\)
is at most \(\epsilon\). This proves
\(\liminf a_N\ge L-5\epsilon\) and completes \eqref{mx:finite}.

\subsection{Exponential growth on the full sequence}

Now suppose some zero or pole in the open strip lies off the line.
The functional equation, or \eqref{mx:Heilbronn} and the functional
equation of \(\zeta_E\), gives \(\beta_E>0\).
From \eqref{mx:unconditional},
\(\|R(x)\|\ll_E\exp(\beta_E|x|)\), so
\(a_N\ll_E (N+1)\exp(\beta_E N)\). For the lower bound we must
allow an unattained supremum and cancellations among the ordinates.

Fix a character \(\chi\) and a point \(\rho_0\) of nonzero order
for it, with \(z_0=\rho_0-1/2\) and \(b_0=\Re z_0>0\).
For \(z=\rho-1/2\), \eqref{mx:unconditional} gives
\[
 R_\chi(x)=\sum_z A_z\exp(zx)+O_E(1)\quad(x\ge0),\qquad
 A_z=-m_\chi(\rho)M(z)/d_\chi .
\]
Here \(\sum_z|A_z|<\infty\), and \(A_{z_0}\ne0\) by
\eqref{mx:transform} and the absence of zeros of \(M\) in the
open strip in the shifted variable.

Fix \(0<\eta<1/2\), let \(J_0=\lfloor\eta N/2\rfloor\) and take
\(\mu\) to be uniform probability measure on \([0,1]\). Choose
\(K>0\) so large that for \(|\Im(z-z_0)|>K\),
\[
 \left|\int\exp((z-z_0)t)\,d\mu(t)\right|
   \le(1+\exp(1))/K=:\theta,\qquad
                \tfrac12+(\eta/2)\log\theta<0 .
\]
The first inequality follows by integration since
\(\Re(z-z_0)<1\).
For each of the remaining finitely many \(z\ne z_0\), choose
\(0<s_z<1\) with \(\exp((z-z_0)s_z)\ne1\). Convolve the measures
\[
 \frac{\delta_{s_z}-\exp((z-z_0)s_z)\delta_0}
      {1-\exp((z-z_0)s_z)}
\]
to obtain \(\nu\), using \(\delta_0\) for the empty product.
It has mass one and its exponential integral vanishes at each
specified difference. Hence \(\tau=\mu^{*J_0}*\nu\) has mass
one, bounded total variation independently of \(N\), and support
in \([0,\eta N]\) for all large \(N\).

Put \(y=(1-\eta)N\). Integrating term by term gives
\[
 \int\exp(-z_0t)R_\chi(y+t)\,d\tau(t)
     = A_{z_0}\exp(z_0y)+O_{\eta,\rho_0,E}(1).
\]
Indeed, if the number of factors in \(\nu\) is \(d\), its
exponential integral at any \(z-z_0\) is at most
\(\exp(d)\|\nu\|_{\rm TV}\) in modulus.  The large ordinates
therefore contribute at most a constant times
\(\exp(N/2)\theta^{J_0}\sum_z|A_z|\). The bounded remainder stays
bounded since \(b_0>0\). Thus \eqref{mx:sample} gives
\[
 \|R(x_N)\|\gg_E\sup_{0\le x\le N}\|R(x)\|
              \gg_{\eta,\rho_0,E}\exp(b_0(1-\eta)N)
\]
for every sufficiently large integer \(N\). Take a character
attaining \(\|R(x_N)\|\) and restrict \(A_{N,\chi}\) for this
character to indices \(0,N\). The off-diagonal entry has modulus
\(\|R(x_N)\|/N\), and the diagonal entries are bounded in absolute
value by \(\|R(0)\|\). Consequently
\begin{equation}\label{mx:twopoints}
             a_N\ge\|R(x_N)\|/N-\|R(0)\|.
\end{equation}
Let \(\eta\) decrease to zero and \(b_0\) approach \(\beta_E\).
This proves \eqref{mx:exponential}.

To check attainment, suppose first that \(\Re z_0=\beta_E\).
Average \(\exp(-z_0x)R_\chi(x)\) over \([N-L,N]\) for fixed
\(L>0\). By absolute convergence all terms with smaller real part
together tend to zero as \(N\to\infty\). The terms with real
part \(\beta_E\) other than \(z_0\) contribute in modulus at most
\[
 \sum_{\substack{z\ne z_0\\ \Re z=\beta_E}}
       |A_z|\min(1,2/(L|z-z_0|)).
\]
For large fixed \(L\) this is below \(|A_{z_0}|/3\). Equations
\eqref{mx:sample} and \eqref{mx:twopoints} now give
\(a_N\gg_E\exp(\beta_E N)/N\). If no point attains \(\beta_E\),
dominated convergence instead gives
\(\|R(x)\|=o(\exp(\beta_E|x|))\) as \(|x|\to\infty\).

In fact let \(H_N\) be the maximum absolute entry of \(R(x_N)\)
in the class indicator basis. By \eqref{mx:sample} and equivalence
of norms, \(H_N\asymp_E\sup_{0\le x\le N}\|R(x)\|\).
Thus \(H_N\asymp_E\exp(\beta_E N)\) in the attained case, while
\(H_N=o(\exp(\beta_E N))\) in the unattained case, as one sees
by splitting the supremum at a large fixed \(x\).

In both cases the span of the regular sample points is at most
\(N-c\sqrt N\) for some absolute \(c>0\) and all large \(N\).
The regular block has norm \(O_E(N\exp(\beta_E(N-c\sqrt N)))\).
In each character block the last column excluding the diagonal
has squared norm bounded by
\[
 \frac{C_E}{N^2}\sum_{j<N}\exp(2\beta_E |x_N-x_j|)
      \ll_E \frac{\exp(2\beta_E N)}{N^2},
\]
by geometric summation on either side of \(x_N\). In the
unattained case the bound is little \(o\) of the right side,
by separating bounded distances from large ones. The last diagonal
entry is \(O_E(N^{-2})\). This proves the two assertions about
attainment and completes the proof of Theorem~\ref{thm:matrix}.

\subsection{Separating the signed orders by traces}

Assume \(\beta_E=0\), allowing poles on the line.
On the space of all complex functions on \(G\) use the same
averages \(U_a\) and the same points and weights already selected
on the class functions. Call the resulting matrix \(\widetilde A_N\).
Schur's lemma on the matrix coefficients of each irreducible
representation gives \(d_\chi^2\) copies of \(A_{N,\chi}\), so the
largest eigenvalue is unchanged. For a self-adjoint operator take
absolute values and positive parts by spectral calculus. Put
\[
 t_N=\lceil\sqrt N\rceil,\qquad
 \mathcal C_E=\sum_{\chi,\gamma} d_\chi M(i\gamma)
                 \bigl(-m_\chi(\tfrac12+i\gamma)\bigr)_+ .
\]

\begin{corollary}\label{mx:traces}
Under the Riemann hypothesis for \(\zeta_E\) we have
\begin{equation}\label{mx:trace}
 \begin{aligned}
 \lim_{N\to\infty}\frac1N\Tr\bigl[(\widetilde A_N-t_N I)_+\bigr]
   &=\mathcal C_E,\\
 \lim_{N\to\infty}\frac1N\Tr\bigl[(|\widetilde A_N|-t_N I)_+\bigr]
   &=\sum_\gamma M(i\gamma)\operatorname{ord}_{1/2+i\gamma}\zeta_E
                                      +2\mathcal C_E .
 \end{aligned}
\end{equation}
Thus \(\mathcal C_E\) measures the weighted pole orders canceled
by zeros of other factors in \(\zeta_E\). Under the Riemann hypothesis
for \(\zeta_E\), it vanishes exactly when \(\mathsf A_E\) holds.
\end{corollary}

\begin{proof}
For either sign in \eqref{mx:rankone}, the bound
\(\|E_N\|\le t_N/N\) for all sufficiently large \(N\) gives
\[
 \Tr\bigl[(\pm A_{N,\chi}/N-(t_N/N)I)_+\bigr]
 \le\Tr\bigl[(\pm S_N)_+\bigr]
 \le (1+N^{-3})\sum_\gamma(\pm b_{\chi,\gamma})_+ .
\]
The first inequality follows by eigenvalue comparison and the
second by dropping the negative summands. For the lower bound
use the entrywise spectral convergence already proved, retaining
an arbitrary finite number of terms. Since \(t_N/N\to0\), this
gives equality in the limit. These decreasing lists with zeros
appended converge even in \(\ell^1\), by convergence of their
sums and of every finite initial part. Multiply the limits by
\(d_\chi^2\), sum over \(\chi\) and apply
\(\sum_\chi d_\chi m_\chi(\rho)=\operatorname{ord}_\rho\zeta_E\)
and \(|m|=m+2(-m)_+\). This proves \eqref{mx:trace}.
\end{proof}

\subsection{Recovering the ordinates by rational translations}

The two lists of eigenvalues encode the magnitudes and signs
of the coefficients in \eqref{mx:decomp}.  To identify their
frequencies we use translations. For \(u\in\R\) let
\[
 T=T_N(u)=\frac1N\bigl[c_i c_j R(x_i-x_j+u)\bigr]_{0\le i,j\le N},
 \qquad l=\lceil\log_2(2N)\rceil,\qquad \epsilon=l/N .
\]
Set
\[
           U=T^*T,\qquad H=U^l(U^l+\epsilon^{2l}I)^{-1}.
\]
For rational \(u\) these are rational matrices in the class
indicator basis, with \(T^*=W^{-1}T^{\mathsf T}W\). Only primes
up to \(\exp(N+|u|+3)\) are required. Let \(\Tr_{\rm time}\) mean
the sum of the \(N+1\) diagonal blocks of size \(k\), and write
\(\Pi_\chi\) for the orthogonal projection onto the character
\(\chi\).

\begin{proposition}\label{mx:recovery}
If \(\beta_E=0\), then
\begin{equation}\label{mx:filter}
 \sup_{u\in\R}
 \left\|\frac{\Tr_{\rm time}(T_N(u)H)}{1+N^{-3}}
        -\sum_\chi Z_\chi(u)\Pi_\chi\right\|
 \ll_E N^{-3/4}\log^{7/4}(2N).
\end{equation}
Here \(H\) is formed separately for each \(u\).
\end{proposition}

\begin{proof}
Work in one character block and write \(T=S+E'\).
The sum for \(S\) is the one in \eqref{mx:rankone}, now with
coefficients \(b_{\chi,\gamma}\exp(i\gamma u)\).
Every row and column of the translated remainder has absolute
sum \(O_E(1/N)\), uniformly in \(u\), by the spacing and
exponential decay in \eqref{mx:decomp}. Thus
\(\|E'\|\ll_E 1/N\).

Use \(\|\cdot\|_1\) for trace norm and \(s_j\) for the singular
values in decreasing order.  For \(Y=\epsilon^{-1/4}\), keep
the terms with \(|\gamma|\le Y\) in \(S\). Their rank is at most
\(L\ll_E Y\log(2Y)\), and the trace norm of the rest is at most
\(D\ll_E Y^{-3}\log(2Y)\) by the count in unit intervals and
the fourth power decay of \(M\). In particular
\(\sum_{j>L}s_j(S)\le D\) by singular value interlacing for an
additive perturbation of rank at most \(L\).

For all sufficiently large \(N\), \(\|E'\|\le\epsilon/4\).
We have \(s_j(T)\le s_j(S)+\|E'\|\). If \(s_j(S)\le\epsilon/4\),
the corresponding eigenvalue of \(H\) in decreasing order is
at most \(2^{-2l}\). Among the remaining indices, at most
\(4D/\epsilon\) exceed \(L\). Therefore
\[
              \Tr H\le L+4D/\epsilon+(N+1)2^{-2l}.
\]
For any singular value \(s\) of \(T\),
\(s\epsilon^{2l}/(s^{2l}+\epsilon^{2l})\le\epsilon\), whence
\(\|T(I-H)\|\le\epsilon\) and
\(\|S(I-H)\|\le\epsilon+\|E'\|\).
The singular values of \(S(I-H)\) beyond the first \(L\) again
sum to at most \(D\), since \(\|I-H\|\le1\). Consequently
\[
 \|TH-S\|_1
  \le\|E'\|\Tr H+L(\epsilon+\|E'\|)+D
  \ll_E\epsilon^{3/4}\log(2/\epsilon).
\]
In this block \(\Tr S=(1+N^{-3})Z_\chi(u)\), and taking the
maximum of the trace errors over the character blocks proves
\eqref{mx:filter}.
\end{proof}

For example, for each prescribed \(t\in\R\), the recovered
function gives
\[
 m_\chi(\tfrac12+it)
   =-\frac{d_\chi}{M(it)}
       \lim_{X\to\infty}\frac1X
              \int_0^X Z_\chi(u)\exp(-itu)\,du .
\]
One can replace the average by
\(X^{-2}\sum_{0\le j<X^2} Z_\chi(j/X)\exp(-itj/X)\) for integral
\(X\). Indeed for a fixed \(\gamma\ne t\) the geometric average
is eventually bounded by
\(2/(X^2|1-\exp(i(\gamma-t)/X)|)=O(1/(X|\gamma-t|))\).
Absolute summability allows passage to the limit in either formula.
Estimate \eqref{mx:filter} controls the whole weighted function
uniformly. Resolving one order by rounding the averages still
requires control of nearby frequencies.

\section{An integer threshold valid for every matrix size}
\label{sec:threshold}

The growth test of Theorem~\ref{thm:matrix} uses a sequence of
matrix sizes tending to infinity. With one more integer, obtained
from the discriminant, we can also interpret a failure at a single
size. Put
\begin{equation}\label{thr:constant}
 \begin{split}
 D&=|\operatorname{disc}E|,\qquad d_0=\lceil\log_2 D\rceil,\\
 B_E&=2^{22}\left(1+\left\lceil\frac{d_0}{e}\right\rceil
                    +\lceil\log_2(1+d_0)\rceil\right).
 \end{split}
\end{equation}
In particular $B_{\Q}=2^{22}$. Both binary logarithms rounded up
in \eqref{thr:constant} can be computed by comparisons with powers
of two. One can also replace $d_0$ throughout by any known integer
upper bound for it, such as the number of bits of $D$.

\begin{theorem}\label{thm:threshold}
The assertion $\mathsf A_E$ is equivalent to positive definiteness of
\[
                       W(B_E I-A_N)
\]
for every integer $N\ge1$, where $A_N$ is given by \eqref{mx:A}
and $W$ is the diagonal matrix of class sizes repeated $N+1$ times.
\end{theorem}

Clearing a common positive denominator and testing the leading
principal minors gives an integer test at each $N$. A nonpositive
minor at any one size disproves $\mathsf A_E$. The theorem gives
no stopping rule for a sequence of successful tests.

\subsection{An explicit bound for the remainder}

For the estimate itself assume only that the nontrivial zeros of
$\zeta_E$ lie on the critical line. By \eqref{mx:Heilbronn} this
puts every zero and pole in the open strip of every Artin factor
on that line. Write
\[
                L=\frac{\log D}{e},\qquad H=1+\log D .
\]
We will prove for the remainder of \eqref{mx:decomp} that
\begin{equation}\label{thr:remainder}
 |r_\chi(x)|\le
   2^{17}(1+L)\exp(-|x|/6)
    +2^{10}\min\{1,2^9 H\exp(-|x|/4)\}
\end{equation}
for all irreducible $\chi$, including the trivial character. Only
the estimate for the squares will use $H$ in place of $1+L$.
The minimum in \eqref{thr:remainder} makes the resulting row sum
grow at most logarithmically in $H$.

\paragraph{Bounds for the kernel.}
The kernel and its transform satisfy
\begin{equation}\label{thr:kernel}
 \|\kappa\|_\infty\le3,\qquad \|\kappa'\|_\infty\le7,\qquad
 |M(\sigma+it)|\le\frac{8192}{(1+t^2)^2}\quad (|\sigma|\le1).
\end{equation}
Indeed \eqref{mx:kernel} gives
$\kappa(0)=89827/41580$ and $-\kappa''(0)=19046/945$.
As $\kappa$ is the autocorrelation of $\phi$, these are
$\|\phi\|_2^2$ and $\|\phi'\|_2^2$, respectively. Cauchy--Schwarz
gives the first two bounds. For $z=\sigma+it$, the integral for $B$
bounds one of $|B(z)|,|B(-z)|$ by $1$ and the other by
$2(\exp(1)-2)<3/2$. For $|t|\le3$ the last bound in
\eqref{thr:kernel} follows since
$(1/4+1+9)(3/2)^3(1+9)^2<8192$. For $|t|\ge3$ use
\[
 |B(\pm z)|\le \frac{2}{|z|}
      \left(1+\frac{1+\exp(\mp\sigma)}{|z|}\right).
\]
The product is at most $16/t^2$, using $1$ and $3$ as upper
bounds for the two exponentials in the appropriate order.
By \eqref{mx:transform} we can bound $(1+t^2)^2|M(z)|$ by
\[
 16^3\left(1+\frac{5}{4t^2}\right)
      \left(1+\frac{1}{t^2}\right)^2<8192 .
\]

\paragraph{The shifted integrals.}
Use \eqref{mx:P} and \eqref{mx:shift} for $j=1,2$.
Write $d=d_\chi$. The virtual character $\chi_j$ has degree $d$
and $|\chi_j(g)|\le d$ for all $g$. At complex conjugation $c$
its value is $\chi(c)$ or $d$, so both multiplicities of
$\Gamma_{\R}(s)$ and $\Gamma_{\R}(s+1)$ are nonnegative and
sum to $d$. Denote its conductor by $q_j$, taking quotients for
virtual characters. We have
\begin{equation}\label{thr:cond}
        \frac{|\log q_j|}{d}\le2L,\qquad
        \sum_{p\mid D}\log p\le2L .
\end{equation}
Indeed, the local conductor exponent is the sum over the lower
ramification groups $I=I_a$ for $a\ge0$ of the invariant
codimensions weighted by $|I_a|/|I_0|$. For $\chi_j$, the
codimension divided by $d$ has absolute value
\[
 \left|1-\frac1{|I|}\sum_{g\in I}\frac{\chi_j(g)}d\right|
       \le 2(1-1/|I|).
\]
The regular representation has normalized codimension $1-1/|I|$.
The coefficients in the conductor formula are nonnegative, and the
regular representation has conductor $D$ by induction from the
trivial subgroup \cite[\S5.6 and Proposition~5.59]{Horawa}.
For each ramified prime the inertia term alone contributes at least
$(\log p)/2$ to the normalized logarithm for the regular representation.

At each $p$, let $g_p$ be a lift of arithmetic Frobenius.
Projection to inertia invariants gives the coefficient of $p^{-\ell s}$
in $D_j(s)$ as
$\frac{\log p}{|I_0|}\sum_{a\in I_0}\chi_j(g_p^\ell a)$,
also for the virtual character by additivity. Hence
\[
 \frac{|D_j(3/2+it)|}{d}\le
       \sum_{n\ge2}\frac{\log n}{n^{3/2}}<5.
\]
The last bound follows by keeping the term at $2$ and integrating
from $2$ to infinity. The functional equation
\cite[Theorem~5.61]{Horawa}, extended by multiplication and division,
now gives
\[
              \frac{|D_j(-1/2+it)|}{d}\le 2L+20+2|t|.
\]
To verify the numerical bound, the logarithmic derivative of each
real gamma factor is
$\tfrac12(\psi(s/2)-\log\pi)$ with $\psi=\Gamma'/\Gamma$,
using $s+1$ in place of $s$ for the odd factor. For the two sides of
the functional equation the arguments $z$ of $\psi$ have real parts
in $\{-1/4,1/4,3/4,5/4\}$ and imaginary parts $\pm t/2$.
The product for the reciprocal gamma function yields
\[
 |\psi(z)|\le 1+|z|^{-1}
       +\sum_{n\ge1}\frac{|z|}{n|n+z|}
       \le 5+\tfrac43\zeta(2)(5/4+|t|/2)<8+2|t|.
\]
Together the two gamma derivatives contribute at most
$8+2|t|+\log\pi$ per dimension. The conductor and the opposite
vertical line contribute at most $2L+5$ more.

On the new contour in \eqref{mx:shift}, the argument of $D_j$ is
$-1/2+ijt$. For $x\ge0$, \eqref{thr:kernel} gives
\begin{equation}\label{thr:vertical}
 \begin{aligned}
 \frac{|I_j(x)|}{d}
 &\le 8192\exp\bigl(-(1/2+1/(2j))x\bigr)
      \int_\R\frac{2L+20+4|t|}{(1+t^2)^2}\frac{dt}{2\pi}\\
 &\le 2^{16}(1+L)\exp\bigl(-(1/2+1/(2j))x\bigr).
 \end{aligned}
\end{equation}
Here the integrals of $(1+t^2)^{-2}$ and
$|t|(1+t^2)^{-2}$ over the line are $\pi/2$ and $1$.

\paragraph{The square contribution.}
Write $m_E(\gamma)=\operatorname{ord}_{1/2+i\gamma}\zeta_E$.
For $\rho=1/2+i\gamma$, the bound
$|\Theta_\rho(g)|\le m_E(\gamma)$ in \eqref{mx:Heilbronn} gives
\[
 \frac{|m_{\chi_2}(\rho)|}{d}
 =\frac{|\langle\Theta_\rho,\chi_2\rangle|}{d}
 \le m_E(\gamma).
\]
This estimate allows signed orders of the individual factors. The
real part formula for the trivial Hecke character of $E$ at $s=2$
\cite[Lemma~2.1]{TZ} yields
\begin{equation}\label{thr:zeros}
 \sum_\gamma\frac{m_E(\gamma)}{1+\gamma^2}
 \le \frac32\sum_\gamma
        \frac{(3/2)m_E(\gamma)}{9/4+\gamma^2}
 \le \frac32\left(\tfrac12\log D+\tfrac32\right)\le3H .
\end{equation}
Indeed $(\zeta'_E/\zeta_E)(2)\le0$, and the logarithmic derivatives
of $\Gamma_{\R}$ at $2$ and $3$ are negative. For the latter signs
use $\psi(1)=-\gamma_{\rm Euler}$ and
$\psi(3/2)=2-\gamma_{\rm Euler}-2\log 2$.
The two pole terms contribute $1+1/2$.

In \eqref{mx:shift} the residue at $s=1$ for $j=2$ is
$\nu_2 M(0)/2=\nu_2/8$, and the factor $M(-1/2)$ kills the
possible residue at $s=0$. Since
$(1+\gamma^2/4)^{-2}\le4/(1+\gamma^2)$,
\eqref{thr:kernel} and \eqref{thr:zeros} bound the remaining residue
sum in $P_2(x)/d$ in absolute value by
$49152 H\exp(-x/4)$. Adding \eqref{thr:vertical} and using
$1+L\le H$ gives
\begin{equation}\label{thr:square}
 \frac{|P_2(x)-\nu_2/8|}{d}\le2^{17}H\exp(-x/4)\qquad(x\ge0).
\end{equation}
For a bound independent of $E$ use
$\sum_{p^\ell\le y}\log p\le4y$ for $y\ge1$. In fact, the
sum on $m<p^\ell\le2m$ is at most $\log\binom{2m}{m}\le
2m\log 2$ by the factorial valuation formula. Sum these estimates
on dyadic intervals up to the next power of two.
On the support of the kernel in the prime power sum for $P_2$ we
have $x-3\le2\ell\log p\le x+3$. Thus
\[
 \frac{|P_2(x)|}{d}
 \le 3\exp\bigl(-(x-3)/2\bigr)
        \sum_{p^\ell\le\exp((x+3)/2)}\log p
 \le12\exp(3)<250 .
\]
Since $|\nu_2|\le d$, combining this with \eqref{thr:square}
bounds $|P_2(x)-\nu_2/8|/d$ by the second term of
\eqref{thr:remainder}.

\paragraph{The other terms.}
For $j=1$ both endpoint residues vanish. Thus $P_1(x)/d$
is $Z_\chi(x)+I_1(x)/d$ for $x\ge0$ in the notation of
\eqref{mx:decomp}. We compare $dR_\chi(x)$ with
$P_1(x)-P_2(x)+\nu_2/8$. At the unramified primes all even powers
cancel in the difference of the two prime power sums, since
$\chi_2(g^\ell)=\chi(g^{2\ell})$. We detail the remaining errors,
each normalized by dividing by $d$ and multiplying by $\exp(x/6)$.
\begin{itemize}
\item The cubes contribute at most
\[
 3\exp(x/6)\exp\bigl(-(x-3)/2\bigr)
               \cdot4\exp\bigl((x+3)/3\bigr)=12\exp(5/2)<150 .
\]
For an exponent $l$ with $|x-l\log p|\le3$,
$\exp(x/6)p^{-l/2}\le\exp(1/2)p^{-l/3}$.
Consequently the odd powers $l\ge5$ contribute at most
\[
  \frac{3\exp(1/2)}{1-2^{-1/3}}
             \sum_{n\ge2}\frac{\log n}{n^{5/3}}<120 .
\]
\item At the ramified primes we bound both series absolutely.
The same geometric sum and \eqref{thr:cond} give at most
\[
       \frac{6\exp(1/2)}{2^{1/3}-1}\sum_{p\mid D}\log p
                  \le80 L .
\]
\item The terms with $\kappa(x+u_p)$ in \eqref{mx:R} vanish
unless $x\le3$ and $p<\exp(3)$. In this range, for a nonzero
term $w_p\le u_p\le3$, so the bound
$3\cdot21\cdot 3\exp(1/2)<320$ suffices.
\item For the terms with $\kappa(x-u_p)$ replace $w_p$ by
$(\log p)/\sqrt p$ and $u_p$ by $\log p$. If either kernel
value is nonzero, then $\exp(x/6)\le2p^{1/6}$ by
\eqref{mx:round}. The two rounding errors in \eqref{mx:round}
and the first two estimates in \eqref{thr:kernel} therefore
give a bound of
\[
          20\sum_{n\ge2}(1+\log n)n^{-17/6}<100 .
\]
\end{itemize}
Both numerical series bounds follow by adding the value of the
summand at $2$ to its integral from $2$ to infinity.
The four bounds together with \eqref{thr:vertical} for $j=1$
fit within $2^{17}(1+L)$ in these units. This proves
\eqref{thr:remainder} for $x\ge0$. Since $R_\chi(-x)=
\overline{R_\chi(x)}$ and $Z_\chi$ has real Fourier coefficients,
it also holds for $x<0$.

\subsection{The norm bound}

\begin{proof}[Proof of Theorem~\ref{thm:threshold}]
Under $\mathsf A_E$, the regular representation factorization gives
the assumed zero locations for $\zeta_E$. In each character block
of $A_N$ the part with kernel $Z_\chi$ is negative semidefinite.
Indeed all orders in the strip are nonnegative, and each frequency
contributes a nonpositive multiple of the outer product of
$(c_j\exp(i\gamma x_j))_{j=0}^N$ with itself. The series converges
absolutely.

The regular sample points have spacing at least $1/2$, and there
is just one extra point, possibly repeated. Put $X=4\log(2^9H)$.
For every real $y$, summing over half-open intervals of length
$1/2$ on either side of $y$ gives
\[
 \begin{aligned}
 \sum_{j=0}^N\exp(-|x_j-y|/6)
   &\le 1+\frac{2}{1-\exp(-1/12)}<27,\\
 \sum_{j=0}^N\min\{1,2^9H\exp(-|x_j-y|/4)\}
   &\le 4X+3+\frac{2}{1-\exp(-1/8)}
        <128+16\log H .
 \end{aligned}
\]
For the second bound we counted the points in $[y-X,y+X]$
first, then used two geometric sums starting at distance $X$.
Since $|c_j|\le1$, the absolute row and column sums of the
remainder matrix $[c_i c_j r_\chi(x_i-x_j)]$ are bounded by
\[
 27\cdot 2^{17}(1+L)+2^{10}(128+16\log H)<B_E .
\]
For the strict inequality use $\log D\le d_0$,
$\log H\le\log_2(1+d_0)$ and
$27\cdot 2^{17}+2^{10}\cdot128<2^{22}$.
The same bound applies to its operator norm. Thus every eigenvalue
of $A_N$ is strictly less than $B_E$. Since $A_N$ is self-adjoint
for the weight $W$, this is the claimed positive definiteness.

Conversely, the tests for all $N$ imply $a_N<B_E$ for all $N$.
The two unbounded alternatives in Theorem~\ref{thm:matrix} are
therefore excluded, proving $\mathsf A_E$.
\end{proof}

\section*{Acknowledgment}
OpenAI Codex was used to develop the arguments, check calculations and
references, and draft the manuscript. The proofs in this paper have
not been formalized.

\end{document}